\documentclass[11pt]{article}
\usepackage[margin=0.91in]{geometry}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\title{Weak-repulsion time thresholds on the square and simple cubic lattices}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\small \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{29 December 2026. Public research manuscript, Revision 27}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\begin{document}
\maketitle
\begin{abstract}
For two particles initially at the same site on the square and simple
cubic lattices, the long-time same-site plateau is \(C_n g^n(1+o(1))\)
at weak on-site repulsion. The settling time is
\(I_n/(C_n\delta g^n)(1+o(1))\) uniformly for \(0<\delta\le1/2\).
The cubic fibers have a genuine binding threshold; radial momentum
integration and a separate interference estimate control this threshold.

For the square torus with original periodic boundary conditions, the
exterior pole retains its thermodynamic coefficient at the natural scale
\(Lg\to\infty\). We prove the same limit for the full infinite-time
diagonal probability along every sequence of integer side lengths.
The signed free-transfer law splits into four native half-shift classes.
Their pairings are controlled without primality; collapsed even axes
and positive odd half-step momenta are treated in their native grids.
The actual rectangular time average tends to the same coefficient
when also \(Tg^2\to\infty\). At \(Tg^2\to\tau\in(0,\infty)\)
the same finite torus has the full profile \(C_2+I_2/\tau\) after
normalization by \(g^2\). Neither conclusion restricts \(T/L\).
For delayed windows the infinite square instead has a sharp earlier
scale $\log(1/g)/g$, with a strong averaged profile and an exact
fixed-tolerance settling law. The profile transfers to finite squares
at the full natural scale $Lg\to\infty$, even when the number of windings in the window diverges. Turning layers and the non-diagonal oscillatory fourth-power terms are controlled in the actual common time variable; the low-hopping oscillations are handled on the native COM mesh.
No boundary phases are randomized. Separate results
treat the effect of physical random boundary phases and the finite
\(Lg\) pole crossover.
The intermediate sufficient conditions in the earlier sections are
retained to exhibit the successive estimates; the final all-integer
and delayed-window theorems supersede those conditions in their precise
respective regimes.
\end{abstract}
\section{Observable and dimension
comparison}\label{observable-and-dimension-comparison}

Take two particles on the infinite nearest-neighbor lattice
\(\mathbb Z^n\), with \(n=2\) or \(3\), hopping matrix element \(-1\)
and on-site repulsion \(g>0\). The initial state is the normalized pair
at the origin. The return probability \(P_g(t)\) sums over all final
common sites. In total momentum \(K\) it is the integral of the squared
relative contact amplitude with the normalized measure
\(d\mu(K)=d^nK/(2\pi)^n\). Fourier transforming the second position with
fixed relative coordinate, and shifting the relative Fourier variables
by \(K/2\), gives the fiber symbol
\(\epsilon_a(k)=-\sum_j a_j\cos k_j\), with \(a_j=4\cos(K_j/2)\) on
\([-\pi,\pi]^n\). The contact vector becomes the constant unit vector of
normalized relative momentum measure. The physical perturbation is
\(g|1\rangle\langle1|\).

Write \(W=\sum_j a_j\). The scalar contact measure has an absolutely
continuous density \(\rho_g\) inside \([-W,W]\) and at most one upper
atom of mass \(Z_g\) at \(E_b>W\). Zero-hopping fibers are null and we
omit the pole contribution wherever it does not exist. In particular \[
P_g(t)=\int |Z_g e^{-itE_b}+A_g(t,K)|^2d\mu,\qquad
A_g(t,K)=\int e^{-itE}\rho_g(E,K)\,dE,\qquad
p_g=\int Z_g^2d\mu.
\] Here \(p_g\) is the infinite-time Cesàro plateau: in the product
spectral measure the averaged phase tends to the diagonal indicator and
has modulus at most one. Let
\(\overline P_g(T)=T^{-1}\int_0^T P_g(t)dt\). For \(0<\delta\le1/2\)
define \[
T_*=\inf\{T_0>0:\ |\overline P_g(T)-p_g|\le\delta p_g
\text{ for every real }T\ge T_0\}.
\] Write \(I_n=\pi\int\rho_0(E,K)^2\,dE\,d\mu(K)\) for the free time
integral.

\textbf{Theorem.} With \(Z_n(u)\) the contact mass of the coupling-one
upper atom at hopping vector \(u\), extended by zero when absent, set \[
C_n=(2\pi)^{-n}\int_{(0,\infty)^n}Z_n(u)^2\,du .
\] For \(n=2,3\) both \(C_n\) and \(I_n\) are finite and positive, and
\[
p_g=C_ng^n(1+o(1)),\qquad
\lim_{g\downarrow0}\;\sup_{0<\delta\le1/2}
|\delta p_gT_*(g,\delta)-I_n|=0.
\] In particular \(T_*=\frac{I_n}{C_n\delta g^n}(1+o(1))\) uniformly
even for arbitrarily shrinking \(\delta\). The signed pole-\/-continuum
primitive is \(O(g)\) in the square model and \(O(g^2)\) in the cubic
model, uniformly in the upper time limit.

At nondegenerate total momenta the square lattice always binds because
its free edge Green function diverges. The cube has a positive binding
threshold, and at an exactly critical fiber the squared continuous
density has a logarithmically divergent energy integral. Joint
integration in momentum and energy is essential in the cubic proof. In
both dimensions the plateau is set by the coupling-scaled corners,
whereas the leading integrated continuum correction is set by the free
return law across the torus. The rank-one description and fixed-momentum
pair physics have a distinct role; see
\href{https://arxiv.org/abs/2305.02548}{Kornilovitch} and
\href{https://doi.org/10.1038/nature04918}{Winkler et al.}. The two-dimensional analysis of the earlier square-lattice version of
this work is retained here in full, including its pole, continuum and
signed-interference estimates. The proof below is self-contained and
does not require that earlier version.

\section{Square lattice: binding at each nondegenerate momentum}
\section{The continuum and its uniform weak-coupling
limit}\label{the-continuum-and-its-uniform-weak-coupling-limit}

First take \(a\ge b>0\). The free fiber is multiplication by
\(-a\cos k_1-b\cos k_2\) up to coordinate exchange, with normalized
torus measure. Let \(H_g=H_0+g|0\rangle\langle0|\) and
\(G_g(z)=\langle0|(z-H_g)^{-1}|0\rangle\). For the absolutely continuous
part set \[
 \rho_g(E)=-\pi^{-1}\Im G_g(E+i0),\qquad
 A_{\rm ac}(t,K)=\int e^{-itE}\rho_g(E)\,dE .
\] Reality of the density gives even squared modulus in time. Plancherel
therefore gives \[
 I_{\rm ac}(g)=\pi\int d\mu(K)\int_{-W}^W \rho_g(E)^2\,dE. 
\] Here \(I_{\rm ac}(g)=\int_0^\infty\int|A_g(t,K)|^2d\mu\,dt\). This
holds also in the extended sense by uniqueness of the distributional
Fourier transform of an integrable density. The integrand uses the
squared imaginary part, with its normalization. Using the full resolvent
modulus would include a different real part and encounter the pole.

The rank-one resolvent identity gives, writing \(G_0(E+i0)=R-iB\), \[
 G_g=\frac{G_0}{1-gG_0},\qquad B=\pi\rho_0,\qquad
 \rho_g=\frac{B/\pi}{(1-gR)^2+g^2B^2}. 
\] The free law is the convolution \(p_a*p_b\), where \[
 p_c(y)=\frac{\mathbf1_{|y|<c}}{\pi\sqrt{c^2-y^2}}.
\] It is positive inside the band. For the free term
Young\textquotesingle s convolution inequality immediately yields \[
 \int \rho_0^2\,dE\le \|p_a\|_{4/3}^2\|p_b\|_{4/3}^2
 =\frac{\|p_1\|_{4/3}^4}{\sqrt{ab}}. 
\] Indeed the endpoint power in the norm integral is \(-2/3\). This
includes coincident saddle energies when \(a=b\).

\subsection{The upper band edge}\label{the-upper-band-edge}

Integrating out the larger hopping gives \[
 G_0(z)=\int_{-b}^b p_b(y) h_a(z-y)\,dy,\qquad
 h_a(w)=\frac{1}{\sqrt{w-a}\sqrt{w+a}},
\] with principal roots in the upper half-plane. The formula follows by
substituting the tangent of the half angle in the cosine integral, first
for real \(w>a\), then by continuation. The boundary value is negative
real below \(-a\), negative imaginary inside and positive real above
\(a\). Passing to the boundary is justified away from \(\pm W,\pm(a-b)\)
by the integrable majorant \(p_b(y)|E-y-a|^{-1/2}|E-y+a|^{-1/2}\).

Thus \(R=0\) for \(|E|<a-b\), and \(R\le0\) throughout the lower half by
reflection and the sign on the upper half. Wherever \(R\le0\), the
density formula gives \(\rho_g\le\rho_0\). Only \(a-b<E<W\) needs extra
control.

Set \(s=W-E\in(0,2b)\) and \(x=b-y\). Splitting at \(x=s\) gives exactly
\[
 B=\frac1\pi\int_0^s
 \frac{dx}{\sqrt{x(2b-x)(s-x)(2a-s+x)}}
 \ge \frac{1}{2\sqrt{ab}},
\] \[
 R=\frac1\pi\int_s^{2b}
 \frac{dx}{\sqrt{x(2b-x)(x-s)(2a+x-s)}} .
\] The first inequality uses \(\int_0^s [x(s-x)]^{-1/2}dx=\pi\). In the
second formula put \(u=s/(2b)\), \(x=s+(2b-s)v\). Then \[
 R\le\frac{1}{2\pi\sqrt{ab}}\int_0^1
 \frac{dv}{\sqrt{v(1-v)[u+(1-u)v]}}
 \le \frac{C}{\sqrt{ab}}(1+\log(1/u)). 
\] Indeed \(u+(1-u)v\ge\max(u,v)\). Above \(v=1/2\) the integral is
bounded, and below it one splits at \(u\) when applicable. All constants
are independent of the aspect ratio.

\textbf{Why a uniform denominator bound fails.} For fixed positive
hoppings, \(B\to1/(2\sqrt{ab})\) as \(s\downarrow0\) by scaling
\(x=st\). Meanwhile \(R\to\infty\) by restricting to \(2s<x<b\), where
the integrand including its prefactor is at least \(c/(x\sqrt{ab})\).
Choosing \(g=1/R\) along this sequence sends the denominator to zero.
This is an in-band enhancement even after pole subtraction.

Instead complete the square exactly: \[
 (1-gR)^2+g^2B^2
 =(R^2+B^2)\left(g-\frac{R}{R^2+B^2}\right)^2
 +\frac{B^2}{R^2+B^2}.
\] Consequently the following envelope covers even the coupling
maximizing the density at each upper-strip energy: \[
 0\le\rho_g\le \rho_0+\frac{R^2}{\pi B}
 \le\rho_0+\frac{C}{\sqrt{ab}}(1+\log(2b/s))^2
 \quad (0<s<2b).
\] Extend the extra term by zero elsewhere and call the resulting full
majorant \(M\) (including \(\rho_0\)). By the free-density Young bound,
\[
 \int M^2\,dE\le \frac{C}{\sqrt{ab}}+
 \frac{C}{ab}\,2b\int_0^1(1+\log(1/u))^4du
 \le \frac{C'}{\sqrt{ab}}. 
\] The elementary integral equals 65. The width \(2b\) cancels the
dangerous inverse power of the smaller hopping in the extra squared
term.

\subsection{The scalar pole and exceptional
fibers}\label{the-scalar-pole-and-exceptional-fibers}

For \(z>W\), \(G_0(z)\) decreases strictly from infinity to zero. The
lower bound on \(B\) at the edge gives the logarithmic divergence by
integration against \((z-E)^{-1}\). Below the band \(G_0<0\). Hence the
only exterior pole is the unique solution and its weight is \[
 G_0(E_b)=1/g,\qquad E_b>W,\qquad
 Z_b=-\frac{1}{g^2G_0'(E_b)}>0 .
\] The derivative sign follows from the chosen resolvent convention.

For completeness the scalar measure has no hidden singular part in the
closed band. In the central interval \(B\ge1/a\) by averaging the inside
boundary value of \(h_a\). On both outer strips the preceding lower
bound and reflection apply. Thus \(\rho_0\ge c_a>0\) almost everywhere
throughout the band. For \(E\in[-W,W]\) and \(0<\eta<W\), integrating
the Poisson kernel over a one-sided interval of length \(W\) inside the
band gives \(-\Im G_0(E+i\eta)\ge c_a\pi/4\). By the complex rank-one
resolvent identity, \[
 -\Im G_g(E+i\eta)\le [g^2(-\Im G_0(E+i\eta))]^{-1}.
\] For fixed \(g>0\) this bounds the scalar mass in every interval of
radius \(\eta\) centered in the band by a constant times \(\eta\), since
the kernel there is at least \(1/(2\eta)\). This proves absolute
continuity there, including absence of endpoint atoms. Outside the band
the resolvent is real analytic away from the simple pole. Therefore
exactly \[
 A_{\rm ac}(t,K)=\langle0|e^{-itH_g}|0\rangle-Z_b e^{-itE_b}.
\] No renormalization by the surviving continuum mass is made.

If \(b=0<a\), then \(G_0=h_a\), \(E_b=\sqrt{a^2+g^2}\), \(Z_b=g/E_b\),
and inside the band \[
 \rho_g(E)=\frac{\sqrt{a^2-E^2}}{\pi(a^2-E^2+g^2)}.
\] The same Poisson argument applies. The free arcsine density has
divergent squared integral there. At \(a=b=0\) the scalar measure is
just a unit point mass at energy \(g\), also when \(g=0\). These fibers
have zero momentum measure.

\subsection{Momentum average and free
normalization}\label{momentum-average-and-free-normalization}

Each unsorted hopping has law \(2\,dc/(\pi\sqrt{16-c^2})\) on \((0,4)\),
independently. Thus \[
 \int \frac{d\mu(K)}{\sqrt{ab}}
 =\left(\frac2\pi\int_0^4\frac{dc}{\sqrt c\sqrt{16-c^2}}\right)^2<\infty.
\] This controls neighborhoods of both axes and their intersection.
Positive-time Plancherel and the preceding squared-density bound prove
the uniform assertion. At almost every joint point the density formula
tends to the free density. Dominated convergence with \(4M^2\) gives
joint squared-norm convergence of the density difference to zero, hence
also of the amplitude difference by Plancherel applied to the signed
difference. In particular the limiting value can be written without a
spectral boundary prescription as \[
 I_{\rm ac}(0)=\int_0^\infty
 \left[\frac2\pi\int_0^4
 \frac{J_0(ct)^2}{\sqrt{16-c^2}}\,dc\right]^2dt .
\] Here \(J_0(r)\) is the angular average of \(e^{ir\cos k}\). The free
amplitude factors into the two such averages. Finiteness already follows
from the free-density Young bound.

\section{A common majorant for the plateau and
interference}\label{a-common-majorant-for-the-plateau-and-interference}

Put \(A=a/g\), \(B=b/g\), \(E_b=g(A+B+d)\). Let \(X=A(1-\cos\alpha)\),
\(x=B(1-\cos\theta)\) with independent uniform angles on \([0,\pi]\).
Write \(q=d+x\). Scaling the resolvent contributes \(g^{-1}\), and
differentiating with respect to physical energy contributes one more
\(g^{-1}\). Integration over \(\alpha\) gives \[
 1=F(d;A,B)=\mathbb E\frac1{d+X+x}
 =\frac1\pi\int_0^\pi\frac{d\theta}{\sqrt{q(q+2A)}}. 
\] At this root, \[
 D(A,B)=-\partial_d F
 =\mathbb E\frac1{(d+X+x)^2}
 =\frac1\pi\int_0^\pi\frac{q+A}{[q(q+2A)]^{3/2}}\,d\theta,
 \qquad Z_g=Z(A,B)=D(A,B)^{-1}. 
\] The derivative is legitimate locally for every positive gap. The root
exists uniquely by strict decrease, decay at infinity and divergence at
zero (use \(1-\cos\theta\le\theta^2/2\) near zero in the integral for
\(F\)). For \(B=0\) the solution is \(d=\sqrt{1+A^2}-A\),
\(Z=1/\sqrt{1+A^2}\), including the corner \(Z(0,0)=1\). Continuity on
the closed quadrant follows by bracketing each root between positive
nearby gaps and applying continuity of both integrals there. Extend
symmetrically by exchanging coordinates as needed.

At the root, Cauchy--Schwarz gives \(D\ge1\), while \(D\le F/d=1/d\).
Also \(F\le1/d\) and Jensen gives \(F\ge1/(d+A+B)\). Thus \[
 1-A-B\le d\le Z\le1.
\] In particular the unsorted square \([0,1/4]^2\) has \(Z\ge1/2\). Thus
the leading coefficient has an explicit positive lower bound.

For the two momentum estimates below define \(J(A,B)=Z(A,B)^2/d(A,B)\)
and \(m_2=D(A,B)\). On any compact triangle \(0\le B\le A\le M\),
\(d(A,B)\ge d(M,M)>0\) by monotonicity of \(F\) in both hoppings, so
\(J\le 1/d(M,M)\).

For \(A\ge1\), the integral for \(F\) gives \(d\le1/(2A)\). When
\(B>0\), use \(x\ge2B\theta^2/\pi^2\) to find \[
 1\le\frac{\operatorname{arsinh}\sqrt{2B/d}}{2\sqrt{AB}},\qquad
 d\le\frac{1}{2A}\left(\frac{2\sqrt y}{\sinh(2\sqrt y)}\right)^2,
 \qquad y=AB.
\] The right side extends to \(B=0\). To preserve sufficient decay in
the product, use \[
 \frac{\sinh(2\sqrt y)}{2\sqrt y}\ge1+\tfrac23y+\tfrac{2}{15}y^2
 \ge\tfrac{2}{15}(1+y)^2,
 \qquad d\le\frac{225}{8A(1+y)^4}. 
\] Keeping only the cubic term of the hyperbolic sine would leave a
borderline product integral in the following simple domination argument.

On \(x\le d\), \(q\le2d\le1/A\le A\). The integrand in the angular
average for \(m_2\) is at least \(1/(6\sqrt6\sqrt A\,d^{3/2})\). The
retained angular fraction is at least \(\min(1,\sqrt{2d/B}/\pi)\) by
\(x\le B\theta^2/2\), with fraction one if \(B=0\). Inverting, \[
 Z\le6\sqrt6\sqrt A\,d\max(\sqrt d,\pi\sqrt{B/2}),
 \qquad J\le108\pi^2 A d(B+d)
 \le\frac{D_0}{A(1+AB)^3},\quad D_0=108\pi^2\frac{225}{8}. 
\] Here \(B+d\le(y+1)/A\) uses the elementary gap bound. On the axis the
exact formulas \(d=\sqrt{1+A^2}-A\) and \(Z=(1+A^2)^{-1/2}\) give
\(J\sim2/A\). Thus a uniform estimate must allow slow decay there. The
width of the region with \(AB\lesssim1\) is of order \(1/A\), which
makes its contribution finite.

\subsection{Momentum measure, including the moving
endpoints}\label{momentum-measure-including-the-moving-endpoints}

For \(L=4/g\), each hopping has density
\([2\pi\sqrt{1-(a_i/4)^2}]^{-1}\) on \((0,4)\). Sorting and scaling
yield \[
 \int J\,d\mu=\frac{g^2}{2\pi^2}
 \int_0^L\!\int_0^A
 \frac{J(A,B)\,dB\,dA}{\sqrt{1-(A/L)^2}\sqrt{1-(B/L)^2}}.
\] Use \(A=f_L(u),B=f_L(v)\), \(f_L(u)=L\sin(u/L)\), on
\(0\le v\le u\le\pi L/2\). Both Jacobian factors cancel exactly,
including as improper integrals at the endpoints. For \(k=2/\pi\),
\(ku\le f_L(u)\le u\). Extend the transformed integrand by zero outside
its triangle. For \(u<1/k\) it is bounded by \(1/d(1/k,1/k)\). For
\(u\ge1/k\) it is bounded by \[
 \frac{D_0}{ku(1+k^2uv)^3}.
\] Its integral in \(v\) from zero to \(u\) is at most
\(D_0/(2k^3u^2)\). This proves \[
 \int J\,d\mu\le\frac{g^2}{2\pi^2}M_0,\qquad
 M_0=\frac{1}{2k^2d(1/k,1/k)}+\frac{D_0}{2k^2}.
\]

Since \(d\le1\), \(Z^2\le J\). The very same majorant, integrable on the
infinite triangle after the angular change of variables, therefore
bounds the transformed plateau integrand. At each fixed \((u,v)\),
\(f_L(u)\to u\), \(f_L(v)\to v\), and the residue is continuous there.
Dominated convergence gives the stated expression for \(C\). In unsorted
coordinates the prefactor becomes \(1/(4\pi^2)\); the square
\([0,1/4]^2\) with \(Z\ge1/2\) gives \(C\ge1/(256\pi^2)\).

The continuum and pole exhaust the scalar measure for almost every
momentum. For each such fiber at fixed \(g>0\), the continuum amplitude
tends to zero by the Riemann-\/-Lebesgue lemma. The full fiber
probability is at most one. Dominated convergence identifies the plateau
\(p_g\) also as the instantaneous large-time limit, and consequently as
the Cesàro limit.

\section{The uniform interference
primitive}\label{the-uniform-interference-primitive}

For finite \(T\), Fubini follows from the fiber mass bound
\(\int\rho_g\,dE=1-Z_g\le1\). Taking the real part before estimation
yields \[
 H_g^{\rm int}(T)=2\int Z_g\int_{-W}^W
 \frac{\sin((E_b-E)T)}{E_b-E}\rho_g(E,K)\,dE\,d\mu.
\] In particular \[
 |H_g^{\rm int}(T)|\le2\int Z_g S_g\,d\mu,\qquad
 S_g=\int_{-W}^W\frac{\rho_g(E,K)}{E_b-E}\,dE
 =\lim_{z\to E_b}\left[G_g(z)-\frac{Z_g}{z-E_b}\right]. 
\] The last identity holds fiber by fiber because the pole is exterior.
It retains the actual energy denominator across the continuum.

Put \(A=a/g, B=b/g, E_b=g(A+B+d)\). Let \(X=A(1-\cos\alpha)\),
\(x=B(1-\cos\theta)\) for independent uniform angles on \([0,\pi]\), and
write \(m_j=\mathbb E(d+X+x)^{-j}\). The gap \(d>0\) is determined by
\(m_1=1\), the pole equation. For \(h=(z-E_b)/g\) with \(|h|<d\), \[
 F(h)=gG_0(E_b+gh)=1-m_2h+m_3h^2+O_{A,B}(h^3).
\] Using \(G_g=g^{-1}[(1-F)^{-1}-1]\) gives \[
 G_g(E_b+gh)=\frac1g\left[\frac{1}{m_2h}
 +\frac{m_3}{m_2^2}-1+O_{A,B}(h)\right].
\] Thus \(Z_g=Z=1/m_2\) and \(S_g=g^{-1}(m_3/m_2^2-1)\). The expansion
is used only to identify a fiberwise limit. No remainder is integrated
over momentum. Cauchy--Schwarz gives \(m_2^2\le m_1m_3=m_3\), and
\(m_3\le m_2/d\), so \[
 0\le Z_gS_g\le\frac1g\frac{Z^2}{d}. 
\] The power of \(Z\) is essential on the nearly one-dimensional ridge.

The momentum bound on \(J\) now gives \[
 \sup_{T\ge0}|H_g^{\rm int}(T)|\le gM_0/\pi^2 .
\] It is the signed primitive that is bounded. Absolute integrability in
time of the interference is neither used nor claimed.

\section{The cubic plateau and its critical
fibers}\label{the-cubic-plateau-and-its-critical-fibers}

Put \(u=a/g\), \(S=\sum_j u_j\), and shift the upper band edge to angle
zero by writing \(k_j=\pi+\theta_j\) modulo \(2\pi\). Define \[
D_u=\sum_j u_j(1-\cos\theta_j),\qquad
F_u(d)=\int\frac{d\mu(\theta)}{d+D_u},\qquad
Q_u(d)=\int\frac{d\mu(\theta)}{(d+D_u)^2}.
\] At zero use monotone limits. For all positive coordinates \(D_u\) is
comparable near zero to \(|\theta|^2\) with constants depending on
\(u\). Hence \(F_u(0)<\infty\) and \(Q_u(0)=\infty\). The function
\(F_u\) decreases strictly and continuously on \(d>0\) to zero, with
derivative \(-Q_u(d)\).

An eigenvector with nonzero contact amplitude \(c\) must satisfy
\((E-\epsilon_a)\psi=gc\). Above the band, \(E=g(S+d)\), this gives
\(\psi=c/(d+D_u)\). Its contact equation and normalization give \[
Z(u)=
\begin{cases}
Q_u(d)^{-1}, & F_u(0)>1,\quad F_u(d)=1,\quad d>0,\\
0,&F_u(0)\le1 .
\end{cases}
\] There is exactly one positive root in the first case. Equivalently
the free contact Green function \(G_0(z)=\int(z-\epsilon_a)^{-1}d\mu\)
obeys \(gG_0(E)=1\) and the residue of \(G_0/(1-gG_0)\) is
\(-1/(g^2G_0'(E))=Z\). Cauchy--Schwarz gives \(Q_u(d)\ge F_u(d)^2=1\) at
the root. The plateau uses the \textbf{square} of this mass.

At equality the candidate vector has divergent squared norm
\(|c|^2Q_u(0)\). In the open band every energy has a regular preimage,
obtained by taking all \(k_j\) equal with \(\cos k_j=-E/(gS)\). In a
neighborhood there the transverse integral of \((E-\epsilon_a)^{-2}\)
diverges, even if there are critical points elsewhere at the same
energy. The bottom edge has the same quadratic norm divergence. Below
the band the contact equation has the wrong sign. Vectors orthogonal to
contact cannot affect its spectral measure. These arguments exhaust the
possible atoms.

For clarity, the contact measure on the open band is also absolutely
continuous. On a small energy interval about any interior energy, the
regular patch just constructed gives the free measure a density
contribution bounded below by a positive constant, by a smooth
coordinate change. Thus \(-\operatorname{Im}G_0(x+i\eta)\) has a
positive lower bound on a smaller interval for all sufficiently small
\(\eta>0\). Writing this quantity as \(b\), the perturbed negative
imaginary part is \(b/|1-gG_0|^2\le1/(g^2b)\). The local uniform bound
implies absolute continuity by testing the Poisson kernels against
continuous functions supported there and passing to the limit. Off the
closed band the resolvent formula is real analytic except at the pole.
The two edges carry no atoms.

In physical variables the critical coupling for positive \(a\) is
\(1/F_a(0)\), since \(F_{a/g}(0)=gF_a(0)\). In the positive octant
\(F_{r\omega}(0)=F_\omega(0)/r\) on each unit direction \(\omega\). The
equality set has one radius per direction and is Lebesgue null by polar
integration. All functions here are measurable by integration and
monotonic root inversion. The absolutely continuous momentum pushforward
in Section 3 preserves this null conclusion. Zero coordinates also form
a null set. With one or two active directions the edge integral diverges
and a positive root exists at every coupling. With no active directions
the contact vector itself has energy \(g\) and mass one. None of these
exceptional faces adds momentum mass.

For fixed positive physical hoppings, the deficit density at the upper edge,
at distance \(x>0\) inside the band, is \(c(a)\sqrt x+O(x^{3/2})\) with
\(c(a)>0\): scale the convolution of the three inverse square-root edge
densities to the unit simplex. Write the density as \(\sqrt x\,b(x)\), where
\(b\) is smooth for small \(x\). For the real boundary value, subtract
\(F_a(0)\), split at a fixed small positive cutoff, and in the near-edge
term subtract \(b(x)\) from \(b(t)\) in the principal value integral
\(x\,\mathrm{PV}\int b(t)/[\sqrt t(t-x)]\,dt\). The difference is \(O(x)\);
the constant part uses
\(\mathrm{PV}\int_0^B dt/[\sqrt t(t-x)]
=x^{-1/2}\log[(\sqrt B-\sqrt x)/(\sqrt B+\sqrt x)]\), bounded as \(x\downarrow0\).
Thus the real part differs from \(F_a(0)\) by \(O(x)\). At threshold
\(gF_a(0)=1\), the imaginary part of the denominator determines the leading
density, which is proportional to \(x^{-1/2}\). Its square is not integrable
at this fixed momentum.

\subsection{Exact change of variables}\label{exact-change-of-variables}

For each coordinate the two branches of \(K_j\mapsto a_j\) together give
\[
\frac{da_j}{2\pi\sqrt{1-(a_j/4)^2}},\qquad 0<a_j<4.
\] The normalized hopping density integrates to one. Set \(L=4/g\) and
\(w_L(x)=(1-x^2/L^2)^{-1/2}\) for \(0\le x<L\). Then exactly \[
\frac{p_g}{g^3}=\frac{1}{(2\pi)^3}
\int_{(0,L)^3} Z(u)^2\prod_j w_L(u_j)\,d^3u .
\] Both signs at each corner are already counted. Sorting the three
scaled hoppings as \(A\ge B\ge C>0\) multiplies the ordered integral by
six.

\subsection{A support estimate uniform in the
anisotropy}\label{a-support-estimate-uniform-in-the-anisotropy}

Write \(x(t)=1-\cos t\). Under normalized angular measure the absolute
angles are independent uniform variables on \([0,\pi]\). For \(s>0\) the
substitution \(v=\tan(t/2)\) gives \[
\frac1\pi\int_0^\pi\frac{dt}{s+A x(t)}
=\frac{1}{\sqrt{s(s+2A)}}\le\frac1{\sqrt{2As}} .
\] Apply this at the edge with \(s=B x(t)+C x(z)\), ignoring the null
zero of \(s\). Since \(x(t)\ge2t^2/\pi^2\), integration in the second
angle gives \[
F_{(A,B,C)}(0)
\le \frac{1}{2\sqrt{AB}}\frac1\pi\int_0^\pi
\operatorname{arsinh}\!\left(\frac{\sqrt{B/C}}{\sin(z/2)}\right)dz .
\] The argument is at least one. Use
\(\operatorname{arsinh} y\le\log(3y)\) there and \(\sin(z/2)\ge z/\pi\),
with \(\int_0^1-\log t\,dt=1\). Therefore \[
F_{(A,B,C)}(0)\le
\frac{1+\log 3+\tfrac12\log(B/C)}{2\sqrt{AB}} .
\] In particular, wherever \(Z>0\), \[
C\le h(A,B):=B\min\{1,9e^2 e^{-4\sqrt{AB}}\}.
\] This estimate retains the third deficit at zero gap. It covers both a
very small middle hopping and an exponentially thin third hopping
without any lower bound on the pole gap.

\subsection{Uniform weighted tails}\label{uniform-weighted-tails}

For \(0\le s\le L\), \[
\int_0^s w_L(x)\,dx=L\arcsin(s/L)\le (\pi/2)s
\] by convexity of arcsine. Consequently for any nonnegative decreasing
\(f\) on \((0,L)\), \(\int_0^L f w_L\le(\pi/2)\int_0^L f\), by
integrating its superlevel intervals. The same bounds hold with
\(L=\infty\), \(w_\infty=1\).

At fixed \(0<A<L\), integrate \(Z^2\le1\) over its allowed \(C\) range
first. With absolute constants denoted by \(c_i\), \[
\begin{aligned}
\int_0^A w_L(B)\int_0^B w_L(C) Z(A,B,C)^2\,dC\,dB
&\le c_1\int_0^A w_L(B) B e^{-4\sqrt{AB}}\,dB\\
&\le \frac{c_2}{A}\int_0^L w_L(B)e^{-2\sqrt{AB}}\,dB
\le \frac{c_3}{A^2}.
\end{aligned}
\] The second step uses \(\sup_{y\ge0}y^2e^{-2y}=e^{-2}\) with
\(y=\sqrt{AB}\). The last uses the decreasing-function inequality and
\(\int_0^\infty e^{-2\sqrt{AB}}dB=1/(2A)\). In particular, the range
\(B\lesssim A^{-1}\) needs no exponential suppression.

For \(0<R<L\) the remaining tail is controlled by \[
\int_R^L \frac{w_L(A)}{A^2}\,dA
=\frac{\sqrt{1-(R/L)^2}}{R}\le\frac1R .
\] For \(L\le R\) the tail is empty. Including permutations, the
integral outside \([0,R]^3\) is thus \(O(R^{-1})\) uniformly up to and
including \(L=\infty\). The same proof even bounds the weighted volume
of the binding set there. On a fixed cube the weights converge uniformly
to one as \(L\to\infty\), and \(Z^2\le1\). Taking the cube limit first
and then \(R\to\infty\) proves the claimed convergence and finiteness.

Finally on \((0,1/12)^3\) one has \(D_u\le 2S<1/2\). Hence
\(F_u(1/2)>1\), the root satisfies \(d>1/2\), and \(Q_u(d)\le4\). Thus
\(Z^2\ge1/16\) on a set of positive volume. This proves strict
positivity and completes the gate.

\section{Cubic continuum and radial
resonance}\label{cubic-continuum-and-radial-resonance}

\textbf{Density and measure.} Put \(M=4\) and \(w(t)=(1-t^2)^{-1/2}\).
Use the resolvent convention \((z-H)^{-1}\). If the free contact
boundary value is \(H_a-i\pi f_a\), the rank-one transform
\(G_0/(1-gG_0)\) gives \[
\rho_g=\frac{f_a}{(1-gH_a)^2+\pi^2g^2 f_a^2}
\] on the open band, extended by zero outside. This is the AC part
alone. The two branches in each \(K_j\) give \(2w(a_j/M)\,da_j/(\pi M)\)
with \(w(t)=(1-t^2)^{-1/2}\). Sort \(a=r(1,b,c)\) with \(0<c<b<1\),
\(0<r<M\). Write \(E=re\), \(S=1+b+c\), and \(H,f\) for the free real
part and density of shape \((1,b,c)\) at \(e\). Scaling gives
\(\rho_g(re)=rf/[(r-gH)^2+(\pi gf)^2]\). The determinant for the
hoppings is \(r^2\), with another \(r\) from energy. Thus
\(\mathcal I_g=\int\rho_g^2\,dE\,d\mu\) has integrand \[
6(2/(\pi M))^3 V\frac{r^5 f^2}{[(r-gH)^2+(\pi gf)^2]^2},
\quad V=w(r/M)w(rb/M)w(rc/M)
\] in \(dr\,db\,dc\,de\) on \(|e|<S\). The factor six counts
permutations only.

\textbf{Boundary estimates.} The absolute angular characteristic
function is bounded by \(C\min(1,t^{-1/2})\) for \(t>0\), by removing
endpoint intervals of length \(t^{-1/2}\) for \(t\ge1\) and integrating
by parts on the remainder. In the half-line Fourier representation of
the free resolvent the three such factors have arguments \(t,bt,ct\).
Splitting at \(1,1/b,1/c\) bounds the four integrals respectively by
constants times \(1,b^{-1/2},b^{-1/2}\log(b/c),b^{-1/2}\). Hence \[
|H|+\pi f\lesssim B_0=b^{-1/2}(1+\log(b/c)).
\] In particular \(\int f^2de\lesssim B_0\) by unit mass. This is
integrable against \(w(b)w(c)\) since \(\int_0^b B_0dc=2\sqrt b\) for
small \(b\), and for \(b\ge1/4\) only the integrable logarithm in \(c\)
remains. With \(V\le w(r/M)w(b)w(c)\) and \(\int_0^M rw(r/M)dr=M^2\),
the free integral is finite and positive.

For \(x=S-|e|\le1\), restrict the two smaller deficits separately to
\([0,x/4]\). The remaining arcsine density is at least
\(1/(\pi\sqrt{2x})\). Thus \[
f\gtrsim x^{-1/2}\min(1,\sqrt{x/b})\min(1,\sqrt{x/c}).
\] For \(x\ge1\) restrict both unscaled smaller angular deficits to
within \(1/16\) of \(x/S\in[1/3,1]\). The remaining argument lies within
\(1/8\) of \(x/S\), so \(f\gtrsim1\). For \(b<1/4\), conditioning on the
smaller energies \(|y|\le b+c\) gives a purely imaginary first-direction
transform when \(|e|<1-b-c\), since \(|e-y|<1\) uniformly in \(y\)
there. Consequently \(H\ne0\) inside the band requires \(x\le4b\) in
this regime.

\textbf{Radial check.} On \(r\ge2g|H|\) use \(16Vrf^2\) as the majorant
apart from the constant prefactor. The indicator tends to one almost
everywhere. On the complement use \(r^5\le(2g|H|)^5\) and \[
\int_0^M\frac{w(r/M)\,dr}{[(r-h)^2+\ell^2]^2}
\lesssim\sqrt M\,\ell^{-7/2}.
\] Indeed \(w(r/M)\le\sqrt{M/(M-r)}\). After \(v=(M-r)/\ell\) the
residual integral has weight \(v^{-1/2}\) against a translate of
\((1+v^2)^{-2}\), uniformly bounded by splitting at one. Taking
\(\ell=\pi gf\) costs \(g^{3/2}w(b)w(c)|H|^5 f^{-3/2}\) up to fixed
factors after radial integration. For \(b\ge1/4\), the worst edge power
is \(x^{-3/4}\) and the fifth logarithmic moment against \(w(c)\) is
finite. For \(b<1/4\) the two edge intervals give \[
\int_{\{|e|<S,\ H\ne0\}} f^{-3/2}de
\lesssim b^{3/4}\left(\int_0^c(c/x)^{3/4}dx+4b\right)
\lesssim b^{7/4}.
\] Multiplication by \(B_0^5\) and integration in \(c=bs\) costs
\(O(b^{1/4})\) with bounded shape weights. This confirms the vanishing
radial remainder and \(\mathcal I_g\to\mathcal I_0\) without a per-fiber
majorant.

\textbf{Strong limit.} The band formula gives \(\rho_g\to\rho_0\) almost
everywhere on the common physical \((K,E)\) space. Since the densities
are nonnegative, Fatou gives \(\liminf\int\rho_g\rho_0\ge\mathcal I_0\).
Cauchy--Schwarz and the norm limit give the reverse limsup. Therefore \[
\|\rho_g-\rho_0\|_2^2\longrightarrow0,\qquad
\|A_g-A_0\|_{L^2(d\mu\,dt,\ t>0)}^2=\pi\|\rho_g-\rho_0\|_2^2 .
\] The factor is \(\pi\) because the Fourier convention has full-line
factor \(2\pi\) and the density difference is real. For
\(Q_g(T)=\int_0^T\int|A_g|^2\,d\mu\,dt\) this proves \[
\sup_{T\ge0}|Q_g(T)-Q_0(T)|
\le(\|A_g\|_2+\|A_0\|_2)\|A_g-A_0\|_2=o(1).
\tag{C1}
\]

\section{Cubic signed interference
estimate}\label{cubic-signed-interference-estimate}

On a binding fiber put \(u=a/g\), \(D_u=\sum u_j(1-\cos\theta_j)\) with
angles shifted to the upper edge, and \(E_b=W+gd\). Let
\(m_j=\mathbb E(d+D_u)^{-j}\) and \(F(s)=\mathbb E(s+D_u)^{-1}\). Then
\(m_1=1\), \(Z=Z_g=1/m_2\). Write
\(G_{\rm ac}(z)=\int\rho_g(E,K)/(z-E)\,dE\) in physical units. For
\(z=E_b+gh\), \[
gG_g(z)=\frac{F(d+h)}{1-F(d+h)}
=\frac1{1-F(d+h)}-1,\qquad
F(d+h)=1-m_2h+m_3h^2+O(h^3).
\] The local expansion is valid for each \(d>0\) and requires no uniform
radius. Subtracting \(Z/h\) leaves \(m_3/m_2^2-1\) at \(h=0\). Since
\(m_2^2\le m_1m_3\) and \(m_3\le m_2/d\), \[
0\le g Z G_{\rm ac}(E_b)
=Z\left(\frac{m_3}{m_2^2}-1\right)\le\frac{Z^2}{d}.
\tag{C2}
\] All bound-state expressions below are set to zero off the binding
region.

\subsection{Weighted bound through the thin binding
region}\label{weighted-bound-through-the-thin-binding-region}

Sort the dimensionless coordinates \(A\ge B\ge C>0\). For \(U=A,B,C\),
the event \(U(1-\cos\theta)\le d/3\) has probability at least
\(k\sqrt{d/(U+d)}\) with \(k=\sqrt{2/3}/\pi\), by taking
\(|\theta|\le\sqrt{2d/[3(U+d)]}\). On the intersection \(d+D_u\le2d\).
Independence gives \[
m_2\ge\frac{k^3}{4\sqrt d\sqrt{(A+d)(B+d)(C+d)}},
\quad
\frac{Z^2}{d}\le16 k^{-6}(A+d)(B+d)(C+d).
\tag{C3}
\] The pole equation implies \(d\le1\). Dropping both smaller deficits
yields \(1\le[d(d+2A)]^{-1/2}\), hence \(d\le1/(2A)\).

For clarity, the binding restriction follows by integrating the largest
angle at zero gap. The angular mean of \((s+A(1-\cos t))^{-1}\) is
\([s(s+2A)]^{-1/2}\) by the tangent half-angle substitution. Bound this
by \((2As)^{-1/2}\) and use \(1-\cos t\ge2t^2/\pi^2\) in the middle
angle. Then \[
2\sqrt{AB}\,F(0)\le
\int_0^\pi\operatorname{arsinh}\!\left(\frac{\sqrt{B/C}}{\sin(z/2)}\right)\frac{dz}{\pi}
\le1+\log3+\tfrac12\log(B/C).
\] Here \(\sin(z/2)\ge z/\pi\) and \(\operatorname{arsinh}v\le\log(3v)\)
for \(v\ge1\). Since binding requires \(F(0)>1\), \[
C\le h(A,B)=B\min(1,9e^2 e^{-4\sqrt{AB}}).
\]

Set \(L=M/g\), \(w_L(t)=w(t/L)\). For \(s\le L\),
\(\int_0^s w_L(t)dt=L\arcsin(s/L)\le\pi s/2\) by convexity. Layer
integration therefore bounds the weighted integral of any decreasing
nonnegative function by \(\pi/2\) times its unweighted integral. For
\(1\le A<L\), (C3) and \(C\le B\) give the following section bound, with
\(y=\sqrt{AB}\): \[
\begin{aligned}
\int_0^A w_L(B)\int_0^B w_L(C)\mathbf1_{\rm binding}\frac{Z^2}{d}\,dC\,dB
&\lesssim\int_0^A w_L(B)A(B+A^{-1})^2 B e^{-4y}\,dB\\
&=A^{-2}\int_0^A w_L(B)y^2(1+y^2)^2 e^{-4y}\,dB\\
&\lesssim A^{-2}\int_0^L w_L(B)e^{-2\sqrt{AB}}\,dB
\lesssim A^{-3}.
\end{aligned}
\] The polynomial times \(e^{-2y}\) is bounded and the remaining
unweighted exponential integrates to \(1/(2A)\) on the half-line. This
order of estimates retains the endpoint weight even if \(h(A,B)\)
reaches \(L\). Finally
\(\int_1^L w_L(A)A^{-3}dA\le\int_1^L w_L(A)A^{-2}dA=\sqrt{1-L^{-2}}\)
for \(L\ge1\). For \(A\le1\) the product in (C3) is bounded and the
initial-interval weight estimate applies in all three coordinates.

Changing \(a=gu\) in the exact momentum law now gives \[
\int_{\rm binding}g Z G_{\rm ac}(E_b)\,d\mu
\le6\left(\frac{g}{2\pi}\right)^3
\int_{0<C<B<A<L}\mathbf1_{\rm binding}\frac{Z^2}{d}
w_L(A)w_L(B)w_L(C)\,dA\,dB\,dC
=O(g^3).
\tag{C4}
\]

\section{From the signed primitive to the uniform tolerance
law}\label{from-the-signed-primitive-to-the-uniform-tolerance-law}

Define \(Q_g(T)=\int_0^T\int |A_g|^2d\mu\,dt\). In each dimension, the
established norm limit and common pointwise convergence of the
nonnegative densities give strong joint energy-space \(L^2\) convergence
(Fatou applied to \(\rho_g\rho_0\) and then Cauchy-\/-Schwarz).
Plancherel gives the same time-space convergence, with factor \(\pi\) on
the positive time axis. Consequently \(\sup_T|Q_g(T)-Q_0(T)|\to0\).

Expansion gives \(T(\overline P_g(T)-p_g)=Q_g(T)+H_g^{\rm int}(T)\),
where \[
H_g^{\rm int}(T)=2\int_{\rm binding} Z_g\int\rho_g(E,K)\,
\frac{\sin((E_b-E)T)}{E_b-E}\,dE\,d\mu .
\] This is the real signed correction. Interchanging the finite-time
integrals is justified by bounded total mass. Its absolute value after
time integration is at most \(2\int Z_gG_{\rm ac}(E_b)d\mu\), bounded
above in each dimension by the corresponding result. No pointwise sign
or monotonicity is used.

Because \(Q_0(T)\) tends increasingly to \(I_n\), for any
\(R_g\to\infty\) the quantity \(T(\overline P_g(T)-p_g)\) tends
uniformly to \(I_n\) on \(T\ge R_g\). Given \(0<\eta<1/2\), take
\(T_\pm=(1\pm\eta)I_n/(\delta p_g)\) and \(R_g=I_n/p_g\). Uniformly over
the stated \(\delta\) interval, \(T_-\ge R_g\to\infty\). For small
enough \(g\) the primitive differs from \(I_n\) by strictly less than
\(\eta I_n\) at every such time. Thus the criterion fails at \(T_-\),
excluding every earlier starting time. At and after \(T_+\) its absolute
value is below \((1+\eta)I_n\le\delta p_gT\), so \(T_+\) is admissible.
Sending \(\eta\) to zero proves the uniform assertion.

For a fixed hopping \(J>0\) instead of one, set \(g'=g/J\) and
\(t'=Jt\). The dimensionless constants above give the plateau
\(C_n(g/J)^n(1+o(1))\) and the physical tolerance time
\(J^{-1} I_n/[C_n\delta(g/J)^n](1+o(1))\). This threshold is a two-particle,
infinite-lattice result; no finite-density or single-fiber timing
estimate is implied.

\section{A finite square torus: pole transfer and a diagonal-ensemble criterion}
\label{sec:torus}
On a physical periodic $L\times L$ square, without an average over
boundary conditions, let $P_{g,L}(t)$ denote the same summed on-site
probability and $P_{\mathrm{diag}}(g,L)$ its infinite-time Cesaro
average. Split this into $P_{\mathrm{pole}}$ from the upper exterior
scalar atom of each total-momentum fiber and $P_{\mathrm{rest}}$ from
the other atoms. Then
\[
 \frac{P_{\mathrm{pole}}(g,L)}{g^2}\to C_2
 \quad(g\downarrow0,\ Lg\to\infty),
 \qquad
 \frac{P_{\mathrm{diag}}(g,L)}{g^2}\to C_2
 \quad(g\downarrow0,\ Lg^2\to\infty),
\]
where $C_2$ denotes the thermodynamic square-lattice pole constant.
The second scale is sufficient, not asserted necessary. These are
not bounds on the last time a tolerance is violated in the torus.

\paragraph{Exact fibers.}
For $K_i=2\pi m_i/L$ in principal coordinates, put
$a_i=4\cos(K_i/2)$. Common translations give each $K$ weight $L^{-2}$
and relative input the origin. The free relative dispersion is
$-a_1\cos(2\pi n_1/L-K_1/2)-a_2\cos(2\pi n_2/L-K_2/2)$
on the $L^2$ grid. The momentum fixes the relative boundary phases;
there is no imposed external twist. The symmetric restriction
leaves the contact spectral measure unchanged. The scalar free
resolvent $G_{0,L}$ is the empirical average with repeated energies
combined, and the perturbed resolvent is $G_{0,L}/(1-gG_{0,L})$.
It has one visible root in every distinct-energy gap and a unique
upper exterior root, with weight $w(\lambda)=-1/(g^2G_{0,L}'(\lambda))$.
A flat fiber has just one contact atom at $g$. By Parseval and
fiberwise time averaging,
$P_{\mathrm{diag}}=L^{-2}\sum_K\sum_\lambda w(\lambda)^2$.
Equal energies in distinct $K$ sectors do not interfere; all equal
energies within one sector are treated as spectral-projector weights.

\paragraph{Compact corner and discrete tails.}
Scale the hoppings as $A=a_1/g$, $B=a_2/g$ and use angles measured
from the continuous upper edge. The relative grids are integral or
half-integral, with closest point within $\pi/L$ of that edge.
On $0\le A,B\le R$ the continuous scaled gap is uniformly positive
by comparison with the root at $(R,R)$. Thus the inverse denominator
and its square converge uniformly by positive-gap Riemann sums
for both parities, and monotone bracketing yields convergence of
the discrete exterior weight $Z_{g,L}$ to $Z(A,B)$ uniformly on
each compact scaled corner.

For tails sort $A\ge B$, $A\ge1$, and let $\Delta>0$ be the
actual discrete gap. Couple a pair of continuous uniform angles
$t_j$ to their nearest grid points $\theta_j$; write $\theta_{j,*}$
for a point closest to zero. At the pole, $\mathbb E_L F=1$ and
$Z_{g,L}=(\mathbb E_L F^2)^{-1}$ for
\[
 F=\big[\Delta + A(\cos\theta_{1,*}-\cos\theta_1)
                  + B(\cos\theta_{2,*}-\cos\theta_2)\big]^{-1}.
\]
Only an $O(L^{-1})$ fraction of cells have either
$|\theta_j|<4\pi/L$. Outside these cells,
$\cos\theta_{j,*}-\cos\theta_j\ge c(1-\cos t_j)$ with $c=1/8$,
by $|\theta_{j,*}|\le |\theta_j|/4$, $|t_j|\le5|\theta_j|/4$,
and the quadratic cosine comparisons.
Put $Y=c[A(1-\cos t_1)+B(1-\cos t_2)]$ and choose $\eta>0$
such that $\mathbb E(\eta+Y)^{-1}=1/4$.
Off the exceptional cells and $Y<\eta$, one has
$F\le 1/Y\le2/(\eta+Y)$. Thus at least half of the pole mean
lies on this union and Cauchy--Schwarz bounds
$Z_{g,L}\le4[O(L^{-1})+\Pr(Y<\eta)]$.

The continuous gap bound follows by integrating the larger
angle with coefficient $U$, and using $1-\cos(\pi s)\ge2s^2$
for the smaller coefficient $V>0$:
$1\le\operatorname{arsinh}(\sqrt{2V/d})/(2\sqrt{UV})$.
Hence $d\le[2U(1+2UV/3)^2]^{-1}$ using the cubic lower term
of $\sinh$. For $V=0$ the exact one-angle gap is at most
$1/(2U)$. Scaling this estimate in the equation for $\eta$
gives $\eta\le C/[A(1+AB)^2]$. The larger angle alone bounds
$\Pr(Y<\eta)\le C/[A(1+AB)]$. This gives an exterior-weight
bound $C/L+C/[A(1+AB)]$ without substituting any continuum
gap for the finite one.

In total momentum use $u=2\operatorname{dist}(K_1,\pi)/g$ and
the analogous $v$. Then $A=4\sin(gu/4)/g\in[(2/\pi)u,u]$.
The mesh of each half-branch has spacing $h=4\pi/(Lg)$, with
initial point zero or $h/2$. Compact rescaled sums converge to
the $dA\,dB/(4\pi^2)$ corner integral. The squared $C/L$
term contributes $O((Lg)^{-2})$ after dividing by $g^2$;
for the remaining tail sort $u\ge v$ and use
$h\sum_v(1+c_0uv)^{-2}\le h+(c_0 u)^{-1}$.
The outer $u^{-2}$ factor makes the sum above $u>R$
at most $C(h/R+R^{-2})$. This proves tightness and the stated
same exterior constant at $Lg\to\infty$.

\paragraph{A positive time-window bound for all atoms.}
The triangular average
$2T^{-1}\int_0^T(1-t/T)P_{g,L}(t)dt$
has nonnegative frequency kernel
$[\sin((\lambda-\lambda')T/2)/((\lambda-\lambda')T/2)]^2$,
so it bounds the exact diagonal ensemble from above.
In the original two-particle position coordinates the
truncated exponential through degree $N=\lfloor(L-1)/3\rfloor$
has support in $[-N,N]^4$. Reduction modulo $L$ is injective
there, preserves contact equality and all path weights, and
therefore preserves the truncated same-site probability.
Both Hamiltonian norms are at most $8+g$. Taking $T=N/100$
for $g\le1$ makes the full probability remainder
$O(e^{-cL})$ uniformly on $[0,T]$, by the factorial
bound on the exponential tail. In infinite volume the
square-lattice primitive $\int_0^t(P_g(s)-p_g)ds$ is
uniformly bounded by the continuum-square and interference
estimates; integration by parts in the triangular average
gives error at most $C/T$. Consequently
\[
 P_{\mathrm{pole}}(g,L)\le P_{\mathrm{diag}}(g,L)
       \le p_g+C/L+Ce^{-cL}.
\]
Together with pole transfer, this proves the $Lg^2\to\infty$
criterion. The positive window retains nearby unequal levels,
so its error is not a lower bound on the nonexterior diagonal
weight.

\paragraph{Beyond the locality scale.}
One can improve the full sufficient condition to
\begin{equation}\label{eq:improvedfinite}
        L^{9/7}g^2/\log(2L)\to\infty .
\end{equation}
We give the additional estimates. Let $a\ge b$ be the two unscaled
hoppings after sorting, and let
\[
 u_{a,\sigma}(t)=L^{-1}\sum_{j=0}^{L-1}
          e^{iat\cos(2\pi(j+\sigma)/L)},\quad \sigma\in\{0,1/2\}.
\]
The exact free return is the product of the two factors.
The estimates below are uniform in the two parity choices.
First,
\begin{equation}\label{eq:torusgap}
 \int_0^T |u_{a,\sigma}(t)|^2dt
      \le C[T/L+a^{-1}\log^2(2L)]\quad (a>0).
\end{equation}
Group identical cosine values first, with each weight at most
$2/L$. The equal-energy terms contribute at most $2T/L$.
List the distinct angle distances as $2\pi(j+\sigma)/L$ in
$[0,\pi]$. The cosine gap for $k>j$ is bounded below by a
positive constant times $(k-j)\min(j+k+2\sigma,L-j-k-2\sigma)/L^2$.
For each fixed $k-j$, the sum of reciprocals of the minimum
is logarithmic in $L$, by two endpoint harmonic sums. Integration
of the oscillatory phase gives at most the inverse gap times
$2/a$. Multiplying by the weights and summing over gaps gives
the two logarithms in \eqref{eq:torusgap}.

Second, for $x=at\ge1$,
\begin{equation}\label{eq:torusosc}
 |u_{a,\sigma}(t)|\le
 C[x^{-1/3}+x^{2/3}/L+4^{-L}].
\end{equation}
The Fourier coefficients $c_n(x)$ of $e^{ix\cos\theta}$ obey
$|c_n(x)|\le Cx^{-1/3}$ uniformly in $n$: excise
$|\cos\theta|<x^{-1/3}$ and apply a second derivative bound on
the finitely many remaining arcs. That bound follows by
splitting at $|\phi'|=\sqrt{\inf|\phi''|}$ and integrating by
parts on monotone-derivative segments. For $|n|\ge4ex$, $|n|\ge1$,
the Taylor expansion in $ix\cos\theta$ starts at degree $|n|$
for this coefficient and gives $|c_n(x)|\le 2\,4^{-|n|}$.
The exact grid average sums the aliases
$c_{mL}(x)e^{2\pi i m\sigma}$. There are $O(1+x/L)$ aliases
below the exponential tail, proving \eqref{eq:torusosc}.
For $t\le L/100$ the nonzero aliases are exponentially small
since $a\le4$. The continuous factor $c_0(at)=J_0(at)$
is bounded by $C(1+at)^{-1/2}$ by the elementary stationary-phase
split at distance $(at)^{-1/2}$, so the early product
squared integral is at most $C/\sqrt{ab}+O(Le^{-cL})$.

For nonzero hoppings, the exact distance mesh gives
$\langle a_j^{-1/2}\rangle_L\le C$ and
$\langle a_j^{-1}\rangle_L\le C\log(2L)$, excluding zero values,
where $\langle\cdot\rangle_L=L^{-2}\sum_K$. The truncated
one-coordinate sum of $a_j^{-1/2}$ over $0<a_j<s$ is
$O(\sqrt s)$, including the empty case. Sum in one coordinate,
then split the other at $r$, to get
\begin{equation}\label{eq:torussmall}
 \left\langle (ab)^{-1/2}{\bf1}_{0<ab<r}\right\rangle_L
 \le C\sqrt r[1+\log(1/r)] \quad(L^{-1}\lesssim r\le1).
\end{equation}

Take $r=L^{-4/7}$ and $T=L^{9/7}$. If $g>L^{-13/28}$ the
previous $Lg^2\to\infty$ proof already applies. Otherwise, in
the region $ab\ge r$ the exact scalar Duhamel equation reads
$U=U_0-ig U_0*U$ on $[0,T]$, with $U_0$ the free product.
By Cauchy--Schwarz and \eqref{eq:torusgap},
\[
 \|U_0\|_{L^1(0,T)}
 \le C\sqrt{(T/L+\log^2(2L)/a)(T/L+\log^2(2L)/b)}
 \le C L^{3/7}\log^2(2L).
\]
The factor $g$ times this tends uniformly to zero on this branch,
so the convolution inequality gives
$\|U\|_{L^2(0,T)}\le2\|U_0\|_{L^2(0,T)}$; no truncation in
$gt$ is used. The averaged early squared integral of $U_0$ up
to $L/100$ is bounded. From that point up to $T$, the larger
hopping satisfies $a\ge L^{-2/7}$ and \eqref{eq:torusosc} gives
$|u_{a}|^2\le C L^{-2/7}$. Apply \eqref{eq:torusgap} to $b$
and average $1/b$ to bound the late squared integral by
$C L^{-2/7}[L^{2/7}+\log^3(2L)]=O(1)$.
The positive triangular window of duration $T$ now bounds the
\emph{entire} diagonal weight from $ab\ge r$ by $C L^{-9/7}$.

For $0<ab<r$, use the short window $T_0\asymp L$ instead and
compare the finite scalar amplitude at each sampled $K$ with
the infinite relative lattice at exactly that $K$. Their contact
moments up to degree $\lfloor(L-1)/3\rfloor$ agree: no nonzero
winding can enter and the local contact terms coincide, for
either seam phase. The previous factorial estimate gives
exponential error throughout the short window. Write the infinite
amplitude as its exterior pole plus $A_g(t,K)$. The
square-lattice density estimate above gives
$\int_0^\infty|A_g(t,K)|^2dt\le C/\sqrt{ab}$ for $a,b>0$.
Thus in the joint normalized triangular time and restricted
momentum norm the continuum part has squared norm
$Q_B\le C L^{-9/7}\log(2L)$ by \eqref{eq:torussmall}, and the
pole part has squared norm
$S_B=\langle{\bf1}_{0<ab<r}Z(a_1/g,a_2/g)^2\rangle_L=O(g^2)$.
The compact convergence and two squared tail bounds of the
previous proof give
$L^{-2}\sum_K|Z_{g,L}(K)^2-Z(a_1/g,a_2/g)^2|=o(g^2)$
when $Lg\to\infty$; consequently the actual finite exterior
contribution on this moving subset is $S_B+o(g^2)$.
Minkowski bounds the square root of its entire diagonal weight
by $\sqrt{S_B}+\sqrt{Q_B}+Ce^{-cL}$, so the nonexterior portion
is $o(g^2)$ under \eqref{eq:improvedfinite}.

On the exact collapsed axes, the positive nonexterior weights
are each $O(L^{-1})$. Indeed a normalized contact-visible
eigenvector obeys the free 1D recurrence off the origin and
is a linear combination of $\cos(j\theta),\sin(j\theta)$
on the length-$L$ segment. Its norm squared is at least
$cL$ times its origin amplitude squared: away from the edges
the geometric-sum Gram estimate applies, and for
$L\min(\theta,\pi-\theta)\le4$ the rescaled Gram matrix of
$\cos(sx),\sin(sx)/s$ on $[0,1]$ has uniformly positive smallest
eigenvalue (affine endpoint at $s=0$). There are at most $2L$
axis momenta; the remaining contribution is $O(L^{-2})$,
and the flat fiber contributes only to the pole.
These cases prove \eqref{eq:improvedfinite} with the same
square constant. For example $g=L^{-3/5}$ is now allowed,
although $Lg^2$ tends to zero. No necessity for the new
sufficient exponent or logarithm is established; the full
diagonal claim under $Lg\to\infty$ alone is still open.

\subsection{A sharper full plateau window}
The full finite-torus conclusion in this section also holds under
\[
 \frac{L^{7/5}g^2}{\log(2L)}\longrightarrow\infty .
\]
The new estimate does not assume a uniform free energy spacing.
For \(x\ge1\), and either physical one-coordinate shift \(\sigma\),
the exact Fourier alias representation gives the improved bound
\begin{equation}\label{eq:aliasimproved}
 \left|L^{-1}\sum_{j=0}^{L-1}
  e^{ix\cos(2\pi(j+\sigma)/L)}\right|
 \le C\left[x^{-1/3}+\frac{\sqrt x}{L}
                 +\frac{\log(2+x)}L+4^{-L}\right].
\end{equation}
Here the individual Fourier coefficients are \(i^nJ_n(x)\).
For all \(n\) the uniform \(O(x^{-1/3})\) bound is the same
second-derivative split as above. If \(0\le |n|<x\), the sharper
bound \(C(x^2-n^2)^{-1/4}\) follows in the phase
\(x\sin\theta-|n|\theta\). Put \(\alpha=\arccos(|n|/x)\) and
\(D=x\sin\alpha\). For \(D\le x^{2/3}\) the uniform bound suffices.
Otherwise the modulus of the second derivative is at least \(D/2\)
on \([\alpha/2,\pi-\alpha/2]\). The first derivative is monotone
and has modulus at least \(cD^2/x\) and \(cx\) on the remaining
two positive-half intervals, respectively. Together these give
\(O(D^{-1/2}+x/D^2+x^{-1})=O(D^{-1/2})\); the negative half has
the same bound. Excluding the nearest
inner alias at each turning edge, the distance of the remaining
inner aliases is bounded below successively by \(jL\); hence their
sum is bounded by
\(C x^{-1/4}L^{-1/4}\sum_{j\le x/L}j^{-1/4}
 \le C\sqrt x/L\).
The nearest aliases on each side cost \(O(x^{-1/3})\).
For the other outer aliases, integration by parts on monotone pieces
of the phase derivative gives \(C/(|n|-x)\); through \(|n|\le4ex\)
their sum is \(O(\log(2+x)/L)\). Beyond this the Taylor-series tail
used above applies. The shift contributes only a phase of unit
modulus. In particular an alias landing exactly at \(|n|=x\)
does not introduce any arithmetic qualification.

Take the product cutoff \(r=L^{-4/5}\) and long window \(T=L^{7/5}\).
On \(ab\ge r\) put \(a=\max(a,b)\) after relabeling, so
\(a\ge L^{-2/5}\). The exact one-dimensional time-integral bound
\eqref{eq:torusgap} yields
\[
 \|U_0\|_{L^1(0,T)}
 \le C\sqrt{(T/L+\log^2(2L)/a)(T/L+\log^2(2L)/b)}
 \le C L^{3/5}\log^2(2L).
\]
The last step expands the product and uses \(ab\ge r\).
On the branch \(g\le L^{-31/50}\), the exact Duhamel convolution
therefore preserves the \(L^2\) norm up to a factor two.
For \(g>L^{-31/50}\) the previous full criterion already applies,
since \(9/7-62/50>0\).

The early part of the free squared time integral still has bounded
physical momentum average, exactly as above. From \(L/100\) to
\(T\), \(a t\ge c L^{3/5}\), and \eqref{eq:aliasimproved} gives
\(|u_a(t)|^2\le C L^{-2/5}\). Apply \eqref{eq:torusgap}
to the other factor and average \(\langle b^{-1}\rangle\)
over nonzero hoppings; the late squared integral is again bounded.
The positive triangular window now bounds the entire diagonal
contribution on \(ab\ge r\) by \(C L^{-7/5}\).
On \(0<ab<r\) keep the original short locality window and
subtract the true exterior weight. The continuum error there is
\(O(L^{-1}\sqrt r\,\log(2L))=O(L^{-7/5}\log(2L))\);
absolute transfer of the exterior weights controls the moving
subset without a sign assumption. The cross term is
\(O(g\sqrt{L^{-7/5}\log(2L)})=o(g^2)\) under the displayed
growth condition. The original \(O(L^{-2})\) bound on the
collapsed axes is unchanged. These sectors exhaust the discrete
torus and prove the full criterion. No assertion under \(Lg\to\infty\)
alone follows from this estimate.

\subsection{Weighted time averaging}
For each fixed \(\gamma\in(1,3/2)\) the full square-torus result is
\begin{equation}\label{eq:weightedcriterion}
 P_{\mathrm{diag}}(g,L)/g^2\longrightarrow C_2
 \quad\text{if}\quad g\longrightarrow0,\qquad
 L^\gamma g^2/\log(2L)\longrightarrow\infty .
\end{equation}
The new step is to integrate the turning-point term of
\eqref{eq:aliasimproved} before taking a time supremum.
Let \(\ell=\log(2L),\,T=L^\gamma,\,s=L/100,\,r=L^{-2(\gamma-1)}\).
On \(ab\ge r\) with \(a\ge b\), \(at\ge1\) for \(t\ge s\) and
large \(L\). Write \(B_b(t)=\int_0^t |u_b(v)|^2\,dv\).
Integration by parts and \eqref{eq:torusgap} give
\[
 \int_s^T t^{-2/3}dB_b(t)
 \le T^{-2/3}B_b(T)+\tfrac23\int_s^T t^{-5/3} B_b(t)\,dt
 \le C\bigl(T^{1/3}/L+s^{-2/3}\ell^2/b\bigr).
\]
The squared \((at)^{-1/3}\) term thus costs at most
\(C(T^{1/3}/L+L^{-2/3}\ell^3)\) after averaging.
Before sorting, the momentum mesh is a product. The restricted
average of \(a^{-2/3}/b\) on \(0<b\le a\) is bounded by the
product of the unrestricted one-coordinate means of \(a_j^{-2/3}\)
and \(a_j^{-1}\), up to the two sorting possibilities. Those means
are \(O(1)\) and \(O(\ell)\); the average of \(a^{-2/3}\) alone is
bounded by the same mesh. The squared \(\sqrt{at}/L\) term costs
\(C(T^2/L^3+T\ell^3/L^2)\) by \(a\le4\) and
\eqref{eq:torusgap}. The remaining squared terms cost
\(C(\ell^2/L^2+16^{-L})(T/L+\ell^3)\).
The early part \([0,s]\) stays bounded after averaging, as before.
Thus the full free squared time integral on \(ab\ge r\) still has
bounded momentum average.
On this sector \eqref{eq:torusgap} gives
\(\|U_0\|_1\le C L^{3(\gamma-1)/2}\ell^2\):
in the product of the one-direction bounds, use
\(a^{-1}+b^{-1}\le 8/r\) and \((ab)^{-1}\le r^{-1}\).
For \(g\le L^{-\theta}\) with \(\theta>3(\gamma-1)/2\), Duhamel
absorption and the positive triangular window bound the entire
weight on the sector by \(CL^{-\gamma}\). On \(0<ab<r\) the unchanged
short-window argument uses \(Q_B\le CL^{-1}\sqrt r\,\ell
=CL^{-\gamma}\ell\), valid since \(r\ge L^{-1}\). Absolute transfer
of the pole weights on the moving subset and the \(O(L^{-2})\)
axis bound are unchanged. In all uses of pole transfer,
\eqref{eq:weightedcriterion} implies \(Lg\to\infty\).
If a full exponent \(\gamma_0\) is already proved, choose
\(3(\gamma-1)/2<\theta<\gamma_0/2\), possible when
\(\gamma<1+\gamma_0/3\). The opposite branch \(g>L^{-\theta}\)
then obeys the \(\gamma_0\) criterion outright. Starting with
\(\gamma_0=7/5\), the sequence \(\gamma_j=3/2-2^{-j}/10\) meets
the strict step condition. For any prescribed \(\gamma<3/2\), a
finite step exceeds it and the hypothesis at \(\gamma\) implies
that step's hypothesis. This iteration does not reach its endpoint. We now attain that
power by choosing the duration and cutoff as functions of \(g\).

\subsection{The endpoint power with logarithmic loss}
On the same physical square torus, as \(g\to0\) we have
\begin{equation}\label{eq:endpointplateau}
  P_{\mathrm{diag}}(g,L)/g^2\longrightarrow C_2
  \quad\text{whenever}\quad
  X:=\frac{L^{3/2}g^2}{\ell^2}\longrightarrow\infty,
  \qquad \ell=\log(2L).
\end{equation}
For \(g>L^{-69/100}\) the \(7/5\) theorem applies since
\(L^{7/5}g^2/\ell\ge L^{1/50}/\ell\).
On the complementary branch take
\[
 h=\min\{\sqrt X,\ell\},\qquad T=h/g^2,\qquad
 r=\ell^2h^2/L .
\]
Then \(h\to\infty\), \(h/X\to0\), \(L/100\le T\le L^{3/2}\)
and \(L^{-1}\le r\le1\) eventually. The Stieltjes calculation of
the preceding subsection bounds the momentum average of the free
squared time integral by a constant for these parameters.
Indeed, on \(ab\ge r\) with \(a\ge b\), the condition \(at\ge1\)
for late times follows from \(a\ge\sqrt r\) and \(t\ge L/100\).
The late bound is uniform through \(T=L^{3/2}\), including the term
\(T^2/L^3\); the other estimates did not use the particular
power-law choice for \(r\).

Using \(a^{-1}+b^{-1}\le 8/r\), the one-coordinate integrals give
\[
 g\|U_0\|_1\le C\left(\frac{gT}{L}
    +g\ell\sqrt{\frac{T}{Lr}}+\frac{g\ell^2}{\sqrt r}\right)
 \le C\left(\frac{L^{-1/4}}{\ell}
    +h^{-1/2}+\frac{L^{-19/100}\ell}{h}\right)=o(1).
\]
For the first term use \(h\le\sqrt X\); the last uses the branch
condition on \(g\). Exact Duhamel absorption and the positive
triangular window now bound the entire diagonal contribution
on this sector by \(O(1/T)=o(g^2)\).
On \(0<ab<r\) the same short window gives continuum error
\(Q_B\le C L^{-1}\sqrt r\,\ell=C L^{-3/2}\ell^2 h=o(g^2)\)
and cross-term error \(O(g\sqrt{Q_B})=o(g^2)\).
Since \(Lg\to\infty\), the absolute pole transfer controls its
moving restriction and the exterior plateau coefficient. The
axis remainder is \(O(L^{-2})=o(g^2)\), with the flat fiber
counted only in the exterior contribution. This proves
\eqref{eq:endpointplateau} along either branch and hence on general
joint paths.

For example, the result permits \(g=L^{-3/4}\log^{1+\varepsilon}(2L)\)
for every fixed \(\varepsilon>0\), which cannot be certified
by any fixed smaller power. The power and the logarithmic loss
are sufficient, not necessary; the full conclusion under
\(Lg\to\infty\) alone is not established.

\subsection{The sharper one-direction time integral}
On either physical shift, group equal cosines first. Write \(u_a(t)=
\sum_j p_j e^{it\lambda_j}\), where the energies are distinct and
\(p_j\le2/L\). With \(\Delta_j=\min_{k\ne j}|\lambda_j-\lambda_k|\),
the adjacent-gap cosine identity gives
\(\Delta_j\ge c a L^{-2}\min(j,N+1-j)\) for the ordered
\(N\) distinct energies (indexed from 1). Indeed the angular
distances form a consecutive mesh with spacing \(2\pi/L\) in
\([0,\pi]\), starting at \(0\) or \(\pi/L\), and the sine of the
midpoint of adjacent angles is comparable to their nearer endpoint
distance. This covers the integer and half-integer shifts on both
parities of \(L\).

Applying the real-line weighted Hilbert inequality of
\href{https://personal.science.psu.edu/rcv4/personal/Publications/s2-8-1-73.pdf}{Montgomery and Vaughan,
Theorem 2} separately to \(p_j e^{iT\lambda_j}\) and \(p_j\) bounds
the integrated off-diagonal Gram sum by \(C\sum_j p_j^2/\Delta_j\).
The latter is bounded by \(C\log(2L)/a\), by the endpoint harmonic
sum. Writing \(\ell=\log(2L)\), this gives
\begin{equation}\label{eq:gramone}
 \int_0^T |u_a(t)|^2\,dt\le C(T/L+\ell/a).
\end{equation}
A one-point grid needs only the diagonal term and is absorbed
into the absolute constant for bounded \(L\). The logarithm cannot
be dropped in this uniform one-direction bound: at \(T=L/a\),
the positive triangular kernel counts pairs \(j,j+d\) with
\(\sqrt L\le j\le cL\), \(1\le d\le c L/j\) near one endpoint.
Their phase differences are bounded by \(C c\), their number is
\(\gtrsim L\ell\), and each weight product is at least \(L^{-2}\).
Thus the time integral is \(\gtrsim\ell/a\). This is a free
one-direction lower bound, not a lower bound on the interacting
plateau.

\section{Winding cancellation and the extended free horizon}\label{winding-cancellation-and-the-extended-free-horizon}

The full free contact return, averaged over the physical square-torus momenta, has a uniformly bounded time integral of its squared modulus up to \(T_*=L^{301/200}\). The proof uses both native parity grids and retains every positive and zero hopping. The oscillatory-sum inputs are Theorem 2.2 and Lemma 2.5 of \href{https://beckassets.blob.core.windows.net/product/readingsample/666252/9780521339278_excerpt_001.pdf}{Graham and Kolesnik, \emph{Van der Corput's Method of Exponential Sums}, Cambridge University Press (1991)}.

Let the one-body ring Hamiltonian be \(h_L=-(S+S^*)\), with periodic shift \(S\). Use \(k_n=2\pi n/L\) and representatives \(K_m\in[-\pi,\pi)\) of \(2\pi m/L\). Write
\[
 \psi_z(t)=\langle z,e^{-ith_L}0\rangle
       =\frac1L\sum_{n\bmod L} e^{ik_n z+2it\cos k_n}.
\]
In a physical one-coordinate total-momentum fiber, the exact two-body free contact return is
\[
 \begin{aligned}
 u_m(t)
 &=\frac1L\sum_{n\bmod L}
        e^{2it[\cos k_n+\cos(K_m-k_n)]}\\
 &=\frac1L\sum_{n\bmod L}\exp(ia_m t\cos(k_n-K_m/2)),
 \quad a_m=4\cos(K_m/2)\ge0 .
 \end{aligned} \tag{W.2}
\]
The shift is \(\sigma_m=-m/2\bmod1\) for the chosen integer representative \(m=LK_m/(2\pi)\), as in the physical twists above. Relabeling by \(m+L\) changes the sign convention of the cosine coefficient and corresponding angle by \(\pi\) but not the first expression in (W.2). For even \(L\), \(K_m=-\pi\) is the one zero-hopping fiber, \(u_m=1\); there is none for odd \(L\).

The pointwise \textbf{complex square} has the Fourier series
\[
 \psi_z(t)^2=\frac1L\sum_{m\bmod L} e^{iK_m z}u_m(t).
\]
This follows by grouping \(n+n'\bmod L=m\) in the product of the two Fourier sums. Discrete Parseval with this normalization gives
\[
 P_L(t):=\sum_z|\psi_z(t)|^4
     =\sum_z|\psi_z(t)^2|^2
     =\frac1L\sum_m |u_m(t)|^2. \tag{W.3}
\]
Using the Fourier transform of \(|\psi_z|^2\) instead would involve an energy difference and is not the derivation of (W.2).

On the actual square torus, the independent Cartesian directions give \(U_{0,K}(t)=u_{m_1}(t)u_{m_2}(t)\). Since the full physical momentum set is the Cartesian product and the parity of each factor is assigned by its own momentum,
\[
 \frac1{L^2}\sum_K |U_{0,K}(t)|^2
 =\left(\frac1L\sum_m |u_m(t)|^2\right)^2=P_L(t)^2. \tag{W.4}
\]
No phase-randomization, product-cutoff, twist averaging, or thermodynamic limit was used. The symmetric two-boson contact scalar measure agrees with the unrestricted product expression for this freely evolved symmetric initial vector.

\subsection{Bounded early integral and the needed late estimate}\label{bounded-early-integral-and-the-needed-late-estimate}

Let \(\ell=\log(2L)\). Indexing positive \(a_m\) by the distance of \(K_m\) from the band-collapse point gives, with multiplicity at most two, \(a_m\asymp j/L\), \(1\le j\le C L\); for odd \(L\) the distance can be half a mesh unit and remains comparable. This follows from \(a_m=4\sin((\pi-|K_m|)/2)\) and the sine bounds on \([0,\pi/2]\). Hence
\[
 \frac1L\sum_{a_m>0}a_m^{-2/3}\le C,\qquad
 \frac1L\sum_{a_m>0}a_m^{-1}\le C\ell. \tag{W.5}
\]
The single-logarithm one-direction primitive, for each positive \(a_m\), is
\[
 \int_0^T|u_m(t)|^2dt\le C(T/L+\ell/a_m).
\]
The single possible collapsed direction contributes \(T/L\) to the averaged integral. Averaging yields
\[
 \int_0^T P_L(t)dt\le C(T/L+\ell^2) \quad (T\ge0). \tag{W.6}
\]
The weighted estimate of Section 10.2 works on all positive hoppings: for \(at<1\) use \(1\le(at)^{-1/3}\) in the squared envelope before the same Stieltjes step. It gives
\(\int_0^{L^{3/2}} P_{L,+}(t)^2dt\le C\), where \(P_{L,+}=L^{-1}\sum_{a_m>0}|u_m|^2\): its square equals exactly the old product of the noncollapsed directions. Because \(P_L=P_{L,+}+\mathbf1_{2\mid L}/L\),
\[
 \int_0^{L^{3/2}} P_L(t)^2dt\le C. \tag{W.7}
\]
Thus we only need a late bound on \(P_L\) on \([L^{3/2},T_*]\) which beats \(L^{-1/2-\epsilon}\); combining it with (W.6) suffices. The old absolute alias bound gives an \(x/L^2\) term in the squared amplitude with \(x=a_m t\), and would only give the cost \(T^2/L^3\), not a lower obstruction. We now derive a strict power saving in that term.

\subsection{Exact winding expansion and elementary alias estimates}\label{exact-winding-expansion-and-elementary-alias-estimates}

Write \(u_\sigma(x)=L^{-1}\sum_{n\bmod L}e^{ix\cos(2\pi(n+\sigma)/L)}\), \(x\ge0\). The Fourier expansion of the complex exponential gives
\[
 u_\sigma(x)=\sum_{q\in\mathbb Z}i^{qL}J_{qL}(x)e^{2\pi i q\sigma},
 \quad J_n(x)=\frac1{2\pi}\int_{-\pi}^{\pi}
      e^{i(x\sin\theta-n\theta)}d\theta. \tag{W.8}
\]
These are Fourier coefficients (shift the sine by \(\pi/2\)); averaging over the shifted mesh selects precisely multiples of \(L\). Smoothness gives absolute convergence. Since \(J_{-n}=(-1)^n J_n\), the \(i^n J_n\) coefficient is even in \(n\). For the physical twists the \(q\) and \(-q\) factors coincide; equivalently we can handle both signs separately with linear phase. The \(q=0\) term occurs once.

We record the following estimates for \(x\ge1\), \(n\ge0\) integer:
\[
 \begin{array}{ll}
 |J_n(x)|\le C x^{-1/3},&\text{all }n,\\
 |J_n(x)|\le C(x^2-n^2)^{-1/4},&0\le n<x,\\
 |J_n(x)|\le C/(n-x),&n>x,\\
 |J_n(x)|\le Cx/n^2,&n\ge2x.
 \end{array} \tag{W.9}
\]
Here is a short verification. For the first bound, the set
\(|\cos\theta-n/x|\le x^{-2/3}\) has total length \(O(x^{-1/3})\) uniformly in \(n/x\), by the square-root modulus of the inverse cosine at its endpoints. On its complement the phase derivative has magnitude at least \(x^{1/3}\) and is monotone on each half circle. The monotone first-derivative integral bound (integration by parts with total variation of the inverse derivative) applies to a bounded number of intervals. For the second, let \(\theta_0=\arccos(n/x)\), \(s_0=\sin\theta_0\). If \(s_0\le C_0 x^{-1/3}\), the first bound is already at most \(C(xs_0)^{-1/2}\). Otherwise peel off intervals of radius \(w_0=(xs_0)^{-1/2}\) about the two stationary points, with \(C_0\) sufficiently large so \(w_0\ll s_0\); on the complement the derivative is monotone in finitely many pieces and at least \(c xs_0w_0\). The length and derivative bounds both give \(C(xs_0)^{-1/2}\), as desired. For \(n>x\), the phase derivative has constant sign and absolute magnitude at least \(n-x\), so the same first-derivative estimate applies. Finally for \(n\ge2x\), integrate by parts once on the full circle: the boundary terms cancel for integer \(n\), and \(\int |x\sin\theta|/(n-x)^2 d\theta=O(x/n^2)\).

These imply the old absolute form
\[
 |u_\sigma(x)|\le C[x^{-1/3}+\sqrt{x}/L+\log(2+x)/L]. \tag{W.10}
\]
Indeed the closest inside alias costs \(Cx^{-1/3}\) (including \(q=0\) if it is the only inside alias). Other inside aliases have distance from \(x\) at least \(jL\), so summing \((xjL)^{-1/4}\) through \(j\le x/L\) costs \(C\sqrt{x}/L\). The closest outside alias costs \(Cx^{-1/3}\); the remaining aliases up to \(2x\) have reciprocal distances summed by a harmonic series. Beyond \(2x\), \(\sum_{qL\ge2x,\ q\ge1}x/(qL)^2=O(1/L)\) (also if \(x<L\)). Exact turning equality is assigned to the nearest alias estimate. No loss from the large outside indices is hidden in an absolute infinite harmonic sum.

\subsection{New phase-cancellation lemma on the actual winding grid}\label{new-phase-cancellation-lemma-on-the-actual-winding-grid}

For all large \(L\), uniformly on
\[
 L^{29/20}\le x\le 4L^{301/200},\qquad
 \delta=L^{-1/100}, \tag{W.11}
\]
we prove the improvement
\[
 \boxed{|u_\sigma(x)|\le C\left[
 x^{-1/3}+\frac{\log(2+x)}L
       +\frac{\sqrt{x}}L\,L^{-3/400}\right].} \tag{W.12}
\]
Both twists, and indeed arbitrary fixed real shifts, are covered. The large-\(x\) upper bound in (W.11) intentionally includes the factor \(a_m\le4\). The exponent \(3/400=0.0075\) is a saving in the amplitude term, not in its square.

\subsubsection{Turning-region truncation with explicit cost}\label{turning-region-truncation-with-explicit-cost}

Exclude \(qL\in[(1-\delta)x,x]\) from the interior stationary-phase sum, using (W.9). The closest alias costs \(Cx^{-1/3}\); all others in this layer are bounded, in increasing distance order, by \((x jL)^{-1/4}\) through \(j\le\delta x/L\). Thus their combined cost is
\[
 C[x^{-1/3}+\sqrt{x}\,\delta^{3/4}/L].
 \tag{W.13}
\]
If the layer is shorter than one mesh spacing the first term suffices. The outside aliases are treated exactly as in (W.10), with cost \(C[x^{-1/3}+\log(2+x)/L]\). In particular there is no nondegenerate stationary-phase assumption at a turning point or near an alias exactly at \(x\).

\subsubsection{Uniform interior stationary-phase expansion with absolute error}\label{uniform-interior-stationary-phase-expansion-with-absolute-error}

For \(0\le n=qL\le(1-\delta)x\), define
\[
 \Phi(n)=\sqrt{x^2-n^2}-n\arccos(n/x),\qquad
 A(n)=\sqrt{2/\pi}(x^2-n^2)^{-1/4}.
\]
We claim
\[
 J_n(x)=A(n)\cos(\Phi(n)-\pi/4)
                 +O(x^{-3/5}\delta^{-1/2}). \tag{W.14}
\]
To see this directly, set \(w=x^{-2/5}\). The two stationary points of \(F(\theta)=x\sin\theta-n\theta\) lie at \(\pm\theta_0\), and \(s_0=\sin\theta_0\ge c\sqrt\delta\). Both \(w\ll s_0\) and \(w\ll1\) hold uniformly by (W.11). On each interval of radius \(w\) centered at a stationary point, Taylor's quadratic approximation has phase error at most \(C x|\theta-\theta_0|^3\) (or its negative-point version), since \(|F'''|\le x\). Integrating the difference of the exponentials bounds the error by \(C xw^4=Cx^{-3/5}\). Outside these intervals, the monotone first-derivative bound on each component gives \(C/(xs_0 w)\). Completing each quadratic integral to the whole-line Fresnel integral costs at most the same by integration by parts on its tails. Since \(1/(xs_0 w)\le C x^{-3/5}\delta^{-1/2}\), these errors prove (W.14) after summing the two conjugate leading contributions and dividing by \(2\pi\). Their phases are \(F(\theta_0)=\Phi(n)\) with curvature \(-xs_0\), and its opposite with positive curvature. This establishes all constants uniformly; no Debye expansion near the turning region is used.

There are at most \(C x/L\) interior aliases in (W.11), so the total error in (W.14) costs
\[
 C(x^{2/5}/L)\delta^{-1/2}.
 \tag{W.15}
\]
Relative to \(\sqrt x/L\) this is \(C x^{-1/10}\delta^{-1/2}\le C L^{-0.14}\), smaller than the saving required in (W.12).

\subsubsection{Twice-differenced phase estimates (the substantive cancellation)}\label{twice-differenced-phase-estimates-the-substantive-cancellation}

Put \(M=x/L\). The leading terms in (W.14) are sums with monotone amplitude \(A(qL)\) and exponentials \(e^{if(q)}\), where
\[
 f(q)=\pm\Phi(qL)+\alpha q+\beta.
\]
The constants \(\alpha\) include the exact \(i^{qL}\) factor and the \(2\pi q\sigma\) factor in (W.8); \(\beta\) includes the stationary \(\pi/4\). The derivatives of order at least two are independent of these linear and constant phases. On \(0\le q\le(1-\delta)M\),
\[
 \Phi'(n)=-\arccos(n/x),\quad
 \Phi''(n)=(x^2-n^2)^{-1/2},\quad
 \Phi'''(n)=n(x^2-n^2)^{-3/2},\quad
 \Phi''''(n)=\frac{x^2+2n^2}{(x^2-n^2)^{5/2}} .
\]
Thus the fourth derivative in the \textbf{alias index \(q\)}, not in the original momentum variable, has one sign and
\[
 c\,L^4/x^3\ \le |f''''(q)|\le C L^4/(x^3\delta^{5/2}).
 \tag{W.16}
\]
Moreover its magnitude is nondecreasing on \(q\ge0\), by directly differentiating the last expression (or its positive numerator and decreasing denominator).

Use the integer differencing length \(H=\lfloor L^{1/25}\rfloor\). Then \(1\le H\ll M\), because \(M\ge L^{9/20}\). For any interval of consecutive integers \(I\) within the interior range, apply Weyl differencing twice to the sequence equal to \(e^{if(q)}\) on \(I\) and zero elsewhere. The standard consequence of the Weyl--van der Corput inequality is
\[
 \frac{|S_I|}{M}
 \le C\left[
 H^{-1/4}+
 \max_{1\le h,k<H}\left(\frac{|S_{I;h,k}|}{M}\right)^{1/4}
 \right], \tag{W.17}
\]
where \(S_I=\sum_{q\in I}e^{if(q)}\), and \(S_{I;h,k}\) sums \(e^{i\Delta_h\Delta_k f(q)}\) over the intersection on which \(q,q+h,q+k,q+h+k\in I\). An empty intersection contributes zero. For clarity, the one-step inequality with a length bound \(CM\) and zero-padded support gives \((|S|/M)^2\le C[H^{-1}+\max_{1\le h<H}|S_h|/M]\); applying this to each once-differenced sequence and taking roots gives (W.17). The same estimate works for every partial interval, even one shorter than \(H\), because the padded length plus \(H\) is \(O(M)\). Only large \(L\) is at issue; \(H<2\) is absorbed into constants.

For the twice-differenced phase,
\[
 (\Delta_h\Delta_k f)''(q)=
   \int_0^h\int_0^k f''''(q+s+v)\,dv\,ds.
\]
The entire rectangle lies in the interior range for the support of this sum. Positivity or negativity is fixed, and its magnitude is monotone in \(q\). Combining (W.11), (W.16), and \(1\le h,k<H\) gives the uniform lower and upper bounds
\[
 c L^{-103/200}\le |(\Delta_h\Delta_k f)''|
 \le C L^{-49/200}. \tag{W.18}
\]
Indeed the lower exponent is \(4-3(301/200)=-103/200\). The upper exponent is \(4-3(29/20)+5/(2\cdot100)+2/25=-49/200\). There is no need to exclude phases whose \emph{first} derivative happens to be near an integer multiple of \(2\pi\).

The second derivative exponential-sum theorem, in a convention of exponent \(e^{iF}\) with \(2\pi\) absorbed into constants, states that on an interval of length \(N\) with \(\lambda\le|F''|\le2\lambda\),
\[
 \left|\sum_{q}e^{iF(q)}\right|\le C(N\sqrt\lambda+1/\sqrt\lambda).
 \tag{W.19}
\]
Here \(\lambda>0\), and a fixed factor of comparability suffices. This is Graham--Kolesnik Theorem 2.2; the same bound follows after division by \(2\pi\) in their exponent convention. By monotonicity just established, partition the twice-differenced support into at most \(C\log(2L)\) intervals of dyadically comparable derivative magnitude between the bounds in (W.18). Restrict (W.19) to integer points therein, allowing one boundary integer per interval at an \(O(\log L)\) cost. On each interval its length is at most \(CM\); applying the worst allowed extrema to each piece yields
\[
 \frac{|S_{I;h,k}|}{M}
 \le C\ell\big[L^{-49/400}+M^{-1}L^{103/400}+M^{-1}\big]
 \le C L^{-11/100}. \tag{W.20}
\]
The second exponent before absorbing the logarithm is
\(-9/20+103/400=-77/400\). The first exponent is \(-49/400=-0.1225\). Both leave slack for the logarithm to be absorbed into the exponent \(-0.11\). This step is crucial: (W.19) is \textbf{not} applied to the whole support with a nonuniform derivative-comparability constant.

Substitution into (W.17) proves
\[
 |S_I|\le C M L^{-1/100} \tag{W.21}
\]
uniformly for all partial intervals, since \(H^{-1/4}=O(L^{-1/100})\) and \(L^{-11/400}\) decays faster. This is deterministic interference of the actual winding phases, not random-phase cancellation. It includes every integer \(L\), every \(x\) in (W.11), and both physical parity factors.

\subsubsection{Weighted Abel summation and reassembly}\label{weighted-abel-summation-and-reassembly}

The amplitude \(A(qL)\) in (W.14) is nonnegative and increasing in \(q\ge0\), with maximum bounded by \(C x^{-1/2}\delta^{-1/4}\) on the interior. Abel summation, using (W.21) for initial partial sums, bounds the leading sum by twice this maximum times \(C M L^{-1/100}\). Splitting the cosine into its two complex exponentials, and the positive and negative winding indices in (W.8), costs only a fixed constant. The \(q=0\) term can be kept once or bounded separately by \(C x^{-1/2}\), which is subsumed in \(C x^{-1/3}\). Therefore the leading interior cost is
\[
 C M x^{-1/2}\delta^{-1/4}L^{-1/100}
       =C(\sqrt x/L)L^{-3/400}.
 \tag{W.22}
\]
The near-turning cost (W.13) has exactly the same gain \(\delta^{3/4}=L^{-3/400}\). Add the smaller stationary-phase error (W.15) and the outside costs. This proves (W.12).

\subsection{Full late-time momentum average, with no discarded region}\label{full-late-time-momentum-average-with-no-discarded-region}

For \(t\in[L^{3/2},T_*]\), every positive \(a_m\) has \(x=a_m t\ge c L^{1/2}\ge1\) for sufficiently large \(L\). Also \(x\le4T_*\), so (W.10) or (W.12) applies according to whether \(x<L^{29/20}\) or \(x\ge L^{29/20}\). Squaring the bounds and averaging their common \(x^{-2/3}\) term by (W.5) gives \(C t^{-2/3}\). All logarithms are bounded by \(C\ell\) throughout this time window. The smaller-\(x\) group has \(x/L^2\le L^{-11/20}\); its entire average is bounded by that number, without needing its small mesh fraction. The larger-\(x\) group has \(x/L^2\le4t/L^2\) with squared gain \(L^{-3/200}\) from (W.12). The genuine collapsed point contributes at most \(1/L\). Consequently the full nonnegative participation satisfies
\[
 P_L(t)\le C\left[\frac1L+t^{-2/3}+\frac{\ell^2}{L^2}
                 +L^{-11/20}+\frac{t}{L^2}L^{-3/200}\right]
 \le C L^{-51/100}. \tag{W.23}
\]
For the final inequality, \(t^{-2/3}\le L^{-1}\), and the last term is at most \(L^{301/200-2-3/200}=L^{-102/200}=L^{-51/100}\); the other terms decay faster. The all-time integral (W.6) is \(O(T_*/L+\ell^2)=O(L^{101/200})\) at this window. Nonnegativity of \(P_L\) now yields the \textbf{strictly vanishing late tail}
\[
 \int_{L^{3/2}}^{T_*}P_L(t)^2dt
 \le (\sup_{[L^{3/2},T_*]} P_L)\int_0^{T_*}P_L(t)dt
 \le C L^{-1/200}. \tag{W.24}
\]
Combining the early and late bounds proves the claimed horizon. Small \(L\) are absorbed by a larger absolute constant using \(P_L(t)\le1\), which follows from unitarity and \(\sum_z|\psi_z|^2=1\).

The proof deliberately uses exact phases only where there are many well-separated interior aliases and an appropriate fourth derivative; it uses the uniform absolute bound in the smaller-\(x\) region and in the discarded turning layer. Both regions are explicitly estimated and all momenta are restored in (W.23). The first strict gain over the old absolute-alias endpoint is \(\epsilon=1/200\); no largest possible \(\epsilon\) is claimed.

\section{A uniform square-torus plateau below the previous power scale}
This section establishes the earlier $301/200$ condition; the final section strengthens it. Fix \(\varepsilon=1/200\). For the physical square torus at positive
contact repulsion, as \(L\to\infty\) and \(g\to0\),
\begin{equation}\label{eq:uniformpower}
 L^{301/200}g^2\longrightarrow\infty
 \quad\Longrightarrow\quad
 P_{\mathrm{diag}}(g,L)/g^2\longrightarrow C_2 .
\end{equation}
No comparability to a fixed power of \(L\) is required. The proof
uses the extended free time bound only after verifying exact
interacting absorption, and treats its complement by an independent
finite-grid resolvent argument.

Let \(T=L^{3/2+\varepsilon}\), \(B=L^{-1+2\varepsilon}\) and
\(R=L^{-7/5}\). Sort the two hoppings as \(a\ge b\), retaining their
original shifts. Partition into the good sector \(b\ge B,\ ab\ge R\),
the thin strip \(0<b<B,\ ab\ge R\), the corner \(0<ab<R\),
and the collapsed axes. On \(g>L^{-3/4+\varepsilon/100}\) the
previous endpoint result \eqref{eq:endpointplateau} already
applies: \(L^{3/2}g^2/\ell^2\ge L^{\varepsilon/50}/\ell^2\).
For the complementary branch use \eqref{eq:gramone} and
Cauchy--Schwarz in time to obtain on the good sector
\[
 g\|U_0\|_1\le Cg\left(T/L+\sqrt{\ell T/(Lb)}+
                                 \ell/\sqrt{ab}\right)=o(1).
\]
Indeed the three power exponents after inserting the upper bound
on \(g\) are \(-1/4+(101/100)\varepsilon\),
\(-49\varepsilon/100\), and \(-1/20+\varepsilon/100\),
respectively; logarithms do not offset them. The scalar
Duhamel equation and Young's inequality bound the interacting
squared time integral by four times the free one on this sector.
The positive triangular spectral average then bounds its total
diagonal contribution, after momentum averaging, by
\(O(1/T)=o(g^2)\), using the preceding extended free estimate.

\paragraph{True atom bound on the thin strip.}
A one-dimensional physical cosine grid with hopping \(a>0\)
places mass at most \(C(\sqrt{s/a}+L^{-1})\) in any interval of
length \(2s\). On each monotone angular half the inverse cosine
has square-root modulus of continuity, and the point count
differs from interval length divided by the grid spacing by at
most a constant. Condition on each point of the other coordinate
to get the same upper bound for the exact two-dimensional
contact spectral measure, including repeated energies. For the
free scalar resolvent \(G_0(z)=\langle 0,(z-H_0)^{-1}0\rangle\)
a dyadic annulus sum at \(z=E+i\eta\) gives
\[
 |G_0(E+i\eta)|\le C\left((a\eta)^{-1/2}+(L\eta)^{-1}\right).
\]
The two powers are summable on the annuli after division by
distance. Choose \(\eta=A(g^2/a+g/L)\) with a sufficiently
large absolute \(A\), so \(|gG_0|\le1/2\) at every real center.
The exact identity \(G_g=G_0/(1-gG_0)\) in the upper half-plane
gives \(-\Im G_g\le4(-\Im G_0)\) there. For any real interacting
eigenvalue, its full grouped contact weight satisfies
\[
 w(\lambda)\le \eta[-\Im G_g(\lambda+i\eta)]
 \le C\left(g/a+\sqrt{g/(aL)}+L^{-1}\right).
\]
The first inequality retains every coincident eigendirection
by the scalar spectral theorem. Since the weights sum to one,
the same bound holds for the sum of their squares. Summing on
\(0<b<B\) with the true meshes, and bounding the inverse powers
of \(a\) by their full positive angular means, gives at most
\(CB(g\ell+\sqrt{g/L}+L^{-1})\).
After division by \(g^2\), using \(g\ge T^{-1/2}\) eventually,
the three terms tend to zero with power exponents
\(-1/4+(5/2)\varepsilon\), \(-3/8+(11/4)\varepsilon\),
and \(-1/2+3\varepsilon\), respectively, up to a logarithm.

\paragraph{Small product, axes, and coefficient.}
Use the original short comparison window of order \(L\) on
\(0<ab<R\). The mesh remains discrete far below \(R=L^{-1}\):
writing \(a_i\asymp i/L,\ b_j\asymp j/L\) for positive values,
the normalized inverse-product moment is bounded by
\[
 \frac C L \sum_{ij\le C L^2R}(ij)^{-1/2}
 \le C\sqrt R\,\ell .
\]
The inner sum is empty when its index bound is less than one;
otherwise its integral estimate gives the final single harmonic
sum. The normalized squared continuum norm is therefore
\(Q\le CL^{-1}\sqrt R\,\ell=O(L^{-17/10}\ell)=o(g^2)\).
The pole--continuum cross error is \(O(g\sqrt Q)=o(g^2)\).
The absolute transfer of exterior squared weights on a moving
sector applies since \(Lg=L^{99/400}\sqrt{L^{301/200}g^2}\to\infty\).
The axes contribute \(O(L^{-2})\) nonexterior weight as above,
and the fully flat corner contributes only to the exterior atom.
Hence the nonexterior average is \(o(g^2)\) in both coupling
branches. The exterior transfer gives the unchanged \(C_2\).
For example \(g=L^{-301/400}(\log(2L))^{1/4}\) is now covered,
though it lies outside the previous \(3/2\)-power criterion
even without logarithmic loss. The power in
\eqref{eq:uniformpower} is not asserted to be optimal, and neither
this result nor the free horizon settles the full plateau under
only \(Lg\to\infty\).

\section{Extending the free horizon and the full plateau}\label{extending-the-free-horizon-and-the-full-plateau}

On the same physical periodic square torus, set \(p=1209/800\), \(T_*=L^p\). Then the full free contact return satisfies \[
 \int_0^{T_*}P_L(t)^2dt=L^{-2}\sum_K\int_0^{T_*}|U_{0,K}(t)|^2dt\le C. \tag{A1}
\] For arbitrary joint paths \(L\to\infty,\ g\to0^+\), the improved sufficient condition is \[
  L^{1209/800}g^2\to\infty\quad\Longrightarrow\quad
  P_{\rm rest}=o(g^2),\qquad P_{\rm diag}/g^2\to C_2. \tag{A2}
\] These strengthen the (301/200) conditions of the previous sections by (1/160). There is no logarithmic loss. The free integral remains bounded at the new endpoint, but the late contribution there is not proved to vanish. Neither necessity nor optimality is asserted.

\subsection{Exact finite-volume observable}\label{exact-finite-volume-observable}

Write \(k_n=2\pi n/L\) and physical \(K_m\in[-\pi,\pi)\), \(K_m=2\pi m/L\) for the chosen representative integer. For the one-body ring Hamiltonian \(h_L=-(S+S^*)\), let \[
 \psi_z=L^{-1}\sum_n e^{ik_nz+2it\cos k_n}.
\] Grouping the complex square of this sum by \(n+n'\) modulo \(L\) gives \[
 \psi_z^2=L^{-1}\sum_m e^{iK_mz}u_m(t),\quad
 u_m(t)=L^{-1}\sum_n
       e^{2it(\cos k_n+\cos(K_m-k_n))}.
\] The addition formula makes \(u_m=u_{\sigma_m}(a_m t)\), where \[
 a_m=4\cos(K_m/2)\in[0,4],\qquad
 \sigma_m=-m/2\bmod1,\qquad
 u_\sigma(x)=L^{-1}\sum_n e^{ix\cos(2\pi(n+\sigma)/L)}.
\] Thus \(\sigma_m\in\{0,1/2\}\), not a new independent averaging parameter. Parseval of the \textbf{complex amplitude squared} proves \(P_L:=\sum_z|\psi_z|^4=L^{-1}\sum_m |u_m|^2\). The two physical Cartesian directions give \(U_{0,K}=u_{m_1}u_{m_2}\) and \[
 L^{-2}\sum_K|U_{0,K}|^2=P_L^2. \tag{A3}
\] The normalization follows also directly from the total-momentum transform of the original localized pair; the relative contact vector is the origin and each total momentum has weight \(L^{-2}\). Exchange symmetry leaves that scalar measure unchanged. Distinct total momenta are incoherently summed by Parseval for the same-site probability.

There is a single exactly zero \(a_m\) when \(L\) is even (\(K_m=-\pi\)), and none when odd. Positive values are comparable to \(j/L\), with uniformly bounded multiplicity, by \(a_m=4\sin((\pi-|K_m|)/2)\); the positive mesh distances are integer or half-integer multiples of \(2\pi/L\). In particular for \(\ell=\log(2L)\), \[
 L^{-1}\sum_{a_m>0}a_m^{-r}\le C_r\ (0<r<1),\qquad
 L^{-1}\sum_{a_m>0}a_m^{-1}\le C\ell. \tag{A4}
\] For the exact finite contact Hamiltonian \(H_{g,K}=H_{0,K}+g|0\rangle\langle0|\), define \(w_K(\lambda)=\langle0,P_\lambda0\rangle\) for \textbf{distinct} eigenvalues. Then \(w_K\ge0,\sum_\lambda w_K=1\); direct finite Cesaro averaging gives \(D_K=\sum_\lambda w_K^2\). Consequently \(P_{\rm diag}=\langle D_K\rangle_L\), where \(\langle\cdot\rangle_L=L^{-2}\sum_K\). If \(\lambda_{\rm ext}\) is the upper exterior contact-visible root, \(Z_{g,L,K}=w_K(\lambda_{\rm ext})\) and \(P_{\rm rest}=\langle D_K-Z_{g,L,K}^2\rangle_L\). Equal energies within one fiber are grouped before squaring, and equal energies in different K's do not interfere. These identities agree with the finite-torus formulation in Section 10.

\subsection{Primitive and the shorter-time part}\label{primitive-and-the-shorter-time-part}

For completeness, the one-coordinate primitive (8) follows by grouping the cosine reflection pairs (mass at most \(2/L\)), giving ordered distinct energies \(\lambda_j\) and nearest gap \(\Delta_j\). The distinct angular distances in \([0,\pi]\) are \(2\pi(j+\sigma)/L,\ 0\le j\le\lfloor L/2-\sigma\rfloor\); this covers all four parity/shift combinations without double counting singletons. The adjacent-gap identity \(2a\sin(\pi/L)\sin(\pi(2j+2\sigma+1)/L)\) gives \(\Delta_j\ge caL^{-2}\min(j+1,N-j)\) if there are \(N\) distinct energies indexed from zero. Hence the weighted nearest-gap Hilbert inequality applied to the two endpoint phase vectors bounds the absolute integrated offdiagonal Gram form by \(C\sum p_j^2/\Delta_j\le C\ell/a\). The diagonal term is at most \(2T/L\). This proves \[
 B_a(T):=\int_0^T|u_\sigma(at)|^2dt\le C(T/L+\ell/a),\quad a>0.
 \tag{A5}
\] Bounded sizes with one distinct frequency are absorbed by the diagonal term's constant. This does not use the minimum global gap in place of the nearest-gap sum. Averaging (A5) by (A4), counting the zero direction's exact contribution \(T/L\), yields \[
 \int_0^T P_L(t)dt\le C(T/L+\ell^2). \tag{A6}
\]

For the shorter-time bound, for \(t\le s=L/100\) the nonzero winding aliases are exponentially small uniformly in \(a\le4\). In fact the Taylor expansion of \(e^{ix\cos\theta}\) has coefficient \(n\) zero up to degree \(|n|-1\), with tail bounded by \(\sum_{j\ge |n|}x^j/j!\) for \(x=at\le L/25\). At \(|n|\ge L\) this is exponentially small even after summing aliases. The zero alias \(J_0(at)\) is bounded by \(C(1+at)^{-1/2}\) via the ordinary quadratic stationary point bound. Thus on \(a,b>0\) the primitive of the squared product is at most \(C/\sqrt{ab}+O(Le^{-cL})\) by continuous-time Cauchy-Schwarz of \((1+at)^{-1}\) and \((1+bt)^{-1}\). Its momentum average is bounded by (A4).

For \(s\le t\le T_e=L^{3/2}\) square the absolute envelope (A9) below, extending it to \(at<1\) using \(|u|\le1\le (at)^{-1/3}\): \[
 |u_{\sigma_a}(at)|^2\le C[(at)^{-2/3}+at/L^2+\ell^2/L^2].
\] Integrate against \(dB_b(t)=|u_{\sigma_b}(bt)|^2dt\). Stieltjes integration by parts and (A5) give \[
 \int_s^{T_e}t^{-2/3}dB_b(t)
 \le C(T_e^{1/3}/L+s^{-2/3}\ell/b).
\] The average of its \(a^{-2/3}\) multiple is bounded by (A4) and the independent physical Cartesian mesh. The \(at/L^2\) term costs at most \(C(T_e/L^2)(T_e/L+\ell/b)\); its average is \(O(T_e^2/L^3+T_e\ell^2/L^2)=O(1)\). The remaining \(\ell^2/L^2\) term is smaller. For nonzero directions this bounds the average of the squared free product. If \(P_{L,+}=L^{-1}\sum_{a_m>0}|u_m|^2\), then \(P_L=P_{L,+}+\mathbf1_{2\mid L}/L\) and \(P_L^2\le2P_{L,+}^2+2/L^2\). Hence \[
 \int_0^{L^{3/2}}P_L(t)^2dt\le C. \tag{A7}
\] This confirms the shorter-time input without extending any locality estimate beyond order L.

\subsection{Exact turning layer, endpoint counting and both winding signs}\label{exact-turning-layer-endpoint-counting-and-both-winding-signs}

Fourier expansion gives, with its phase unmodified, \[
 u_\sigma(x)=\sum_{q\in\mathbb Z}i^{qL}J_{qL}(x)e^{2\pi iq\sigma},
 \quad J_n(x)=(2\pi)^{-1}\int_{-\pi}^{\pi}
 e^{i(x\sin\theta-n\theta)}d\theta .
 \tag{A8}
\] Smoothness implies absolute convergence for each \(x\). The integer-order symmetry \(J_{-n}=(-1)^n J_n\) gives \(i^{-n}J_{-n}=i^nJ_n\). Thus each negative alias reduces to the corresponding positive Bessel coefficient with opposite linear twist phase. In fact for the two native shifts the twist signs agree, but no cancellation between opposite windings is assumed. The \(q=0\) term occurs once.

The four necessary elementary Bessel estimates for \(x\ge1,\ n\ge0\) are \[
\begin{aligned}
 |J_n(x)|&\lesssim x^{-1/3},&
 |J_n(x)|&\lesssim(x^2-n^2)^{-1/4} &&(n<x),\\
 |J_n(x)|&\lesssim(n-x)^{-1}\quad(n>x),&
 |J_n(x)|&\lesssim x/n^2 &&(n\ge2x).
\end{aligned}
\] The small derivative region \(|\cos\theta-n/x|\le x^{-2/3}\) has length \(O(x^{-1/3})\), by the square-root modulus of inverse cosine even at its endpoints. Outside, monotone first-derivative integration by parts on finitely many arcs costs \(O(x^{-1/3})\). For \(n<x\), if \(s_0=\sqrt{1-(n/x)^2}\lesssim x^{-1/3}\), the uniform bound implies \((xs_0)^{-1/2}\). Otherwise the stationary neighborhoods of radius \((xs_0)^{-1/2}\ll s_0\) and the monotone complements give the same bound. For \(n>x\), use the gap \(n-x\) in the first derivative. At \(n\ge2x\), integrate by parts around the full circle: the end terms cancel for integer \(n\), and the remaining integral is bounded by \(C x/(n-x)^2\le C x/n^2\). These arguments have absolute constants and no undetected dependence on the twist.

Put \(M=x/L\). Among \(qL\le x,\ q\ge0\), the closest alias (which may be exactly at \(x\)) costs \(Cx^{-1/3}\). Every other inside alias, numbered back from \(\lfloor M\rfloor\), has distance at least \(jL\) with \(1\le j\le M\), hence their sum costs \(C(xL)^{-1/4}M^{3/4}=C\sqrt{x}/L\). The nearest outside alias costs \(Cx^{-1/3}\); other outside ones up to \(2x\) cost \(C\sum 1/(jL)\le C\log(2+x)/L\). The farther tail is \(C\sum_{q\ge1,qL\ge2x}x/(qL)^2\le C/L\) whether \(x\ge L\) or \(x<L\). Doubling the positive sector when needed but keeping zero once yields \[
 |u_\sigma(x)|\le C[x^{-1/3}+\sqrt{x}/L+\log(2+x)/L]\quad(x\ge1). \tag{A9}
\]

Fix the parameters \[
 \kappa=9/800,\quad p=3/2+\kappa,\quad
 L^{29/20}\le x\le4L^p,\quad
 \delta=L^{-3/200},\quad H=\lfloor L^{7/100}\rfloor .
\] On the positive alias grid the near-turning interval is \((1-\delta)M<q\le M\). Its count is exactly \[
 N_{\rm turn}=\lfloor M\rfloor-\lfloor(1-\delta)M\rfloor .
\] If not empty, assign \(q_*=\lfloor M\rfloor\) to the uniform \(Cx^{-1/3}\) estimate. The remaining \(q=q_*-j\) have distance \(x-qL=(x-q_*L)+jL\ge jL\) and \(1\le j<N_{\rm turn}\), in particular \(j\le\delta M\). Therefore \[
 \sum_{\rm turn}|J_{qL}(x)|
 \le C[x^{-1/3}+(xL)^{-1/4}\!\sum_{1\le j\le\delta M}j^{-1/4}]
 \le C[x^{-1/3}+\sqrt{x}\delta^{3/4}/L]. \tag{A10}
\] The inner sum is empty if \(\delta M<1\). Inclusion of \(q_*L=x\) is safe. At the other boundary an alias exactly at \((1-\delta)x\) is interior and has a nondegenerate usable gap. Negative aliases cost the same by symmetry; there is no factor growing with \(L\). The turning amplitude gain is \(L^{-9/800}\). Outside aliases are unchanged from (A9).

\subsection{Uniform stationary phase: an absolute, not relative per-alias assumption}\label{uniform-stationary-phase-an-absolute-not-relative-per-alias-assumption}

For \(0\le n=qL\le(1-\delta)x\), set \(\theta_0=\arccos(n/x)\), \(s_0=\sin\theta_0\ge\sqrt\delta\) for large \(L\). Use \[
 \Phi(n)=\sqrt{x^2-n^2}-n\arccos(n/x),\qquad
 A(n)=\sqrt{2/\pi}(x^2-n^2)^{-1/4}.
\] The two critical points are \(\pm\theta_0\) with opposite curvatures of magnitude \(xs_0\). Choose the radius \(w=x^{-2/5}\); uniformly \(w/s_0\le L^{-29/50+3/400}\to0\). Since \(\theta_0\le\pi/2\), the neighborhoods also stay away from the integration endpoints. On either radius-\(w\) interval, the Taylor remainder of the \emph{phase} is bounded by \(Cx|r|^3\), where \(r\) is displacement from the saddle. The integral error between the true and quadratic exponentials is at most \(Cxw^4=Cx^{-3/5}\). On the complement the derivative has magnitude at least \(cxs_0w\), using monotonicity on the two half-circles and the mean value theorem at distance \(w\). The integral there and each quadratic Fresnel tail are bounded by \(C/(xs_0w)\le Cx^{-3/5}\delta^{-1/2}\). Evaluating the two whole-line quadratic contributions gives exactly \[
 J_n(x)=A(n)\cos(\Phi(n)-\pi/4)+O(x^{-3/5}\delta^{-1/2}). \tag{A11}
\] There is no use of a relative error at zeros of the cosine. Including both winding signs there are \(O(M)\) interior aliases, and the absolute summed error divided by \(\sqrt{x}/L\) is \[
 C x^{-1/10}\delta^{-1/2}\le C L^{-29/200+3/400}=C L^{-11/80}. \tag{A12}
\] This is strict polynomial slack compared to \(L^{-9/800}\): it verifies uniform matching at the tighter cutoff without cancellation of the errors.

\subsection{Twice-differenced winding-phase estimates}\label{twice-differenced-winding-phase-estimates}

For each sign of the cosine and winding index, after reflection when necessary the positive-index phase has form \(f(q)=\pm\Phi(qL)+\alpha q+\beta\), with \(\alpha=\pi L/2\pm2\pi\sigma\) modulo \(2\pi\) and a constant stationary phase. Derivatives of order at least two are unaffected by \(\alpha,\beta\). Direct differentiation gives \[
 \Phi'=-\arccos(n/x),\quad \Phi''=(x^2-n^2)^{-1/2},\quad
 \Phi'''=n(x^2-n^2)^{-3/2},\quad
 \Phi''''=(x^2+2n^2)(x^2-n^2)^{-5/2}.
\] Thus \(f''''\) has fixed sign, monotone absolute magnitude on \(q\ge0\), and on the interior \[
 cL^4/x^3\le |f''''(q)|\le C L^4 x^{-3}\delta^{-5/2}. \tag{A13}
\] In particular the derivatives are taken in the physical winding index \(q\) with its \(L^4\) factor, not in an unrelated original angle.

For any consecutive integer subinterval \(I\) in the interior, extend \(z_q=e^{if(q)}\mathbf1_I(q)\) by zero. Because \(M\ge L^{9/20}\) and \(H\ll M\), Cauchy-Schwarz applied to \(H\) shifted copies gives the one-step Weyl inequality \[
 \frac{|\sum z_q|^2}{M^2}\le C\left[H^{-1}
                 +\max_{1\le h<H}M^{-1}|\sum z_{q+h}\bar z_q|\right].
\] Indeed the support of the shifted sum has length at most \(CM\); the summed square has diagonal cost \(H\sum|z|^2\le CHM\) and offdiagonal costs grouped by \(h\) with coefficient at most \(H\). Dividing the Cauchy bound by \(M^2H^2\) gives the displayed inequality. Reapply it to each once-differenced sequence, whose support is an interval of length at most \(CM\). Taking square roots twice yields \[
 \frac{|S_I|}{M}\le C\left[H^{-1/4}
 +\max_{1\le h,k<H}(|S_{I;h,k}|/M)^{1/4}\right]. \tag{A14}
\] The twice-differenced support is exactly \(q,q+h,q+k,q+h+k\in I\). Its real interval hull stays in the interior for every argument of \[
 (\Delta_h\Delta_k f)''(q)
     =\int_0^h\int_0^k f''''(q+s+v)\,ds\,dv.
\] The same sign holds throughout the integral, so no spurious cancellation can remove the derivative lower bound. Its magnitude remains monotone. Uniformly on this support, \[
 \begin{aligned}
 |(\Delta_h\Delta_k f)''|&\ge cL^{4-3p}=cL^{-427/800},\\
 |(\Delta_h\Delta_k f)''|&\le CL^{4-3(29/20)+(5/2)(3/200)+2(7/100)}
       =CL^{-69/400}.
 \end{aligned} \tag{A15}
\] The factor \(hk\) is included in the upper bound via \(H^2\); \(hk\ge1\) gives the lower bound. This is the range where both the derivative's smallness and enough distinct phase variation are quantified.

The classical second derivative sum estimate on a real interval of length \(N\) with \(\lambda\le|F''|\le2\lambda\), for phases \(e^{iF}\), is \(C(N\sqrt\lambda+\lambda^{-1/2})\), with a harmless endpoint constant. One way to see its mechanism for small \(\lambda\) is to split the monotone derivative into intervals near and away from \(2\pi\mathbb Z\), using threshold proportional to \(\sqrt\lambda\). There are \(O(N\lambda+1)\) crossed resonance intervals; near each, the trivial count is \(O(\lambda^{-1/2}+1)\) since \(|F''|\ge\lambda\), and off them the monotone discrete first-derivative bound is \(O(\lambda^{-1/2})\). The latter follows by telescoping with the denominators \(e^{i(F(j+1)-F(j))}-1\); endpoint indices cost a constant. Thus one does not need a lower bound on the distance of every \emph{first} derivative from the integers. This is the fixed-comparability form of the Graham--Kolesnik estimate used above.

The ratio in (A15) grows, so monotonicity is used to subdivide into \(O(\ell)\) comparable dyadic intervals. Each has length \(\le CM\). Applying the theorem separately, including at most \(O(\ell)\) boundary terms, yields \[
 \begin{aligned}
 M^{-1}|S_{I;h,k}|&\le C\ell
    [L^{-69/800}+M^{-1}L^{427/1600}+M^{-1}]\\
 &\le C\ell[L^{-69/800}+L^{-293/1600}+L^{-9/20}]
 \le C L^{-2/25}.
 \end{aligned} \tag{A16}
\] All intervals, including empty and very short ones, are accounted for. Absorbing \(\ell\) is justified by the positive gap \(69/800-2/25=1/160\). In (A14) the gain \(1/50\) from the last term is stronger than the \(H^{-1/4}\) gain \(7/400\). Thus \(|S_I|\le CM L^{-7/400}\) uniformly for \textbf{all partial intervals}. This covers the unshifted and half-shifted parity grids without conditions on \(L\bmod4\) or arithmetic exclusions.

The increasing leading amplitude \(A(qL)\) is at most \(Cx^{-1/2}\delta^{-1/4}\). Abel summation using these uniform partial sums gives the weighted oscillatory cost \[
 CMx^{-1/2}\delta^{-1/4}L^{-7/400}
   =C(\sqrt{x}/L)L^{-11/800}. \tag{A17}
\] Both signs and both cosine terms cost at most fixed factors. The zero alias can either be included once or bounded separately by \(Cx^{-1/2}\), included already in \(x^{-1/3}\). Combining (A10), (A12), (A17), and the outside aliases gives the bound \[
 |u_\sigma(x)|\le C[x^{-1/3}+\log(2+x)/L
                      +(\sqrt{x}/L)L^{-9/800}] . \tag{A18}
\] The limiting cost here is the actual turning layer; the stationary-phase remainder and interior weighted phase sum both have strict slack.

\subsection{Restore the entire momentum average: endpoint without a hidden logarithm}\label{restore-the-entire-momentum-average-endpoint-without-a-hidden-logarithm}

For \(L^{3/2}\le t\le T_*\), every positive \(a_m\ge c/L\) gives \(x=a_m t\ge cL^{1/2}\ge1\), and \(x\le4T_*\). Use (A9) for \(x<L^{29/20}\) and (A18) for \(x\ge L^{29/20}\). Averaging the squared common \(x^{-1/3}\) term with (A4), the log term, the smaller-\(x\) term \(x/L^2\le L^{-11/20}\), and the larger-\(x\) term with squared gain \(L^{-9/400}\), and restoring the collapsed direction, gives \[
 P_L(t)\le C[L^{-1}+t^{-2/3}+\ell^2/L^2
                     +L^{-11/20}+(t/L^2)L^{-9/400}].
 \tag{A19}
\] No small-\(x\) moment fraction, extra twist average, or omitted layer is needed. The supremum on this late interval is \(O(L^{-409/800})\), since \(p-2-9/400=-409/800\) and the remaining terms decay more rapidly. Equation (A6) bounds the full positive primitive by \(O(L^{409/800})\). Their product is \(O(1)\) with \textbf{no logarithm multiplying the dominant term}: \(\ell^2\ll L^{409/800}\). Since \(P_L\ge0\), this bounds the late squared integral by \(O(1)\). Adding (A7), and using \(P_L\le1\) for bounded sizes, proves (A1).

At \(t\le L^{151/100}\) with the same late lower endpoint, (A19) has sup \(O(L^{-205/400})\) and (A6) is \(O(L^{204/400})\); the late integral is \(O(L^{-1/400})\). At \(T_*\) the bound is order one; it is neither a lower bound nor a claimed necessity.

\subsection{Transfer to the interacting plateau}\label{transfer-to-the-interacting-plateau}

Put \(X=L^p g^2\to\infty\) and \(g=L^{-p/2}\sqrt X\). This identity applies to every path with arbitrarily slow divergence, so in particular \(Lg=L^{391/1600}\sqrt X\to\infty\). Use the fixed cutoffs \[
 T=L^p,\quad B=L^{-1+2\kappa}=L^{-391/400},\quad
 R=L^{-7/5},\quad d=\kappa/100=9/80000.
\] For the sorted physical hoppings \(a\ge b\) retain the associated twists and partition the actual momentum average into \(\mathcal G=\{b\ge B,ab\ge R\}\), \(\mathcal S=\{0<b<B,ab\ge R\}\), \(\mathcal C=\{0<ab<R\}\), \(\mathcal A=\{ab=0\}\). They are disjoint and exhaustive including boundaries.

\subsubsection{The larger branch and good fibers}\label{the-larger-branch-and-good-fibers}

For \(g>L^{-3/4+d}\), the earlier criterion (7) suffices: \[
 L^{3/2}g^2/\ell^2>L^{2d}/\ell^2\to\infty.
\] This proves the desired limit on that branch. No use of the free estimate is needed for it.

For \(g\le L^{-3/4+d}\), Cauchy-Schwarz and (A5) give on good fibers the actual absolute time return \(J_K=\int_0^T|U_{0,K}|\le C[T/L+\sqrt{\ell T/(Lb)}+\ell/\sqrt{ab}]\). The fixed upper bound on \(g\) gives separately \[
 gT/L\le L^{-19091/80000},\quad
 g\sqrt{\ell T/(LB)}\le\sqrt\ell\,L^{-441/80000},\quad
 g\ell/\sqrt R\le\ell L^{-3991/80000}. \tag{A20}
\] All tend uniformly to zero. The exact Duhamel identity for the contact rank-one Hamiltonian is \(U=U_0-ig U_0*U\), the convolution causal on \([0,T]\). Young's inequality therefore implies \(\|U\|_2\le2\|U_0\|_2\) on every good fiber for large \(L\). For the actual scalar spectrum, independently, \[
 \frac2T\int_0^T(1-t/T)|U|^2dt
 =\sum_{\lambda,\lambda'}w(\lambda)w(\lambda')
       \operatorname{sinc}^2((\lambda-\lambda')T/2)
 \ge\sum_\lambda w(\lambda)^2.
\] Hence, \textbf{only after this absorption}, (A1) gives \(\langle\mathbf1_{\mathcal G}D_K\rangle_L\le C/T\), ratio at most \(C/X\to0\). This is the correct upper triangular comparison, not a lower interacting estimate from free degeneracies.

\subsubsection{Rejected-strip estimate for spectral projections}\label{rejected-strip-estimate-for-spectral-projections}

For a shifted cosine grid with \(a>0\), each monotone semicircle's inverse image of an energy interval of length \(2s\) is an interval of length \(O(\sqrt{s/a})\). Indeed for \(0\le u\le v\le\pi\), \(\cos u-\cos v\ge2(v-u)^2/\pi^2\) by the product of sines identity. Counting actual spaced grid points gives a fraction at most \(C(\sqrt{s/a}+1/L)\). Conditioning on the other coordinate preserves this uniform estimate on the exact two-dimensional contact measure, including coincident energies. Dyadic annuli at \(z=E+i\eta\) give \[
 |G_0(z)|\le C_0[(a\eta)^{-1/2}+(L\eta)^{-1}]
\] because the annular mass bounds divided by their distance sum geometric series of ratios \(2^{-1/2},2^{-1}\). Pick \(\eta=A(g^2/a+g/L)\) with \(A\) an absolute constant satisfying \(C_0(A^{-1/2}+A^{-1})\le1/2\). Uniformly in the actual interacting center \(E\), \(|1-gG_0(z)|\ge1/2\). For the convention \(G=(z-H)^{-1}\), \(-\Im G_g=(-\Im G_0)/|1-gG_0|^2\). From the exact spectral theorem, \[
 w_K(\lambda)\le\eta[-\Im G_g(\lambda+i\eta)]
       \le C[g/a+\sqrt{g/(aL)}+1/L].
\] The first inequality retains the entire spectral projection. Since \(\sum w=1\), the same bound controls \(D_K\). This yields the conditional strip bound without assuming a real-energy denominator stays away from zero.

The positive smaller-hopping strip has mesh fraction \(\le CB\) since \(LB=L^{2\kappa}\ge1\). By (A4), sorting with a factor at most two and dropping the restrictions in the positive upper sum gives \(\langle\mathbf1_{\mathcal S}D_K\rangle_L\le CB(g\ell+\sqrt{g/L}+1/L)\). Inserting the exact \(g=L^{-p/2}\sqrt X\) gives its relative cost bounded by \[
 C[L^{-71/320}\ell X^{-1/2}+L^{-1101/3200}X^{-3/4}
     +L^{-373/800}X^{-1}]\to0. \tag{A21}
\] No fixed comparability to the lower coupling power is assumed. No energy subset of \(\mathcal S\) is left out.

\subsubsection{The actual corner and the short comparison}\label{the-actual-corner-and-the-short-comparison}

Positive mesh indices \(i,j\) have \(a_i\asymp i/L,a_j\asymp j/L\) up to bounded multiplicity, so \[
 \langle\mathbf1_{\mathcal C}(ab)^{-1/2}\rangle_L
 \le (C/L)\sum_{ij\le C L^2R}(ij)^{-1/2}
 \le C\sqrt R\,\ell . \tag{A22}
\] Indeed the inner sum is at most \(C\sqrt{L^2R/i}\) when nonempty, and summing \(i^{-1}\) up to \(CL^2R\) gives the logarithm. Here \(L^2R=L^{3/5}\). This is a genuinely discrete estimate strictly below the earlier product threshold \(L^{-1}\); the exactly zero hopping is not included.

For the infinite relative fiber at the same sampled momenta, Section 3 proves the pole-subtracted continuum squared integral \(\int_0^\infty |A_g|^2dt\le C/\sqrt{ab}\). The free density is a convolution of arcsine densities, with squared \(L^2\) norm at most \(C/\sqrt{ab}\) by Young's inequality. Write \(G_0=R_0-iB_0\) on the band, \(B_0=\pi\rho_0\). Where \(R_0\le0\) the interacting density is at most \(\rho_0\). On the upper strip of width \(2b\), with \(s=a+b-E\), integration of the larger hopping gives \(B_0\ge1/(2\sqrt{ab})\), \(R_0\le C(1+\log(2b/s))/\sqrt{ab}\). Completing the denominator square in \(g\) yields \(\rho_g\le\rho_0+R_0^2/(\pi B_0)\); the squared extra term has integral \(\le C/a\le C/\sqrt{ab}\) by the strip width and log integrability. The imaginary part of the free resolvent is bounded below on the closed band for each fixed positive pair by the positive density and its one-sided Poisson mass; the rank-one identity bounds the perturbed negative imaginary part for fixed \(g>0\), excluding hidden band atoms or singular mass. The upper exterior pole is unique. Plancherel for the continuum density gives the stated time bound. In particular no in-band uniform lower bound on \(|1-gG_0(E+i0)|\) is needed.

The finite and infinite relative contact moments up to \(N=\lfloor(L-1)/3\rfloor\) agree, since no path of that length can make nonzero winding, contact terms agree, and the seam phase on a path with zero winding is one. Norms are at most \(8+g\). Thus the factorial remainder of the exponential proves \(|U_K-U^\infty_K|\le Ce^{-cL}\) for \(0\le t\le N/100\asymp L\), uniformly in the sampled physical momenta and both seams (eventually \(g\le1\)). This is the genuine short window, not the longer free horizon.

\subsubsection{Absolute pole transfer in the corner}\label{absolute-pole-transfer-in-the-corner}

The exterior transfer of Section 10 is applicable along this entire path by \(Lg\to\infty\). To check its scope, use scaled \(A=a/g,\ C=b/g\) with \(A\ge C\) and angles measured from the continuous band top. On each compact scaled square the infinite gap is uniformly positive (bounded below by the root at the largest equal hoppings), and uniform Riemann sums for the first and second inverse powers in the pole equation give uniform convergence of the actual finite root and squared weight. Both grids, integer and half-integer, have nearest upper-edge angle at most \(\pi/L\). A completely flat fiber has exact exterior mass one, included by this compact estimate.

For the tails \(A\ge1\), the finite gap \(\Delta>0\) is relative to the \textbf{actual discrete} band top. Couple both continuous angles \(t_j\) to their nearest grid points \(\theta_j\). With \(\theta_{j,*}\) closest to zero, the positive function \[
 F=[\Delta+A(\cos\theta_{1,*}-\cos\theta_1)
                  +C(\cos\theta_{2,*}-\cos\theta_2)]^{-1}
\] has mean one and \(Z_{g,L,K}=1/\mathbb E F^2\) by the finite pole equation. The cells where either \(|\theta_j|<4\pi/L\) have total probability \(O(1/L)\). Else, the quadratic cosine bounds and \(|t_j-\theta_j|\le\pi/L\), \(|\theta_{j,*}|\le\pi/L\) imply \(\cos\theta_{j,*}-\cos\theta_j\ge c(1-\cos t_j)\), with for example \(c=1/8\). Set \(Y=c[A(1-\cos t_1)+C(1-\cos t_2)]\), and choose \(\eta>0\) with \(\mathbb E(\eta+Y)^{-1}=1/4\). Such a unique \(\eta\) exists, also for \(C=0\), by divergence at zero and decrease to zero at infinity. On the complement of the union \(D\) of exceptional cells and \(Y<\eta\), we have \(Y\ge\eta\) and \(F\le1/Y\le2/(\eta+Y)\), so \(\mathbb E(F\mathbf1_D)\ge1/2\). Cauchy-Schwarz gives \(Z_{g,L,K}\le4\Pr(D)\).

For the continuum resolvent with scaled hoppings \(U,V\), integrating the larger angle, using \(1-\cos(\pi s)\ge2s^2\) for \(0\le s\le1\), bounds the gap equation \(1=\mathbb E(d+U(1-\cos\theta)+V(1-\cos\varphi))^{-1}\) by \(1\le\operatorname{arsinh}\sqrt{2V/d}/(2\sqrt{UV})\). The cubic term of the sinh expansion gives \(d\le C/[U(1+UV)^2]\), and the \(V=0\) exact one-angle formula has gap \(\le1/(2U)\). Rescale by fixed factors to the equation for \(\eta\), giving \(\eta\le C'/[A(1+AC)^2]\). The larger angle alone gives \(\Pr(Y<\eta)\le C\sqrt{\eta/A}\). Hence \[
 Z_{g,L,K}\le C'/L+C'/[A(1+AC)].
\] The corresponding continuum \(Z\) has the same tail bound without \(L^{-1}\): repeat this mean-one/Cauchy argument directly in continuous angles without exceptional cells. These bounds are for weights; we must square them for the plateau.

In physical scaled distance variables \(u=2(\pi-|K_1|)/g,\ v=2(\pi-|K_2|)/g\), \(A,C\) are comparable to \(u,v\), and each half-branch has step \(h=4\pi/(Lg)\to0\), starts at zero or \(h/2\). Sort \(u\ge v\); \(h\sum_v(1+cuv)^{-2}\le C(h+u^{-1})\) by a decreasing-function sum. The normalized squared tail beyond \(u>M\) of the nonconstant bound is thus at most \(C h\sum_{u>M}u^{-2}(h+u^{-1})\le C(h/M+M^{-2})\) for fixed \(M\ge1\), large \(L\). The \(L^{-2}\) squared term, after dividing the physical average by \(g^2\), contributes \(O((Lg)^{-2})\). This gives tightness for both finite and infinite sampled exterior squared weights. Compact convergence plus these squared tails proves both \[
 D_L^{\rm pole}:=\langle|Z_{g,L,K}^2-Z(a_1/g,a_2/g)^2|\rangle_L=o(g^2),
 \qquad \langle Z_{g,L,K}^2\rangle_L/g^2\to C_2.
 \tag{A23}
\] For the latter, the compact Riemann sum of scaled distances on two half-branches per coordinate tends to \((2\pi)^{-2}\int Z(A,C)^2 dA\,dC\); the two branches are included, and endpoint double-counting errors vanish as \(h\to0\). This also verifies the absolute transfer, not merely a global signed difference. In particular it controls pole subtraction on every moving subset. No uniform lower gap at unbounded scaled hoppings was required.

In the normalized triangular time measure at the true short time and the original restricted momentum measure on \(\mathcal C\), the squared continuum norm \(Q\le CL^{-1}\sqrt R\,\ell=CL^{-17/10}\ell\) by (A22). The squared infinite pole norm is \(S=O(g^2)\) by (A23). Minkowski and the upper triangular comparison for true projector weights bound the total finite diagonal by \((\sqrt S+\sqrt Q+Ce^{-cL})^2\). Subtract the \textbf{actual finite exterior mass squared} on this subset, then apply the absolute (A23): \[
 \langle\mathbf1_{\mathcal C}(D_K-Z_{g,L,K}^2)\rangle_L
 \le D_L^{\rm pole}+C[Q+g\sqrt Q+e^{-c'L}].
\] The explicit relative errors satisfy \[
 Q/g^2\le CL^{-151/800}\ell/X,\quad
 \sqrt Q/g\le CL^{-151/1600}\sqrt\ell/\sqrt X,\quad
 e^{-c'L}/g^2\le L^p e^{-c'L}/X .
\] Each tends to zero. The absolute transfer is \(o(g^2)\) by the verified \(Lg\to\infty\); no rate stronger than this is needed. This is the interacting nonexterior estimate at the actual rejected corner.

\subsubsection{Exact collapsed axes}\label{exact-collapsed-axes}

If one relative hopping vanishes, the contact cyclic subspace stays on the other coordinate (the inactive relative coordinate remains the origin). Thus its scalar spectral measure is the one-active-coordinate twisted ring with positive rank-one contact. There is exactly one upper exterior contact-visible root, by strict decrease of the empirical free resolvent above its largest energy; positivity excludes roots below the band. Rank-one interlacing or the monotone gap equation puts every nonexterior visible energy in the discrete free range, hence in \([-a,a]\). If both hoppings vanish there is only the contact atom of mass one, counted as exterior.

For a nonexterior eigenvalue with positive contact weight, choose the normalized vector \(P_\lambda|0\rangle/\sqrt{w(\lambda)}\), not an arbitrary eigenvector. Its contact amplitude squared is exactly \(w(\lambda)\), even if the eigenspace has other vectors. Gauge the twist to the seam. On the physical segment \(j=0,\ldots,L-1\) the free nearest-neighbor recurrence at \(1\le j\le L-2\) gives \(\psi_j=c_0\cos(j\theta)+c_1\sin(j\theta)\), with \(\lambda=-a\cos\theta\), \(c_0=\psi_0\). At \(\theta=0,\pi\) use affine sequences with possible staggering. No seam condition is omitted for a lower norm bound: it merely restricts allowable coefficients.

For \(\min(\theta,\pi-\theta)L\ge4\), the two-function discrete Gram matrix has smallest eigenvalue at least \(L/2-1/(2|\sin\theta|)\ge cL\), by the geometric sum and \(|\sin\theta|\ge(2/\pi)\min(\theta,\pi-\theta)\). In the regime \(s=L\min(\theta,\pi-\theta)\in[0,4]\), absorb possible staggering and use functions \(\cos(sj/L),\sin(sj/L)/s\), with the latter equal to \(j/L\) at \(s=0\). Their normalized discrete Gram matrices converge uniformly in \(s\in[0,4]\) to the continuous Gram on \([0,1]\); uniformity follows from continuity with bounded derivatives on this compact domain. The limiting functions are linearly independent for every \(s\), including \(s=0\) where they are \(1,x\). Compactness supplies a uniform positive lower eigenvalue. This proves \(\sum_j|\psi_j|^2\ge cL|\psi_0|^2\) for large \(L\) also at the band edges, for complex coefficients and either seam. Thus \(w(\lambda)\le C/L\) for every nonexterior visible atom, and since their masses sum to at most one, the nonexterior diagonal on any axis fiber is at most \(C/L\). There are at most \(2L\) such physical total momenta, none on odd sizes. Consequently \[
 \langle\mathbf1_{\mathcal A}D_{{\rm rest},K}\rangle_L
 \le C L^{-2},\qquad
 \langle\mathbf1_{\mathcal A}D_{{\rm rest},K}\rangle_L/g^2
 \le C L^{-391/800}/X\to0.
\] The recurrence controls the whole scalar projector weight at exact endpoints without applying the positive-hopping resolvent or inverse-product estimates at zero.

\subsection{Combination and limits}\label{combination-and-limits}

The good-sector ratio \(C/X\), strip (A21), corner absolute subtraction, and axis ratio exhaust the original physical momentum measure on the smaller-coupling branch. All tend to zero even for an arbitrarily slowly diverging \(X\). The larger branch separately follows from the earlier criterion (7). If a path visits both infinitely often, both restricted sequences have the same limit, hence the full path does. Absolute exterior transfer gives the unchanged \(C_2\). This proves (A2) without extrapolating from a free estimate alone.

\section{No far-resolvent exception on a fixed regular bulk}
\label{sec:regular-far}
For a physical momentum \(K\), let \(\mu_{0,K}\) be its free scalar
contact probability measure. Its energy levels are
\(-a\cos p-b\cos q\), with the native angles \(2\pi(j+\sigma)/L\)
and \(\sigma\in\{0,1/2\}\) as above; the measure gives each ordered
grid pair mass \(L^{-2}\). Thus coincidences are grouped with their
true multiplicity. Fix \(c,d>0\) and restrict
\[
 {\cal B}_{c,d}=\{c\le a,b\le4,\quad -a-b\le E\le a+b,\quad
            \operatorname{dist}(E,\{\pm a\pm b\})\ge d\}.
\]
This is a fixed separation from both band edges and both interior
critical energies, including when the latter coincide.
Define
\[
 H_{r,K}(E)=\int_{|e-E|>r}\frac{d\mu_{0,K}(e)}{E-e}.
\]
For arbitrary \(L\to\infty\), \(g_0\to0^+\), \(h=g_0/L\),
\begin{equation}\label{eq:far-regular}
 g_0\sup_{(a,b,E)\in{\cal B}_{c,d}} |H_{h,K}(E)|\longrightarrow0.
\end{equation}
The lattice shifts here are the actual shifts, and the estimate even
holds uniformly for either allowed shift at either coordinate.
There is no assumption on the rate of \(g_0\to0\) for this free
estimate. The role of \(Lg_0\to\infty\) in the natural-scale plateau
problem is distinct.

\subsection{The narrow-shell lattice count}
For every \(s_L>0\) with \(Ls_L\to0\), uniformly in the same threshold
parameters and shifts,
\begin{equation}\label{eq:regular-shell}
 L\mu_{0,K}([E-s_L,E+s_L])\longrightarrow0 .
\end{equation}
To see this, put \(z=-E\) and count the actual pairs with
\(|a\cos p+b\cos q-z|\le s_L\). Fold each angle to \([0,\pi]\);
integer and half-integer shifts are preserved by reflection, and
every folded point has multiplicity at most two. If both sines
were small, the energy would lie within \(O(\sin^2p+\sin^2q)\) of
one of the four critical values. Hence at least one sine is at
least \(\zeta>0\) at any shell point, uniformly for small \(s_L\).
Use two charts, one for each choice, counting overlaps harmlessly.
In the chart \(\sin q\ge\zeta\), the inverse cosine gives
\[
 q=f(p)+O(s_L),\qquad f(p)=\arccos((z-a\cos p)/b),
 \qquad \sin f\ge\zeta/2.
\]
The domain of the last inequality is an interval by monotonicity.
For a fixed \(p_j=2\pi(j+\sigma_1)/L\), there is at most one folded
\(q\)-candidate for large \(L\), and it requires
\begin{equation}\label{eq:phase-test}
 \operatorname{dist}(Lf(p_j)/(2\pi)-\sigma_2,\mathbb Z)\le C Ls_L .
\end{equation}
The identical argument with coordinates interchanged covers the
other chart.

With \(u=\cos p\), differentiation gives
\[
 f''(p)=-\frac{aQ(u)}{b^3\sin^3 f(p)},\qquad
 Q(u)=az+(b^2-a^2-z^2)u+az u^2 .
\]
For positive hoppings, the zero polynomial occurs only at \(a=b,z=0\),
which is excluded. The maximum absolute coefficient is thus bounded
below uniformly on the fixed compact regular parameter set.
If the sublevel set \(\{|Q(u)|\le\tau\}\subset[-1,1]\) has positive
length \(m\), choose three points in it separated by at least a fixed
multiple of \(m\) using its Lebesgue quantiles. Quadratic interpolation
bounds the coefficients by \(C\tau/m^2\); hence \(m\le C\sqrt\tau\).
The set has a uniformly bounded number of components, and the
square-root modulus of inverse cosine gives angular length at most
\(C\tau^{1/4}\). Zero-length components contribute only a bounded
number of grid points. The low-curvature portion therefore costs
at most \(CL\tau^{1/4}+C\) candidates. On the remaining bounded
number of intervals \(c'\tau\le|f''|\le C'\), with constant sign.

For each nonzero fixed integer Fourier mode \(m\), the phase for
\eqref{eq:phase-test} is \(F_m(j)=mL f(2\pi(j+\sigma_1)/L)-2\pi m\sigma_2\).
Its derivative twice in the real grid index is
\((4\pi^2m/L)f''\), not the derivative in the angle variable alone.
The fixed-comparability second derivative sum bound used above
bounds the exponential sum on these intervals by \(C_{\tau,m}\sqrt L\).
For fixed \(N\ge2\), the nonnegative Fej\'er polynomial
\(N^{-1}|\sum_{k=0}^{N-1}e^{2\pi i k v}|^2\) is at least \(cN\)
when \(\operatorname{dist}(v,\mathbb Z)\le1/(2N)\).
Once \(CLs_L\le1/(2N)\), divide this majorant by \(cN\), sum its
finitely many Fourier modes, and obtain an upper count of
\(CL/N+C_{\tau,N}\sqrt L\) on the retained intervals.
After restoring the low-curvature intervals, charts and both
folding factors, the count divided by \(L\) is bounded by
\(C\tau^{1/4}+C/N+C/L+C_{\tau,N}/\sqrt L\).
Take the limit with \(\tau,N\) fixed, then send \(\tau\) to zero
and \(N\) to infinity. This proves \eqref{eq:regular-shell};
no arithmetic subsequence or moving cutoff is assumed.

\subsection{Signed cancellation and the interacting interpretation}
The free continuum comparison law \(\mu^\infty_{a,b}\) uses two
uniform angles. Its CDF differs uniformly from that of the finite
law by \(O(1/L)\): condition on the first angle and count the
second monotone-half-circle intervals with error \(O(1/L)\);
the resulting continuous conditional probability is itself
monotone on both half-circles, so the remaining grid average
costs at most its total variation divided by \(L\).
This also bounds the difference of left limits.
The strict truncated Cauchy kernel has total variation \(O(1/r)\)
including both jumps; integrate on \((-\infty,E-r)\) and
\((E+r,\infty)\), using the left limit at \(E-r\) and the CDF value
at \(E+r\). Then
\[
 \left|H_{r,K}(E)-
     \int_{|e-E|>r}\frac{d\mu^\infty_{a,b}(e)}{E-e}\right|
 \le \frac{C}{Lr}
\]
also when a free grid atom is exactly at a cutoff.

The continuum density has a uniform \(C^1\) bound on a fixed energy
neighborhood of every eligible \(E\): the same sine separation
allows a smooth partition in the two charts, then change variables
from the invertible angle to energy there. The smooth cutoffs
vanish near the angular endpoints of each invertible chart, so
the energy derivative of the integrand is uniformly bounded,
including after extension by zero. In a fixed symmetric energy
annulus the density's constant part cancels, and the remainder
is bounded by its derivative. The rest of the probability
measure is a fixed distance away. Hence the continuum truncated
signed integral is bounded uniformly in \(r\).

Now fix \(M>1\) independently of \(L\) and \(g_0\). At \(r=Mh\)
the preceding comparison gives \(g_0|H_{r,K}|\le Cg_0+C/M\).
The finite inner annulus costs at most
\[
 \frac{g_0}{h}\mu_{0,K}([E-r,E+r])
   =L\mu_{0,K}([E-r,E+r])=o(1)
\]
by \eqref{eq:regular-shell}, since \(Lr=Mg_0\to0\).
Let \(M\to\infty\) after the uniform limit superior; this proves
\eqref{eq:far-regular}.

Consequently the exceptional set \(|H_{h,K}(E)|>1/(4g_0)\)
is eventually empty on the fixed regular bulk. For actual
contact-visible nonexterior roots at \(g\in[g_0,2g_0]\), the scalar
rank-one equation is \(gG_0(\lambda)=1\) on disjoint open gaps,
and the true grouped scalar projection weight is
\(w=-1/(g^2G_0'(\lambda))=\lambda'(g)\).
The exceptional contribution therefore vanishes there, even
before averaging over coupling. This conclusion places no bound
on the squared weights of the remaining, near-energy roots.
Small hoppings and critical neighborhoods are not covered.
The global sufficient exponent \(1209/800\) above and the open
full-plateau question under only \(Lg\to\infty\) are unchanged.

\section{Exact free coincidences and a near-equal transfer sector}
\label{sec:free-exact-near}

The sufficient interacting plateau scale proved above is unchanged.
The following results address components of a free pair count at the
natural exterior-pole scale \(Lg\to\infty\). They do not bound the
full interacting diagonal ensemble on that scale.

On the physical momentum fiber \(m=(m_1,m_2)\in(\mathbb Z/L)^2\), write the
relative energies as
\[
 \epsilon_{m;x,y}=-2\bigl[\cos(2\pi x/L)+\cos(2\pi(m_1-x)/L)
                    +\cos(2\pi y/L)+\cos(2\pi(m_2-y)/L)\bigr].
\]
The free contact vector has scalar measure equal to the pushforward
of uniform weight \(L^{-2}\) on the \(L^2\) ordered relative grid points.
Write \(N_m(E)\) for their multiplicity. Thus the momentum-averaged
free exact-collision mass is
\[
 \mathcal C_L=L^{-6}\sum_m\sum_E N_m(E)^2.
 \tag{B1}
\]
The uniform ordered weights in (B1) are not weights of interacting
spectral projectors.

\subsection{Uniform counting of exact free collisions}
In a noncollapsed fiber (both relative hoppings nonzero), every
nonzero free energy has multiplicity bounded by an absolute constant.
The zero-energy multiplicity is at most \(2L\).
Consequently \(\mathcal C_L=O(L^{-2})\), including the collapsed axes.

For the nonzero-level assertion, hold fixed one initial grid
point and impose equality with a final point \((u,v)\).
Writing each cosine as two roots of unity gives a signed relation
of sixteen labelled terms in \(L\)-th roots of unity.
Partition the labelled terms into minimal zero-sum blocks, including
multiplicities. Mann's theorem for irreducible rational relations
\cite{mann1965} implies that the orders of ratios within each block
divide \(P=2\cdot3\cdot5\cdot7\cdot11\cdot13=30030\).
Thus the exponents in a block agree modulo \(M=L/\gcd(L,P)\).
This use of signed coefficients introduces no half-period shifts.

For clarity the requisite cyclotomic step can also be recovered
directly. Divide one minimal block by a root in it and let \(N\)
be the least common multiple of the orders of the resulting roots,
including the root \(1\). For \(p^a\Vert N\), collect coefficients
by the residues of their \(p\)-primary exponents modulo \(p\),
over the field generated by the \((N/p)\)-th roots. If \(a\ge2\),
a primitive \(p^a\)-th root has degree \(p\) over that field, so
every such group has zero sum. Minimality allows only one nonempty
group, necessarily the residue of \(1\); this contradicts the
definition of \(N\). If \(a=1\), the minimal polynomial is
\(1+X+\cdots+X^{p-1}\); the grouped coefficients are all equal.
If \(p\) is larger than the block size there is an empty group,
and the same contradiction follows. This establishes the bound
on ratio orders for the signed blocks.

The \(u\) exponents are \(u,u-m_1,-u,m_1-u\), with the analogous
list for \(v\). A block linking a final variable to an initial term
pins its residue modulo \(M\); linking opposite slopes of one
variable pins it up to at most two residues. Any link between \(u\)
and \(v\) propagates such a pin, since its coefficients are
\(\pm1\). If an unpinned variable is isolated from the other one,
every one of its blocks must use only its own same-slope terms.
There are at most two such terms, with the same coefficient. A
vanishing pair would require \(e^{2\pi i m_i/L}=-1\), exactly a
collapsed direction. If both variables are linked but unpinned,
all final terms are in pure-final blocks, giving energy zero.
Thus for noncollapsed fibers and nonzero energy both variables are
pinned for every admissible partition. Each has at most
\(\gcd(L,P)\le P\) lifts per residue. There are at most four residue
pairs per partition and a bounded number of partitions of sixteen
labelled positions, yielding the absolute bound.

At zero energy on a noncollapsed fiber, fix one coordinate;
the other must solve a single nonconstant cosine equation and
has at most two grid solutions. Thus \(N_m(0)\le2L\). For such
fibers, \(\sum_E N_m(E)^2\le (C+4)L^2\) since \(\sum_E N_m(E)=L^2\).
With one collapsed coordinate, every level has multiplicity at
most \(2L\), hence its total squared mass is at most \(2/L\).
There are at most \(2L\) such momenta. If both coordinates collapse,
there is only one such momentum (only for even \(L\)), with unit
total squared mass. Averaging gives (B1) of order \(L^{-2}\).
In particular it is \(o(g^2)\) along every \(Lg\to\infty\) path.
The native-grid proof handles both parities without generic-momentum
assumptions.

\subsection{A near-equal large-transfer sector}
Fix positive hopping and critical-energy margins, and let \(B'_m\)
denote the set inside the free band with distance at least the
chosen positive collar width from its four critical energies.
The normalized free Lorentzian pair count is
\[
 Q_h^{\rm reg}=L^{-6}\sum_{m,x,x',y,y'}
  \mathbf1_{B'_m}(\epsilon_{m;x,y})
  W_h(X+Y),\qquad W_h(t)=\frac{h^2}{t^2+h^2}.
 \tag{B2}
\]
Here \(h=g/L\), \(X,Y\) are the two componentwise initial-minus-final
energy transfers, and only the fixed regular hopping region is
summed. The exact-equality contribution to (B2) is bounded by (B1)
because \(W_h(0)=1\). The following estimate also controls a
genuinely distinct near-resonant sector.

In each parity class of the native integer representatives for
\(m_i\), put \(C_{m_i}=\cos(\pi m_i/L)\) and use the shifted relative
indices \(j\) with angle \(2\pi(j+\sigma_i)/L\), where
\(\sigma_i=-m_i/2\bmod1\) is \(0\) or \(1/2\).
Write \(|X|=A C_{m_1}\), \(|Y|=B C_{m_2}\).
In one dimension \(A=8S_rS_s\), \(S_r=\sin(\pi r/L)\), with
\(r=j+j'+2\sigma_i\), \(s=j-j'\) modulo \(L\).
The inverse equations are \(2j=r+s-2\sigma_i\), \(j'=j-s\).
They give one inverse for odd \(L\) and at most two for even \(L\);
one may dominate nonnegative counts by twice the unrestricted
sine product grid, not identify its probability law with the even grid.

Let \(\mathcal N_L\) require opposite signs \(XY<0\),
\(\min(|X|,|Y|)>L^{-1}\) and \(|A-B|\le L^{-1}\).
Then \(A,B>L^{-1}\) and the kernel is
\(W_h(A C_{m_1}-B C_{m_2})\): only after this replacement may the sign
restriction be dropped for an upper bound. For a fixed amplitude \(a\)
the probability that \(B\in[a-L^{-1},a+L^{-1}]\) is at most
\(C L^{-1}\log(2+1/a)\) for \(a\ge L^{-1}\).
Here is the discrete comparison. Each conditional sine threshold
is at most two intervals and has grid discrepancy \(C/L\).
Its conditional continuous probability is monotone on each half of
the outer interval and has bounded variation, giving another \(C/L\)
discrepancy for the product CDF. The continuous product density at
\(z\in(0,1)\) is
\(4\pi^{-2}\int_z^1[(1-x^2)(x^2-z^2)]^{-1/2}dx\).
Splitting at \(2z\) for small \(z\) bounds it by \(C\log(2/z)\);
near one the integral of \([(1-x)(x-z)]^{-1/2}\) is bounded.
After accounting for the inverse multiplicity, this proves the
claimed interval bound and
\(\Pr(0<A\le t)\le C[t\log(2+1/t)+L^{-1}]\).
Dyadic bins down to \(1/L\) give
\[
 \mathbb E[\mathbf1_{A\ge L^{-1}} A^{-\beta}\log(2+1/A)]
 \le C\begin{cases}1,&\beta=0,1/2,\\
                      \log^3(2L),&\beta=1.\end{cases}
\]
Indeed the bin \(A\asymp2^{-k}\) is bounded by
\(C2^{\beta k}(k+1)[2^{-k}(k+1)+L^{-1}]\).
Conditioning on \(A\) in the two relative grids and applying the
interval bound multiplies each weighted moment by \(O(L^{-1})\).

For fixed admissible \(A,B\) (comparable within a factor of two), the
momentum count for \(|A C_{m_1}-B C_{m_2}|\le s\), normalized by \(L^2\)
on these physical parity classes, is \(C(s/A+L^{-1})\) where at least
one cosine angle has absolute value bounded below by a fixed positive
angle. Count along that axis, using the derivative and the true
stride-two spacing, and sum the other axis. When both angles are
near zero, the square-root modulus of inverse cosine gives
\(C(\sqrt{s/A}+L^{-1})\) by the same row count, including the turning
point. Dyadic shells with weights \(O(2^{-2k})\) turn these into bounds
\(C(h/A+L^{-1})\) and \(C(\sqrt{h/A}+L^{-1})\) for the Lorentzian.
Combine with the three amplitude moments to obtain
\[
 Q_h^{\rm reg}[\mathcal N_L]
 \le C\left(\frac{h\log^3(2L)}{L}+\frac{\sqrt h}{L}+L^{-2}\right)
 =o(g^2),\qquad Lg\to\infty .
 \tag{B3}
\]
Dividing by \(g^2\) gives respectively
\(O(\log^3(2L)/(L^2g))\), \(O((Lg)^{-3/2})\), and \(O((Lg)^{-2})\).
The momentum row errors in this argument are discrete, not canceled
by an assumed density.

For disjoint bookkeeping apply (B1) to all exact pairs and (B3)
only to the nonexact pairs in \(\mathcal N_L\), a restriction that
only reduces the latter upper bound. Distinct unequal-amplitude
near-collisions are not controlled by the exact roots-of-unity
argument. Neither (B1) nor (B3) gives the full natural-scale
interacting plateau.

\subsection{A fixed transverse unequal-amplitude patch}
An arithmetic gain is also available for some macroscopically different
amplitudes. This is a local result for the free count (B2), not an
extension to all distinct near-collisions.

Put \(u=\pi m_1/L,\ v=\pi m_2/L\), and write the selected actual relative
angles as \(p=r+s,\ p'=r-s,\ q=R-S,\ q'=R+S\).
Then the energy difference is \(A\cos u-B\cos v\) with
\(A=8\sin r\sin s\), \(B=8\sin R\sin S\). Center the patch at
\[
 (v,r,s,R,S)=(\pi/4,\pi/3,\pi/6,\pi/4,\pi/6),\qquad
 u=\arccos(1/\sqrt3).
\]
Here \(A=2\sqrt3\), \(B=2\sqrt2\), both terms are equal to \(2\),
and the initial energy is \(-(\sqrt3+1)\). Both hoppings exceed \(2\);
the energy is more than \(2\) from each of the four critical energies.
The derivative in \(u\) is nonzero. Thus on a fixed product
neighborhood \(\mathcal P\) of this center, the surface is the graph
of \(u=f(t)=\arccos((B/A)\cos v)\), where \(t=(v,r,s,R,S)\).
Choose the five-dimensional base box small enough that the graph
stays strictly inside the \(u\) interval and all the sign and
regularity margins remain strict.

For each actual momentum parity, \((r,s)\) is obtained from the two
native relative angles by taking their half-sum and half-difference.
Writing \(r=(\pi/L)(j+j'+2\sigma_1)\) and
\(s=(\pi/L)(j-j')\), the two integer labels of the sums before
the shift have equal parity. Splitting each pair into its two
allowed parity patterns yields a finite family of translated
rectangular grids of spacing \(2\pi/L\), with unit inverse
multiplicity on these interior charts; the same holds for \(R,S\).
The \(v\)-grid also has spacing \(2\pi/L\) after fixing its parity.
The root index in \(u\), after fixing \(m_1\bmod2=\varepsilon\), is
\(d_L(t)=L f(t)/(2\pi)-\varepsilon/2\).
All normalized probabilities retain the original factor \(L^{-6}\).

Let \(z_*=\log\cos v+\log\sin R+\log\sin S-\log\sin r-\log\sin s\),
so that \(f=G(z_*)\) and \(G(z)=\arccos(e^z)\).
The Hessian of \(z_*\) is diagonal and nonsingular. The rank-one
update for \(\nabla^2 f\) multiplies the determinant of \(G'\nabla^2z_*\)
by
\[
 1+\frac{\cos^2 r+\cos^2 s-\cos^2 R-\cos^2 S-\sin^2v}
 {1-e^{2z_*}}.
\]
At the center the numerator is \(-3/4\) and the denominator \(2/3\);
the factor is \(-1/8\). By shrinking the box by a fixed amount,
take a smooth compactly supported \(\chi\ge1\) on its base,
with \(\chi\ge0\) and with the Hessian uniformly close to its
invertible center value throughout a convex neighborhood of the
support. Then \(\nabla f\) there is bi-Lipschitz (integrate the
Hessian along each segment and compare with the center matrix).

On any translated five-grid \(t\in(2\pi/L)(\mathbb Z^5+\beta)\), set
\(S_k=L^{-5}\sum_t\chi(t)e^{2\pi i k d_L(t)}\).
Poisson summation gives a fixed prefactor times the sum over
\(n\in\mathbb Z^5\) of
\[
 e^{2\pi i n\cdot\beta-\pi i k\varepsilon}
 \int \chi(t)e^{iL(kf(t)-n\cdot t)}\,dt .
\]
For \(|n|\le Ck\), put \(\lambda=Lk\).
The subset where \(|\nabla(f-(n/k)\cdot t)|\le\rho\) has volume
\(O(\rho^5)\). This bounds the innermost region
\(\rho\lesssim\lambda^{-1/2}\) by \(O(\lambda^{-5/2})\).
On each dyadic gradient shell above it, three integrations by
parts cost \(O(\lambda^{-3}\rho^{-6})\) pointwise; the shell
volume is \(O(\rho^5)\). Their sum is \(O(\lambda^{-5/2})\),
uniformly in \(n/k\). For \(|n|>Ck\) with \(C\) large, the normalized
phase has gradient bounded below, and integrations by parts give
\(O_N((L|n|)^{-N})\). Summing the \(O(k^5)\) bounded-range terms
and the far tail gives \(|S_k|\le C(k/L)^{5/2}\).

The Fej\'er polynomial of degree \(K-1\) is nonnegative and
is at least \(4K/\pi^2\) on the circle interval of radius \(1/(2K)\).
Cover a near-integer interval of radius \(\delta\) by
\(O(1+K\delta)\) such intervals and use the bound for \(S_k\).
The weighted near-integer mass is at most
\(C(\delta+K^{-1})(1+L^{-5/2}K^{7/2})\).
For a physical energy radius \(z\le c/L\) with small fixed \(c\),
the \(u\)-derivative yields the condition \(\delta=O(Lz)\)
and at most one candidate \(u\) per fixed parity row.
The last coordinate's normalization supplies another factor \(1/L\).
Take \(K=\lfloor L^{2/3}\rfloor\) and sum the finite parity classes;
the normalized pair sublevel mass is at most
\(C(z+L^{-5/3})\). For \(z\ge c/L\) the elementary derivative
row estimate is already \(O(z)\). Excluding exact equality can only
reduce these nonnegative upper bounds. Dyadic Lorentzian shells
then give, with \(h=g/L\),
\[
 Q_h^{\rm reg}[\mathcal P,\ \epsilon\ne\epsilon']\le
 C_{\mathcal P}(h+L^{-5/3}).
\]
For \(H=Lg\), after division by \(g^2\) this yields
\(C_{\mathcal P}(H^{-1}+L^{1/3}H^{-2})\), which is insufficient
on arbitrary paths with \(H\to\infty\). This calculation keeps the
actual grid arithmetic and the regional saving over the elementary
row error, but does not prove that larger near-collision weights
occur along slow paths.
\subsection{Cubic cancellation in the sublinear frequency band}
On the unchanged patch the critical-value phase improves the local
power to \(33/19\). Let \(H_f=\nabla^2 f\) and, on the image of the
gradient chart, \(T=(\nabla f)^{-1}\). The stationary value is
\(\Phi(b)=f(T(b))-b\cdot T(b)\), and its amplitude is the fixed smooth
function
\[
 a_*(b)=\chi(T(b))|\det H_f(T(b))|^{-1/2},
\]
extended by zero. This extension is smooth, since the fixed bump
has compact support in the gradient chart. The signature of \(H_f\)
is constant on the chart. For the integral with \(b=n/k\), uniform
stationary phase at parameter \(kL\) gives this amplitude times
\((2\pi/kL)^{5/2}\) and a constant unit signature factor, with
error \(O((kL)^{-7/2})\). This uniform estimate includes stationary
points at the cutoff boundary: take the Morse chart on a fixed
neighborhood of the compact support, use a smoothly cut-off amplitude,
and use integration by parts for parameters outside the neighborhood
of its gradient image. In the local quadratic integral, expanding
the transformed amplitude by Fourier inversion gives the error
by the uniformly bounded second weighted Fourier moment. There are
\(O(k^5)\) bounded dual aliases. The far aliases contribute
\(O(L^{-6}k^{-1})\) by six integrations by parts as above.

The cubic tensor is not identically zero at any point of the bump
support. In the primal chart the vector \(w=(0,\cot s,-\cot r,0,0)\)
annihilates \(Dz_*\); keeping \(w\) fixed at each point for the tensor
calculation gives
\[
 D^3z_*[w,w,w]=-2\cot r\cot s(\cot^2s-\cot^2r)\ne0.
\]
The fixed chart has \(0<s<r<\pi/2\). Hence
\(D^3f[w,w,w]=G'(z_*)D^3z_*[w,w,w]\ne0\).
The Legendre tensor satisfies
\(D^3\Phi[d,d,d]=D^3f[H_f^{-1}d,H_f^{-1}d,H_f^{-1}d]\)
at the corresponding points, so it too is nonzero.
The finite integer grid \(\{0,1,2,3\}^5\) detects every nonzero cubic
by successive univariate interpolation. Reduce the chosen directions
to primitive ones and use a finite smooth partition on the amplitude's
support, subordinate to balls where one such directional cubic is
bounded away from zero and has fixed sign.

On a line parallel to such a primitive direction, the length is
\(O(k)\), and the third derivative of
\(kL\Phi(n/k)+2\pi n\cdot\beta\), in the integer line step, is comparable
to \(\lambda=L/k^2\). The parity term is exactly linear. The
one-dimensional differencing step of size
\(J\asymp\lambda^{-1/3}\) gives
\[
 \left|\sum e^{iP(m)}\right|
 \lesssim k\lambda^{1/6}+\sqrt{k}\lambda^{-1/6}.
\]
Indeed a difference of shift \(j\) has fixed-sign second derivative
comparable to \(j\lambda\); the classical second derivative bound
is \(O(k\sqrt{j\lambda}+(j\lambda)^{-1/2})\).
Substitution in the squared differencing inequality proves the
displayed bound. In this use \(\sqrt L\le k\le L^{14/19}\);
if \(\lambda\) is bounded below the trivial bound suffices, and on
intervals shorter than \(J\) it also suffices since \(k\sqrt\lambda=\sqrt L\).
The ball intersects each dual line in an interval. The smooth
line weight has uniformly bounded total variation, so summation by
parts preserves the bound for the weighted line. There are \(O(k^4)\)
such lines in a fixed unimodular lattice basis. The chart partition
sums to one on the complete original stationary support.

Multiplying the weighted dual bounds by the stationary factor, and
adding the entire alias remainders, yields
\[
 |S_k|\lesssim L^{-7/3}k^{13/6}+L^{-8/3}k^{7/3}
             +L^{-7/2}k^{3/2}+L^{-6}k^{-1}.
\]
The low frequencies \(k<\sqrt L\) have total \(O(L^{-3/4})\) by the
absolute dual bound. With \(K=\lfloor L^{14/19}\rfloor\) the sums of
the two new leading terms are respectively \(O(1)\) and
\(O(L^{-4/19})\), and both error sums tend to zero.
The same positive translated Fej\'er interval majorants and Lorentzian
shells then give \(Q_h^{\rm reg}[\mathcal P,\epsilon\ne\epsilon']
\le C_{\mathcal P}(h+L^{-33/19})\), with unchanged parity normalization.
This certifies negligibility relative to \(g^2\) on this patch
when \(Lg/L^{5/38}\to\infty\). It still does not control arbitrary
\(Lg\to\infty\), the remaining regions, or the interacting plateau.

\section{The physical square-torus exterior pole at finite \texorpdfstring{\(Lg\)}{Lg}}
\label{sec:parity-crossover}

The exterior coefficient in Section 10 is the dense-corner limit.
At \(L\to\infty\), \(Lg\to H\in(0,\infty)\), the corner mesh
does not become dense in scaled hopping. Keep the actual physical
periodic torus and its total-momentum-dependent relative shifts.
Write \(P_{\rm pole}(g,L)=L^{-2}\sum_K Z_{g,L,K}^2\) for the
upper exterior contact contribution to the diagonal ensemble.
For a fixed parity \(\epsilon\) of \(L\), we prove
\[
 L^2P_{\rm pole}(g,L)\longrightarrow S_\epsilon(H):=
 \sum_{j,l\in\mathcal J_\epsilon}
     \mu_\epsilon(j)\mu_\epsilon(l)
     Z(4\pi j/H,4\pi l/H)^2 .
 \tag{Crossover.1}
\]
Here \(Z(A,B)\) is the same continuous relative-fiber contact weight
with coupling one, and the series is finite. For even boxes
\(\mathcal J_{\rm e}=\{0,1,\dots\}\), \(\mu_{\rm e}(0)=1\) and
\(\mu_{\rm e}(j)=2\) otherwise. For odd boxes
\(\mathcal J_{\rm o}=\{1/2,3/2,\dots\}\) and \(\mu_{\rm o}=2\).
There is no extra noncorner term. Neither (Crossover.1) nor its
proof controls the other eigenvalues of the interacting diagonal
ensemble.

\paragraph{Exact edge and compact corner.}
With \(K_i=2\pi m_i/L\) in principal coordinates, set
\(A=4\cos(K_1/2)/g,\ B=4\cos(K_2/2)/g\).
In scaled energy units move each relative angular grid to the
continuous upper edge. The angles are
\(\theta_i=2\pi n_i/L-\pi(m_i+L)/L\) modulo \(2\pi\), either
integer or half-integer shifts. Let \(\theta_{i,*}\) be the
smallest absolute circular distance of a grid point from zero
(\(0\) or \(\pi/L\)). The true free top is
\(A\cos\theta_{1,*}+B\cos\theta_{2,*}\).
For the real gap \(\Delta>0\) from that top, define
\(X_i=A_i(\cos\theta_{i,*}-\cos\theta_i)\) with
\((A_1,A_2)=(A,B)\). The exact discrete product mean has
\[
 \mathbb E_L f=1,\qquad
 Z_{g,L,K}=(\mathbb E_L f^2)^{-1},\qquad
 f=(\Delta+X_1+X_2)^{-1},
 \tag{Crossover.2}
\]
by the scalar contact resolvent. The free-edge atom ensures
existence and uniqueness of the real pole even on the flattened
axes. No lower bound on the gap from the \emph{continuous} top is
used in the remote fibers. For \(A,B\) in a fixed compact square,
the true continuum gap above that top is bounded away from zero
by comparison with its value at the larger equal coefficients.
Uniform shifted Riemann sums for inverse powers one and two on
a bracket of that gap give \(Z_{g,L,K}\to Z(A,B)\) uniformly on
the compact square. Both grid shifts, including half-shifted
free edges, are covered. The task is to make this transfer tight
after summing in \(K\).

\paragraph{Separate the exceptional strips and their intersection.}
Couple each discrete angle to its nearest uniform circle point
\(t_i\), independently; each grid cell has weight \(1/L\).
Write \(E_i=\{|\theta_i|<4\pi/L\}\), of probability \(p_i\le C/L\),
and \(G_i=E_i^c\). On \(G_i\), the estimates
\(|\theta_{i,*}|\le|\theta_i|/4,\ |t_i|\le5|\theta_i|/4\)
and the elementary cosine bounds give
\(X_i\ge Y_i=cA_i(1-\cos t_i)\), with \(c=1/8\).
Let \(F_0(t)=\mathbb E(t+Y_1+Y_2)^{-1}\) and
\(J(t,x)=[t(t+2x)]^{-1/2}\), the one-angle mean.
The four primary cell classes yield
\[
 \mathbb E_L(t+X_1+X_2)^{-1}\le
 F_0(t)+p_1J(t,cB)+p_2J(t,cA)+p_1p_2/t.
\]
The last term is the product probability of the intersection,
not the mass of the exceptional union.

A residue bound needs more than an upper bound on \(\Delta\).
Choose thresholds with
\(F_0(\eta_0)=1/8\),
\(p_1J(\eta_1,cB)=p_2J(\eta_2,cA)=1/16\).
Retain the part of \(G_1G_2\) with \(Y_1+Y_2<\eta_0\);
the part of \(E_1G_2\) with \(Y_2<\eta_1\); the part of
\(G_1E_2\) with \(Y_1<\eta_2\); and all of \(E_1E_2\).
Outside these retained sets the mean of \(f\) is at most
\(1/4+1/8+1/8\): where \(Y\ge\eta\) use
\(f\le1/Y\le2/(\eta+Y)\). Independence preserves the strip
prefactors, even with one collapsed hopping (then the corresponding
complement is empty). By (Crossover.2) and Cauchy--Schwarz the
residue is at most four times the total retained probability.

Sort \(A\ge B\). The continuous pole-gap bound of Section 10,
obtained by integrating the larger angle first and using
\(\sinh x\ge x+x^3/6\), implies
\(\eta_0\le C/[A(1+AB)^2]\), since it applies to the
coupling-one pole at coefficients \(cA/8,cB/8\).
The main retained probability is therefore at most
\(C/[A(1+AB)]\) when \(A\ge1\), by the larger angle alone.
For \(B>0\),
\(\eta_1=\sqrt{(cB)^2+(16p_1)^2}-cB\le C p_1^2/B\);
the retained strip mass is at most
\(Cp_1\min(1,p_1/B)\) by the quadratic deficit.
For \(B=0\) retain at most \(p_1\), and similarly in the other
strip. This proves on both shifts, at the actual finite pole,
\[
 Z_{g,L,K}\le
 \frac{C}{A(1+AB)}
 +\frac{C}{L}\min\{1,(LB)^{-1}\}
 +\frac{C}{L}\min\{1,(LA)^{-1}\}
 +\frac{C}{L^2},\qquad A\ge1,\quad B\le A.
 \tag{Crossover.3}
\]
At zero inverse denominator the minimum is understood as one.
Without strip terms the same retained-set argument bounds
\(Z(A,B)\le C/[A(1+AB)]\) in the continuous problem.

\paragraph{Taking the physical corner sum.}
With \(j=L\,\operatorname{dist}(K_1,\pi)/(2\pi)\) and \(l\)
defined similarly, the exact scaled hopping in either coordinate
is \(A_L(j)=4\sin(\pi j/L)/g\). The finite index sets are the
integer or half-integer sets above, cut at \(L/2\); that terminal
index has multiplicity one. At fixed \(j\) we have
\(A_L(j)\to4\pi j/H\), and uniformly \(A_L(j)\asymp_H j\).
There is a positive lower bound on every nonzero scaled hopping
as \(Lg\to H>0\). Therefore the lattice errors of (Crossover.3)
are \(O_H(L^{-2})\) except on the even axes, where they are
\(O_H(L^{-1})\). Their squares total \(O_H(L^{-2}+L^{-1})\):
there are \(L^2\) nonaxis fibers and at most \(2L\) axis fibers.
The flat even corner \(A=B=0\) has \(Z_{g,L,K}=1\) exactly,
and has no odd counterpart. The one-active-angle fibers retain
their original shifts in (Crossover.2); the continuum weight
is \(Z(A,0)=(1+A^2)^{-1/2}\).

For the physical tail with \(j\ge l\) and \(j\) large, the square
of the first term of (Crossover.3) is bounded by
\(C_H j^{-2}(1+c_H j l)^{-2}\).
Sum in \(l\) by monotonicity, obtaining at most
\(1+(c_Hj)^{-1}\) for the inner sum on either limiting grid.
The tail of the \(j\)-sum above \(R_0\) is \(O_H(R_0^{-1})\),
including multiplicities and the transposed region.
This proves tightness of the unaveraged \(K\)-sum. Compact
corner convergence, followed by \(R_0\to\infty\), proves
(Crossover.1). It uses true finite-grid gaps throughout.
In particular \(P_{\rm pole}/g^2\to S_\epsilon(H)/H^2\).
As a separate limit \(H\to\infty\), the same continuous tail
bound controls Riemann sums on the scaled mesh \(4\pi/H\),
giving \(S_\epsilon(H)/H^2\to
(2\pi)^{-2}\int_{[0,\infty)^2}Z(A,B)^2\,dA\,dB=C_2\)
for either parity. Fixed finite \(H\) need not be thermodynamic,
and the result is not uniform for \(H\to0\) simultaneously
with \(L\to\infty\).

\section{When a single physical odd-box pole is resolved}
\label{sec:odd-log-cross}
The whole momentum sum in the preceding section is at fixed positive \(Lg\).
Here \(Lg\) can shrink with \(L\); we give a different statement,
about the exterior atom in one specified momentum fiber. The
infinite-lattice fixed-momentum Green function is standard
(\href{https://arxiv.org/abs/2305.02548}{Kornilovitch}).
It does not by itself tell whether the actual box resolves the
exponential gap or whether the top discrete level determines the pole.

Take odd \(L\), the actual total momentum \(K_1=K_2=\pi-\pi/L\),
and put
\[
 A=\frac{4\sin(\pi/(2L))}{g},\qquad \xi_L=A-\frac{\log L}{\pi}.
\]
Assume \(A\to\infty\). In coupling-one energies let \(\Delta_L>0\)
be the gap above the \emph{discrete} free top, \(d_L\) the signed
gap above \(2A\) (the continuous free top), and \(Z_L\) the contact
mass of the upper atom. The native edge-centered grids have shift
\(\sigma=0\) for \(L\equiv3\pmod4\) and \(\sigma=1/2\) for
\(L\equiv1\pmod4\), in each coordinate. Set \(M_0=1\),
\(M_{1/2}=4\) and \(b_\sigma=4\pi^2\sigma^2\).
The physical gap above the discrete top is \(g\Delta_L\).

\textbf{Theorem (single-fiber crossover).}
If \(\xi_L\to+\infty\), then
\[
 \Delta_L\sim \frac{M_\sigma A}{L^2\xi_L},
 \qquad Z_L\sim \frac{M_\sigma A^2}{L^2\xi_L^2}.
\]
If \(\xi_L\to-\infty\), then
\[
 \Delta_L\sim d_L\sim16A e^{-2\pi A},
 \qquad Z_L\sim32\pi A^2e^{-2\pi A}.
\]
If \(\xi_L\to\xi\in\mathbb R\), let \(y_\sigma\) be the unique
solution of \(\mathcal F_\sigma(y_\sigma)=\xi\) on
\((-b_\sigma,\infty)\), where \(\mathcal F_\sigma\) is given below.
Then
\[
 \frac{L^2d_L}{A}-y_\sigma\longrightarrow0,\qquad
 \frac{L^2\Delta_L}{A}-(y_\sigma+b_\sigma)\longrightarrow0,\qquad
 \frac{L^2Z_L}{A^2}-
     \frac1{\displaystyle\sum_{v\in(\mathbb Z+\sigma)^2}
                 (y_\sigma+2\pi^2|v|^2)^{-2}}\longrightarrow0.
\]
All statements allow a mixture of the two odd congruence classes,
with their stated shifts.

Thus if \((Lg)\log L\to c\in(0,\infty)\), the threshold is
\(c_*=2\pi^2\). For \(c<c_*\) the gap is
\(M_\sigma/[L^2(1-c/c_*)]\,(1+o(1))\) and the residue is
\(M_\sigma/[L^2(1-c/c_*)^2]\,(1+o(1))\).
In the half-shift weak branch \(d_L\sim-\pi^2 A/L^2\);
a genuine exterior pole can lie below the continuous edge.
For \(c>c_*\) one must retain the actual \(A\) in the exponential.
At \(c=c_*\) the leading product alone is insufficient:
the centered variable \(\xi_L\), not just \(c\), selects the regime.
This is a decision about this one pole, not a momentum-averaged
plateau or a new bound on the full time-averaged observable.

\subsection{Native grid and exact contact equation}
Writing \(m=(L-1)/2\), the unshifted relative dispersion in each
coordinate is \(-A\cos(2\pi n/L-\pi m/L)\). Centering at its upper
edge gives \(\theta=2\pi n/L-\pi(m+L)/L\), equivalent to
\(\theta=2\pi(n+\sigma)/L\) with
\(\sigma=(m+L)/2\bmod1\). Thus the grids above follow from periodic
particle momenta without an imposed twist. Each coordinate has one
or two maximizers, and the total free edge mass seen by contact is
\(M_\sigma/L^2\). Write \(q(\theta)=2-\cos\theta_1-\cos\theta_2\),
\(q_{\min}=2(1-\cos(2\pi\sigma/L))\), and \(s_L=Aq_{\min}\).
The free top is \(2A-s_L\), and \(d_L=\Delta_L-s_L\).
If \(\mathbb E_L\) denotes the uniform physical grid mean, the
rank-one equations are
\[
 \mathbb E_L(d_L+Aq)^{-1}=1,\qquad
 Z_L=\big[\mathbb E_L(d_L+Aq)^{-2}\big]^{-1}.
 \tag{17.1}
\]
For any \(d>-s_L\), the first mean decreases from infinity to zero;
the pole and residue follow from the scalar resolvent \(G/(1-G)\).

\subsection{Mesh-limited branch}
On the actual shifted grid, omitting all maximizers,
\[
 L^{-2}\sum_{q>q_{\min}}(q-q_{\min})^{-1}
   =\frac{\log L}{\pi}+O(1),\qquad
 L^{-2}\sum_{q>q_{\min}}(q-q_{\min})^{-2}=O(L^2).
 \tag{17.2}
\]
Indeed, in a fixed small disk \(|v|\le\epsilon L\) of grid
indices, \(q-q_{\min}=2\pi^2(|v|^2-2\sigma^2)/L^2+
O(|v|^4/L^4)\). Off the maximizers,
\(|v|^2-2\sigma^2\ge(4/5)|v|^2\); outside the disk the gap in
\(q\) is bounded away from zero. Replacing the inverse in the
disk by \(L^2/(2\pi^2|v|^2)\) gives a pointwise error
\(O(1+L^2|v|^{-4})\), with bounded normalized sum. The shifted
sum of \(|v|^{-2}\) in that disk is \(2\pi\log L+O(1)\), by
integrating over unit cells away from the origin with summable
\(O(|v|^{-3})\) error. The inverse-square estimate follows from
\(\sum |v|^{-4}<\infty\) off the edge.

For \(t>0\) above the discrete edge, subtract its atom from the
first mean in (17.1). The remainder \(R_L(t)\) has
\(R_L(0)=(\log L/\pi+O(1))/A\) and
\(0\le R_L(0)-R_L(t)\le C t L^2/A^2\) by (17.2).
At \(t=xM_\sigma A/(L^2\xi_L)\) with fixed \(x>0\), the
entire first mean minus 1 is
\(\xi_L(x^{-1}-1)/A+O(1/A+1/(A\xi_L))\).
Bracketing \(x=1\) proves the gap; the nonedge part of the squared
mean is \(O(L^2/A^2)\), negligible compared with its edge part
\((1+o(1))L^2\xi_L^2/(M_\sigma A^2)\).

\subsection{Continuum-resolved branch}
Let \(\mathbb E\) denote continuous uniform angles. For \(d>0\),
\(\mathbb E(d+Aq)^{-1}=2K(2A/(2A+d))/[\pi(2A+d)]\), with \(K\)
the complete elliptic integral of modulus \(2A/(2A+d)\). For
example, expanding in \(A/(2A+d)\), the even cosine-sum moment
is \(4^{-n}\binom{2n}{n}^2\), which is the elliptic series.
Using \href{https://dlmf.nist.gov/19.12}{DLMF 19.12.1 and 19.12.3}
at the continuous root \(d_\infty\le1\) gives
\(\log(16A/d_\infty)=2\pi A+\pi d_\infty+o(1)\), and hence
\(d_\infty\sim16A e^{-2\pi A}\).
For \(d/A\to0\), rescaling \(\theta=\sqrt{d/A}\,u\) gives
\(\mathbb E(d+Aq)^{-2}\sim(2\pi A d)^{-1}\);
the rescaled dominated integral uses \(q(\theta)\gtrsim|\theta|^2\)
on the principal square and \(q(\theta)\sim|\theta|^2/2\) at zero.
The first continuous mean at \(xd_\infty\), minus its value at
\(d_\infty\), is consequently
\(-\log(x)/(2\pi A)+o(1/A)\) for fixed \(x>0\).

The actual shifted-grid error is small enough for this root
bracket. Put \(h=\pi/L\), \(\rho=\sqrt{d/A}\) and couple uniform
angles \(t\) to their nearest grid centers. The change in \(q\)
is \(O(h|t|+h^2)\). If \(h/\rho\) is sufficiently small, the two
denominators are pointwise comparable with relative difference
\(O(h/\rho+h^2/\rho^2)\). Thus the squared means have this relative
error. For the first mean integrate the reciprocal difference:
\[
 \big|\mathbb E_L(d+Aq)^{-1}-\mathbb E(d+Aq)^{-1}\big|
 \le \frac{C}{A}\int_{[-\pi,\pi]^2}
       \frac{h|t|+h^2}{(\rho^2+|t|^2)^2}\,d^2t
 \le \frac{C}{A}(h/\rho+h^2/\rho^2).
 \tag{17.3}
\]
There is no logarithmic loss in this estimate.
At \(d=xd_\infty\) the ratio \(L\sqrt{d/A}\sim4\sqrt{x}e^{-\pi\xi_L}\)
diverges. The error is \(o(1/A)\), so the actual root is bracketed
at \(d=(1\pm\eta)d_\infty\) for each \(\eta\in(0,1)\).
This gives \(d_L\sim d_\infty\), transfers the squared mean
at that root, and makes \(s_L=O(A/L^2)=o(d_L)\).

\subsection{Critical window: a renormalized cell sum}
For \(v\in(\mathbb Z+\sigma)^2\) let \(Q_v=v+[-1/2,1/2]^2\).
A convergent prescription, also valid for \(y<0\) when
\(\sigma=1/2\) and \(y>-b_\sigma\), is
\begin{equation}
\begin{split}
 \mathcal F_\sigma(y)={}&\frac{\log 16}{2\pi}
 +\sum_v\left[\frac{1}{1+2\pi^2|v|^2}
    -\int_{Q_v}\frac{d^2x}{1+2\pi^2|x|^2}\right]\\
 &+\sum_v\left[\frac{1}{y+2\pi^2|v|^2}
                  -\frac{1}{1+2\pi^2|v|^2}\right].
\end{split}
\tag{17.4}
\end{equation}
The positive anchor at 1 avoids a continuum integral across a
singularity for negative \(y\). To derive it set
\(a_L(x)=L^2 q(2\pi x/L)\), periodic with period \(L\).
At \(d=Ay/L^2\), (17.1) reads
\(\sum_{v\bmod L}(y+a_L(v))^{-1}=A\).
At \(y=1\), subtract the integral of \((1+a_L(x))^{-1}\)
over the tiled torus in \(x\) units. That integral equals
\(A\mathbb E(A/L^2+Aq)^{-1}
=(\log L)/\pi+(\log 16)/(2\pi)+o(1)\) by the same elliptic
identity. For each cell the resulting discrepancy converges to
the corresponding first-sum term in (17.4). It is bounded by
\(C(1+|v|)^{-3}\) for principal coordinate representatives:
the distance to the periodic origin varies by at most one in
each cell, \(a_L(x)\gtrsim\operatorname{dist}(x,L\mathbb Z^2)^2\),
and \(|\nabla a_L(x)|\le C\operatorname{dist}(x,L\mathbb Z^2)\).
These bounds cover cells crossing a seam. The discrepancy sum
therefore converges. Away from the anchor use the exact
difference of two reciprocals in the second sum. For \(y\) in
any compact subset of \((-b_\sigma,\infty)\), this difference
and the squared inverse term have \(C(1+|v|)^{-4}\) bounds
for all large \(L\), including a finite bound at the edge from
\(L^2 q_{\min}\to b_\sigma\). Both sums converge locally
uniformly. In particular the centered finite resolvent converges
to (17.4), and
\(\mathcal F_\sigma'(y)=-\sum_v(y+2\pi^2|v|^2)^{-2}<0\).

At \(y\downarrow-b_\sigma\) the \(M_\sigma\) edge terms diverge
to \(+\infty\), with a bounded nonedge remainder.
At large positive \(y\), evaluate (17.3) at \(d=Ay/L^2\)
and take \(L\to\infty\) first. This yields
\(\mathcal F_\sigma(y)=(\log(16/y))/(2\pi)+O(y^{-1/2})\),
which tends to \(-\infty\). The centered finite equation
can now be bracketed around its unique limiting root for
\(\xi_L\to\xi\). The signed gap, discrete gap, and residue follow
from the locally uniform limits and \(L^2 q_{\min}\to b_\sigma\);
exactly, \(Z_L=A^2/[L^2\sum_{v\bmod L}(y+a_L(v))^{-2}]\) at
the finite root. In particular the half-shift root may cross
zero at \(\xi=\mathcal F_{1/2}(0)\), whereas the integral-grid
root is always positive. No estimate here changes the full
plateau condition.

\section{Independent boundary phases suppress the diagonal background on a fixed momentum patch}
\label{sec:phase-average-bulk}
The untwisted estimates above leave an arithmetic near-collision
obstruction at the natural scale \(Lg\to\infty\). We change the
boundary resource, not the interaction. Give the two distinguishable
particles independent, uniform twists in each spatial direction on
the same physical square torus. Each choice is fixed for the whole
evolution. Form the infinite-time diagonal ensemble for that physical
Hamiltonian first and average over the twists afterwards. This is
not a temporal noise model or a statement about periodic boundary
conditions. For background on twist averaging for finite-size effects,
see Lin, Zong and Ceperley \cite{twistlin};
the observable here is a rank-one contact diagonal ensemble, not
a ground-state energy.

Fix \(0<\kappa<\pi/2\) and a measurable total-momentum patch
\(\mathcal P\subset\{K:\kappa\le |K_j|\le\pi-\kappa,\ j=1,2\}\).
Use principal representatives on the momentum torus. Let
\(D_{\mathcal P}\) be the contribution to the actual diagonal ensemble
from this patch, using the full-fiber averaging factor \(L^{-2}\).
Then
\[
 \mathbb E_{\rm tw}D_{\mathcal P}(g,L)=o(g^2)
       \qquad(g\downarrow0,\ Lg\to\infty).
\]
More explicitly, if \(g\le[\log(2L)]^{-3}\) and \(L\) is large,
\[
 \mathbb E_{\rm tw}D_{\mathcal P}(g,L)
       \le C_\kappa(g/L+L^{-2}).
\]
This covers every energy in the selected patch, including each
fiber's critical energies; it excludes momentum collars where the
hopping or its variation degenerates. In particular it implies
\(D_{\mathcal P}/g^2\to0\) in twist probability on the natural
scale, not uniformly over twists. It makes no assertion about the
full diagonal ensemble or the untwisted obstruction.

\subsection{The actual Haar law for two grid points in the same fiber}
Use a uniform-gauge implementation of the two boundary phases,
so common lattice translations still decompose the physical contact
input with weight \(L^{-2}\) per momentum fiber. The on-site
interaction in each fiber is the same rank-one projector at
relative position zero. In one coordinate write the twists as
\(\alpha,\beta\in[0,2\pi)\). For COM grid label \(m\), first
relative label \(n\), and second relative label \(n+d\), the
single-particle momenta on the first point are
\[
 x=(2\pi n+\alpha)/L,\qquad
 y=(2\pi((m-n)\bmod L)+\beta)/L
 \pmod{2\pi}.
\]
At the second point they are \(x+2\pi d/L,\ y-2\pi d/L\).
In the normalized sum \(m,n,d\) are independently uniform on
the residue group. Thus \(n\) and \(m-n\bmod L\) are independent
uniform residues, and integrating \(\alpha,\beta\) makes \(x,y\)
independent Haar angles, still independent of \(d\).
It follows that \(K=x+y\bmod2\pi\) and \(x\) are independently
Haar. Given \(K\), \(p=x-K/2\bmod2\pi\) is a uniform angle.
This calculation uses the same twists for the two compared
grid points; it does not resample twists inside a spectral pair.
It applies independently in both directions.

The first relative energy in a coordinate is
\(-4\cos(K/2)\cos p\); the second uses \(p+2\pi d/L\).
Their difference is a signed sine of a Haar angle with amplitude
\(2a(K)s_d\), where \(a(K)=4\cos(K/2)\) and
\(s_d=|\sin(\pi d/L)|\).
For the two-dimensional energy difference and
\(W_h(v)=h^2/(h^2+v^2)\), write \(Q_h(\mathcal P)\) for
the actual free weighted pair count with the COM indicator.
We claim
\[
             \mathbb E_{\rm tw} Q_h(\mathcal P)
                      \le C_\kappa(h+L^{-2}).
\]
If both offsets vanish, their entire mass before restricting
\(K\) is \(L^{-2}\). Otherwise pick a coordinate of larger
\(s_d>0\); absorb the patch indicator by using a product of
the two containing coordinate sets. In the selected coordinate
the pushforward of the restricted \(K\)-measure by \(a(K)\)
has bounded density on \([a_-,a_+]\subset(0,4)\), since
\(|a'|\) is bounded below on both branches. Integrating its
arcsine density gives a density bounded by \(C_\kappa/s_d\).
Indeed for \(u=|v|/(2s_d)\) the remaining integral is bounded
by a constant times
\(\int_{a_-}^{a_+}{\bf1}_{a>u}(a^2-u^2)^{-1/2}\,da\):
it is uniformly bounded by elementary comparison when
\(u<a_-/2\), and by an integrable square-root edge otherwise.
Fixing the other coordinate's transfer therefore bounds the
\(W_h\) average by \(C_\kappa h/s_d\).
Finally \(s_d\ge 2\min(d,L-d)/L\); the number of offset pairs
with maximum circular offset equal to \(j>0\) is \(O(j)\).
The normalized sum \(L^{-2}\sum_{(d_1,d_2)\ne(0,0)}
1/\max(s_{d_1},s_{d_2})\) is uniformly bounded.
This proves the free count, without a critical-energy exclusion.

\subsection{Transferring the count to the interacting ensemble}
For fixed twists and fiber, write the clean contact return as
\(U_0(t)=v_a(t)v_b(t)\), with the exact shifted-grid factors
\(v_a(t)=L^{-1}\sum_n e^{iat\cos(2\pi(n+\sigma)/L)}\).
The shifts are now arbitrary. Uniformly in them and in
\(a>0\),
\[
 \int_0^T|v_a(t)|^2\,dt
       \le C\big[T/L+a^{-1}\log^2(2L)\big].
\]
To see this, expand the exact grid pairs. For each nonzero index
difference \(d\), the cosine gap is \(2s_d\) times the absolute
sine of an angle on a uniformly shifted \(L\)-grid. Set aside
the grid points closest to the zeros of this sine (a bounded
number per \(d\)), and also the zero index difference: their
time integral contributes \(O(T/L)\) after normalization.
For the remaining terms, the time integral is bounded by
\(C/(a s_d|\sin\theta|)\). Each reciprocal sine sum in \(n\)
is at most \(CL\log(2L)\), uniformly in the shift after
those omissions. The reciprocal \(s_d\) sum is also at most
\(CL\log(2L)\). This handles arbitrary near-reflection
coincidences without grouping only exact equalities.

On \(\mathcal P\) both hoppings are bounded away from zero.
Cauchy--Schwarz gives
\(\|U_0\|_{L^1(0,T)}\le C_\kappa[T/L+\log^2(2L)]\).
For \(g\le[\log(2L)]^{-3}\), choose \(T=c_\kappa L/g\)
with \(c_\kappa\) small. Then \(g\|U_0\|_1\le1/2\)
eventually, uniformly over the physical phases. The exact
scalar Duhamel equation \(U_g=U_0-ig\,U_0*U_g\) and
Young's inequality give \(\|U_g\|_2\le2\|U_0\|_2\) on
\([0,T]\). The positive triangular time kernel bounds the
actual diagonal ensemble pointwise by
\(2T^{-1}\|U_g\|_2^2\) in that fiber. Bound the unweighted
free integral by the triangular kernel of duration \(2T\),
whose weight is at least \(1/2\) on \([0,T]\).
The resulting squared sinc kernel is bounded by a fixed
multiple of \(W_{1/T}\). Averaging over twists and the
selected fibers, the free count gives the stated
\(O_\kappa(g/L+L^{-2})\) estimate. This is an upper
bound on all actual grouped spectral weights in the patch,
not a transfer from isolated free labels to interacting roots.

For \(g>[\log(2L)]^{-3}\), use instead the short locality
window \(T_0\asymp L\). At each fixed fiber the finite contact
moments agree with the infinite relative-lattice moments
up to the no-winding degree of Section 10, independent of
the phases. The same factorial remainder controls the
truncated amplitude over the short window.
The infinite continuum part has squared time integral
bounded on the patch by the existing \(C/\sqrt{ab}\) estimate.
Its exterior pole has exponentially small squared weight as
\(g\downarrow0\), uniformly when \(a,b\) are bounded away
from zero. For the latter, the two-dimensional edge resolvent
is bounded above by \(C_\kappa\log(C_\kappa/e)\) at gap
\(0<e<1\), by the quadratic cosine bounds on the torus;
at its root this implies \(e\le C_\kappa e^{-c_\kappa/g}\).
The squared resolvent integral is bounded below by \(c_\kappa/e\)
by integrating over angles of order \(\sqrt e\), giving
the claimed weight bound. The triangular estimate and
Minkowski, or the squared sum bound, now give
\(O_\kappa(L^{-1}+\exp[-c_\kappa/g])=o(g^2)\) on the slow
branch. On the fast branch division by \(g^2\) gives
\(O((Lg)^{-1}+(Lg)^{-2})\). This proves the stated patch
decision on every natural-scale path.

\section{The binding corner on the physical untwisted square}
\label{sec:untwisted-corner}
The preceding result changes the boundary resource to simplify one
part of the momentum sum. We return to the original periodic square,
with its actual two native relative grids and no imposed twist.
A different obstruction occurs in the thin anisotropic region:
using \(C/\sqrt{ab}\) for the continuum squared time norm
introduces a spurious logarithm in a thin-product momentum sum.
The following refinement controls that region at the natural scale
without changing the Hamiltonian.

Let \(D_K\) be the true fiber contact diagonal weight and \(Z_{g,L,K}\)
its upper exterior contact mass. Let \(0<r\le1\) be any moving
product cutoff and write \(\mathcal C(r)=\{K:a(K)b(K)\le r\}\),
including collapsed axes. On every path \(g\downarrow0,\ Lg\to\infty\),
\[
 \Big\langle {\bf1}_{\mathcal C(r)}
         \big(D_K-Z_{g,L,K}^2\big)\Big\rangle_L
   \le o(g^2)+C\left(\frac{\sqrt r}{L}
                    +g\sqrt{\frac{\sqrt r}{L}}\right),
\]
where the \(o(g^2)\) is independent of the cutoff.
In particular, choose \(r=g^2 R_L\) with
\(R_L\to\infty,\ \sqrt{R_L}/(Lg)\to0,\ r\le1\).
Then
\[
 \frac{\langle{\bf1}_{\mathcal C(r)}D_K\rangle_L}{g^2}
                     \longrightarrow C_2 .
\]
Thus on the unmodified physical torus, a growing product corner
captures the entire exterior coefficient, with negligible
nonexterior diagonal background in that same region. This does
not estimate the nonexterior weight on its complement.

\subsection{A uniform anisotropic continuum bound}
For \(a\ge b>0\), we claim
\[
 \int_0^\infty |A_g(t,K)|^2\,dt
       \le \frac{C}{a}\big(1+\log(a/b)\big)
 \quad\text{uniformly for }g>0.
\]
On the free side, Plancherel and the exact factorization into
\(J_0(at)J_0(bt)\) give the bound by integrating
\(C/[(1+at)(1+bt)]\). The bound
\(|J_0(v)|\le C(1+|v|)^{-1/2}\) is the one used in
Section 10 (see also \href{https://dlmf.nist.gov/10.17}{DLMF
Section 10.17}); splitting at \(1/a\) and \(1/b\)
gives the displayed logarithm within each fiber. For
\(a=b\) the middle interval is empty.

For the actual repulsive resolvent, Section 3 completes
the denominator square in \(g\). It gives
\(\rho_g\le\rho_0\) outside the upper strip of width \(2b\),
and, with \(s=a+b-E\) in that strip,
\[
 0\le\rho_g(E)\le\rho_0(E)
             +\frac{C}{\sqrt{ab}}(1+\log(2b/s))^2 .
\]
The squared integral of the extra term is at most \(C/a\):
the \(2b\) width cancels the smaller hopping in the squared
prefactor and the fourth logarithmic moment is finite.
Thus even the potentially enhanced upper-edge density has
the asserted uniform anisotropic time bound by positive-time
Plancherel. This argument does not impose a positive uniform
lower bound on the real-energy denominator or take a
small-coupling limit at fixed aspect ratio.

\subsection{Discrete thin-product summation without the logarithmic loss}
Use the physical half-branch distance variables
\(u=\pi-|K_1|,\ v=\pi-|K_2|\), so the corresponding hoppings
are \(4\sin(u/2),4\sin(v/2)\), each comparable to its distance
variable on \([0,\pi]\). They are monotone in these
variables. After sorting, \(u\ge v\), \(a\asymp u\),
\(b\asymp v\), and the product cutoff implies \(uv\le C_0r\).
Positive mesh points in either branch lie at positive integer
or positive half-integer multiples of the common step
\(\ell=2\pi/L\), with bounded multiplicities. The comparison
of the preceding bound to the mesh reduces to
\[
 \ell^2\sum_{\substack{u\ge v>0\\ uv\le C_0r}}
       \frac{1+\log(u/v)}{u}.
\]
For a fixed \(u\) let \(m=\min(u,C_0r/u)\). The summand
as a function of \(v\) is decreasing. Compare each positive
mesh point \(v\le m\) to the preceding interval of length
\(\ell/2\), which lies in \([0,m]\) and is disjoint from its
neighbors; this works for either parity after dropping zero
indices. The inner sum with weight \(\ell\) is at most
\(2(m/u)(2+\log(u/m))\).
As a function of \(u>0\) this is bounded by a constant up
to \(\sqrt{C_0r}\), and beyond that point it is a
constant times
\(r u^{-2}(2+\log(u^2/(C_0r)))\); the resulting envelope is
decreasing and its integral is \(O(\sqrt r)\).
Apply the same preceding-interval comparison on the outer
mesh. Thus the actual normalized momentum average of the
squared continuum norm on \(0<ab\le r\) is \(O(\sqrt r)\),
uniformly even when \(r\) moves with \(L\). There is no
replacement of a discrete weight by an atomless distribution.

\subsection{Short locality, exact pole subtraction, and a growing corner}
Compare the finite and infinite contact returns for the same
sampled fiber up to \(T_0=cL\) with \(c>0\) sufficiently
small. The no-winding factorial estimate of Sections 10 and 13
bounds the difference by \(Ce^{-c'L}\) uniformly on this time
interval in either native relative grid. The normalized
triangular time norm of the infinite continuum contribution
over the positive-hopping corner therefore has square
\(Q\le C\sqrt r/L\). Let \(S\) be the corresponding squared
infinite pole norm; it is the restricted average of the
squared infinite pole weights, \(S=O(g^2)\) by (A23).
Minkowski and the positive triangular frequency kernel imply
that the finite diagonal weight on this region is at most
\((\sqrt S+\sqrt Q+Ce^{-c'L})^2\). Subtract the
\emph{actual finite exterior} squared masses using the
absolute pole transfer (A23), which is uniform over subsets
and costs \(o(g^2)\). The exact axes add \(O(L^{-2})=o(g^2)\)
in nonexterior weight by their one-coordinate contact-projector
bound. This proves the first inequality since the
locality error is also \(o(g^2)\).

For \(r=g^2R_L\) as above, the ratio \(Q/g^2\) is at most
\(C\sqrt{R_L}/(Lg)\to0\). Moreover every fixed compact square
in the scaled hopping coordinates \((a/g,b/g)\) eventually
lies in \(\mathcal C(r)\). Tightness and compact convergence
of the actual squared exterior residues in (A23) show that
their restricted average divided by \(g^2\) tends to \(C_2\).
Combining the two terms proves the growing-corner limit.
In particular the corner and its exact collapsed fibers
cannot cause a surplus over the thermodynamic weight along
any natural-scale path in this regime. This momentum
localization of the binding contribution leaves the possible
nonexterior background away from the corner open.

\section{The full square-torus plateau with independent boundary phases}
\label{sec:full-twisted-plateau}
We now remove the momentum cutoff from the independently
twisted experiment of Section 18. The phases of both species
in both coordinates are independent uniform variables, fixed
during each run. Time averaging is taken for each Hamiltonian
before averaging the phases.

\textbf{Theorem.}
For \(g\downarrow0,\ Lg\to\infty\) in the independently
twisted experiment,
\[
 \frac{\mathbb E_{\rm tw}P_{\rm diag}(g,L)}{g^2}\longrightarrow C_2,
 \qquad
 \frac{P_{\rm diag}(g,L)}{g^2}\longrightarrow C_2
       \quad\text{in twist probability}.
\]
In addition, the full-zone Lorentzian free pair count
\(Q_h=Q_h(\mathbb T^2)\) of Section 18 satisfies
\[
 \mathbb E_{\rm tw} Q_h=L^{-2}+I_2 h+o(h),
 \qquad h=g/L,\qquad
 I_2=\pi\int_{\mathbb T^2}\|\rho_0(\cdot,K)\|_2^2\,d\mu(K).
\]
This solves the full diagonal plateau for this boundary ensemble,
not for a common twist of the two particles or the original
untwisted torus. It is not a uniform time-to-plateau assertion.

\subsection{Whole-zone averaged free collisions}
The physical offset law in Section 18 remains valid globally.
For a single coordinate and nonzero offset, the energy
difference has density \(F_s(v)=s^{-1}F(v/s)\) with
\(s=|\sin(\pi d/L)|\). Here \(F\) is the density of
\(2a(K)\sin p\) for independent Haar \(K,p\). The hopping
\(a(K)=4\cos(K/2)\) has a bounded density at zero and a
square-root singularity at four. Consequently \(F\) is
supported on \([-8,8]\) and satisfies
\[
 F(v)\le C(1+\log_+(1/|v|)).
\]
Indeed, on \(a\le2\) integrate
\(\mathbf 1_{2a>|v|}(4a^2-v^2)^{-1/2}\) against a bounded
density. This gives at most a logarithm at zero. On \(a\ge2\)
there is a bounded integral when \(|v|\le2\); otherwise,
after bounding the nonsingular product factor, the two
square-root singularities leave an integral of
\((4-a)^{-1/2}(a-|v|/2)^{-1/2}\) on a subinterval of
\((|v|/2,4)\), at most \(\pi\).
In particular \(F\in L^2\).

For two nonzero offsets with sine sizes \(s,t\),
the density \(F_s*F_t\) is continuous and bounded by
\(C(st)^{-1/2}\), by Cauchy--Schwarz. Away from zero
sizes it is jointly continuous in \(s,t,v\), by the strong
continuity of translations and dilations on \(L^2\).
The kernel \(W_h/(\pi h)\) is a probability approximate
identity, so the normalized integrals converge uniformly
to the density at zero on compact sets of offset sizes
bounded away from zero. Discarding offsets of sine size
at most \(\zeta\) costs at most \(C\sqrt\zeta\) in the
normalized two-offset average, uniformly in \(L,h\),
by the discrete inverse-square-root sum in each coordinate.
The same domination holds for the continuum offsets.
Hence Riemann summation and then \(\zeta\downarrow0\)
give the desired two-nonzero-offset coefficient.
With one zero offset the integral is bounded by
\[
 C\frac h s\left(1+\log_+(s/h)\right).
\]
This follows by rescaling the density and integrating the
log bound against \((1+v^2)^{-1}\), including the integrable
log at zero. Summation over the two offset axes with their
full \(L^{-2}\) weights gives
\(O(h\log^2(2L)/L)\) for the present \(h\), since eventually
\(L^{-2}\le h\le L^{-1}\). The double-zero offset contributes
exactly \(L^{-2}\). The same estimates give
\(\mathbb E Q_{C h}\le C'(h+L^{-2})\) for any fixed \(C>0\).

To identify the coefficient, let the offsets instead be
continuous Haar variables. Conditional on \(K\), the two
relative angles in each direction are now independent uniform
angles, so the difference density at zero is
\(\int \|\rho_0(\cdot,K)\|_2^2d\mu(K)\).
This pointwise identification follows because both mixture
representations have continuous densities: for the first
use the integrable \((st)^{-1/2}\) bound, and for the
second use the integrable conditional \(L^2\)-square bound
of Sections 3 and 19. Thus no unconditioned independence
between the two full energies has been assumed.

\subsection{Near-edge accuracy of the physical shifted grid}
Write \(a\ge b>0\), \(W=a+b\), and \(G_\infty\) for the
free infinite relative resolvent at these same hoppings.
Let \(G_L\) be the free contact resolvent on the true shifted
grid. If energy is written as \(W-u\), the free set below
edge distance \(u\) is described by
\(a(1-\cos p)+b(1-\cos q)\le u\).
For \(0\le u\le b\), its two angle projections have lengths
\(O(\sqrt{u/a})\), \(O(\sqrt{u/b})\). At fixed first angle,
count the allowed second-angle interval with \(O(1/L)\)
probability error, only on the first-angle projection, whose
grid fraction is \(O(\sqrt{u/a}+L^{-1})\).
The continuous conditional interval length is an even
monotone-half-circle function of the first angle, with
variation \(O(\sqrt{u/b})\). Integrating it on the first
grid incurs \(O(\sqrt{u/b}/L)\), uniformly in its shift.
Thus the empirical and continuum cumulative probabilities
of edge distance differ by
\[
      C L^{-1}\sqrt{u/b}+C L^{-2}.
\]
For \(u>b\) the same bound follows from the global
\(O(L^{-1})\) CDF estimate of Section 14; that
conditioning proof holds on arbitrary shifts.
Both estimates include possible atoms at their thresholds.

At \(z=W-s+iH\) with \(s\ge0\), integration by parts in
the CDF difference and \(\sqrt u\le\sqrt s+\sqrt{|u-s|}\)
give
\[
 |G_L(z)-G_\infty(z)|\le
 C\left[\frac{\sqrt{s/b}}{LH}
              +\frac{1}{L\sqrt{bH}}+\frac{1}{L^2H}\right].
 \tag{TG1}
\]
Indeed the CDF derivative test has modulus
\(1/((u-s)^2+H^2)\), and the global error has zero mass,
so no endpoint term is lost even if there is a discrete
edge atom. The unlocalized comparison also gives
\(|G_L-G_\infty|\le C/(LH)\) for every real part of \(z\).

\subsection{The bad real-resolvent region is exponentially narrow}
On positive real energies within the band, the
boundary real part is nonpositive or zero outside the
upper \(2b\) strip, and the bound of Section 3 applies in
that strip. For energies above \(W\) the same logarithmic
envelope holds: use the one-dimensional integrated resolvent,
with distance \(u\) above \(W\); splitting the second
arcsine integral at \(b\) bounds it by
\(C[1+\log_+(b/u)]/\sqrt{ab}\).
Below the band the real part is negative. Thus a global
upper envelope for the boundary real part is
\[
      C[1+\log_+(b/|E-W|)]/\sqrt{ab}.
\]
Poisson smoothing gives for \(E=W-s\) in the band
and \(H\le b\) an upper bound
\[
   \Re G_\infty(E+iH)\le
        \frac C{\sqrt{ab}}\left[1+\log_+\frac b{s+H}\right].
 \tag{TG2}
\]
The Poisson representation can first be applied to the
real part of the one-dimensional \(h_a\) and then integrated
against the second arcsine law; the square-root boundary
singularities are locally integrable. To check the logarithm
under smoothing, for \(s\le2b\) use
\(P_H*\log|\cdot|=\log|\cdot+iH|\) and bound the added tail
\(\log_+(|u|/b)\) after rescaling by \(b\) by a constant.
For \(s>2b\), the truncated logarithm is supported at
distance at least \(s/2\) from \(E\) and its Poisson integral
is bounded by \(CHb/s^2\). This proves (TG2).

Put \(H=M g/L\) with fixed sufficiently large \(M\).
Set \(R_L=\min(Lg,g^{-1})\), \(r=g^2R_L\), and work
outside \(ab\le r\), so \(X=\sqrt{ab}/g\to\infty\)
uniformly and \(H/b\le C M/(R_L Lg)\to0\).
By the global finite-to-infinite comparison the finite
denominator is bounded below by a fixed constant
where \(g\Re G_\infty\le1/4\). On the remaining region
of in-band energies, (TG2) forces
\[
               0\le s,\qquad s+H\le Cb e^{-cX}.
\]
In that region the free infinite negative imaginary part is
at least \(c/\sqrt{ab}\): integrate the positive
Poisson kernel over \([s,s+H]\) in the edge coordinate,
using the real-density lower bound in the upper strip.
The localized error (TG1), multiplied by \(\sqrt{ab}\),
is at most
\[
 C\left[X e^{-cX/2}/M+\sqrt{a/(M Lg)}
                         +\sqrt{ab}/(M Lg)\right]=o(1).
\]
Thus the finite \(B_L=-\Im G_L\) also exceeds
\(c'/\sqrt{ab}\). For the interacting resolvent
\(G_{g,L}=G_L/(1-gG_L)\), its negative imaginary part
\(B_{g,L}\) is at most \(1/(g^2B_L)\) on this bad region,
and at most \(CB_L\) on the good region.
The argument avoids any claim of a real-axis
denominator bound at a bound-state energy.

\subsection{Transfer to the full averaged diagonal ensemble}
For every nonexterior atom \(\lambda\) inside \([-W,W]\),
the intersection of that band with \([\lambda-H,\lambda+H]\)
has length at least \(H\) in the outer product region
\(ab>r\). On this intersection the atom contributes
at least \(w_\lambda/(2H)\) to \(B_{g,L}\).
Squaring the positive sum under the integral therefore gives
\[
  D_{{\rm rest},K}\le
         4H\int_{-W}^{W}B_{g,L}(E+iH)^2\,dE .
\]
The good-region contribution to the right side, averaged
over twists and fibers, is bounded by \(C\mathbb E Q_{2H}\),
by convolution of the two Cauchy kernels defining
\(B_L^2\). In the bad region the energy length is
\(Cb e^{-cX}\), so its contribution is at most
\[
  C H\left\langle a b^2 g^{-4}
                 e^{-c\sqrt{ab}/g}\right\rangle_{\rm tw,K}
       \le C H g .
\]
For the last estimate use the actual Haar COM distribution,
sort \(a\ge b\), and split at \(b=2\). For \(b\le2\) its
hopping density is bounded. Substitute \(y=ab/g^2\):
the integral in \(a,b\) is bounded by a constant times
\[
 g^2\int_0^\infty y^2e^{-c\sqrt y}
        \left[\int_{g\sqrt y}^{4}
         \frac{da}{a^2\sqrt{1-(a/4)^2}}\right]dy
       \le Cg .
\]
An inner integral with lower limit above four is zero; the
bound \(C/(g\sqrt y)\) follows by splitting at \(a=2\).
For \(b>2\) also \(a\ge2\), so exponential decay dominates
every inverse power of \(g\) and both endpoint densities
are integrable. Together the outer nonexterior bound is
\(O(g/L+L^{-2})=o(g^2)\).

Finally the binding-corner comparison of Section 19 transfers
to the phase ensemble. To detail the two ingredients: the
short no-winding contact comparison is uniform in the
relative shift, and the torus-averaged continuum bound over
\(0<ab\le r\) is \(O(\sqrt r)\) by the same decreasing
integral in the distance coordinates (now continuous Haar
COM after averaging). The exact exterior transfer in
Section 13 is uniform in arbitrary relative shifts and
the translated COM grids: on compact scaled hoppings
the positive pole gap gives uniform Riemann estimates
as the cell diameter tends to zero; the tail coupling
uses only that a nearest grid point is within \(\pi/L\)
of the upper edge. In each folded COM branch the first
grid point lies within one step of zero, and the same
decreasing tail sums including an initial zero term
bound all translates. This gives the absolute
pole-squared transfer \(o(g^2)\) and full pole coefficient
\(C_2\) uniformly over twists. Exact collapsed axes are
null in the phase ensemble. Consequently the short
positive triangular window on the binding corner gives
\(Q/g^2\le C\sqrt{R_L}/(Lg)\to0\) as in Section 19,
and its true nonexterior contribution is \(o(g^2)\)
in expectation. The two moving regions exhaust the
phase ensemble. Positivity of the nonexterior part
and Markov's inequality, together with the uniform
pole coefficient, yield convergence in twist probability.

\subsection{A reduction for the original periodic problem}
The interacting comparison gives a useful conditional statement
without averaging twists. Write \(Q_\eta^{\rm per}\) for the full
physical free pair count on the native untwisted torus. On every
natural-scale path the same argument gives
\[
 P_{\rm diag}^{\rm per}(g,L)-P_{\rm pole}^{\rm per}(g,L)
       \le C Q_{2M g/L}^{\rm per}+o(g^2).
\]
Indeed the near-edge CDF and complex comparison estimates are
deterministic and uniform in the relative grids. For the bad-band
integral on the actual periodic COM grid, put \(y=ab/g^2\)
and use \(y^2 e^{-c\sqrt y}\le C(1+y)^{-2}\), so the integrand
before the factor \(H\) is at most
\(C a^{-1}(1+ab/g^2)^{-2}\) on \(a\ge b,\ ab>r\).
The positive hopping mesh has bounded multiplicity and
\(b_j\asymp j/L\). Summing this decreasing envelope in \(b\),
allowing an initial zero term for the purpose of this bound, gives
\(C a^{-1}(g^2/a+L^{-1})\).
The remaining mesh has \(a\ge g\sqrt{R_L}\), and summing the
inverse square and inverse first power envelopes gives at most
\(C(g+\log(2L)/L)\). Its product with \(H\) is \(o(g^2)\).
The moving-corner contribution on the original torus is already
\(o(g^2)\) by Section 19. The good-region bound is the free
Cauchy-convolution count on the same physical grid, yielding the
conditional inequality. This identifies a global free-count
sufficient criterion, not a proof that the untwisted count satisfies
it or that it is necessary.
\section{A single shared physical flux in each direction}\label{sec:common-flux}
It is not necessary to phase the two particle species independently.
Draw \(\phi=(\phi_1,\phi_2)\) uniformly on the two-torus, apply
\(\phi_j\) to \emph{both} particles along coordinate \(j\), and hold
the two angles fixed throughout the time average. Write \(D_L(\phi)\)
for the resulting actual infinite-time diagonal ensemble of the
same-site probability. In the same square-torus contact model, along
every path \(g\downarrow0\), \(Lg\to\infty\),
\[
   \mathbb E_\phi D_L(\phi)=C_2g^2(1+o(1)),
   \qquad D_L(\phi)/g^2\longrightarrow C_2
         \quad\text{in shared-flux probability}.
\]
Both odd and even boxes are included. This does not resolve the
untwisted case or certify a single fixed choice of flux.

\paragraph{The exact conditional grid.}
In one coordinate write \(m,n,d\) for independent uniform residue
labels modulo \(L\), representing a total-momentum fiber, an initial
relative label and a relative-label offset. Put
\(r=\phi_j/\pi\), uniform on \([0,2)\), and \(v=(m+r)\bmod L\).
Then \(K=2\pi v/L\) is Haar. Given \(v=j+s\) with \(0<s<1\),
the two unwrapped labels \(m-\nu L=j,j-1\) are equiprobable,
where \(m+r=v+\nu L\). The true shifted relative angle is
\(p=2\pi n/L-\pi(m-\nu L)/L\). At each such \(K\) the two
grids interlace, so \(p\) is uniform on the \(2L\)-point grid,
independent of \(K,d\). This holds also for odd \(L\), since winding
is subtracted before the two choices are made. Adding \(\pi d/L\)
preserves the interlaced grid. The one-coordinate energy difference
therefore has law \(A X\), where \(X=\cos(K/2)\) is signed arcsine
and independent of \(A=8|\sin(\pi d/L)\sin(\pi J/L)|\), with
\(J\) uniform modulo \(2L\), independent of \(d\).
Absorbing the sign into \(X\) leaves its symmetric law unchanged.
The two coordinates give independent copies \((A,X),(B,Y)\).
On the nonzero amplitude set the sine-grid sums give
\[
  \mathbb P(A=0)\le C/L,\qquad
  \mathbb E[A^{-1/2};\,A>0]\le C,\qquad
  \mathbb E[A^{-1};\,A>0]\le C(1+\log L)^2 .
\]
The two moment bounds follow by comparing each sine to a constant
times the normalized distance to the nearest zero and summing.
No replacement of the native relative grids by continuum phase
space is made.

\paragraph{The full free-pair bound.}
Let \(W_h(x)=h^2/(h^2+x^2)\). Both zero amplitudes cost
\(O(L^{-2})\) and exactly one costs
\(O(hL^{-1}(1+\log L)^2)\): the one-leg arcsine density is bounded
near zero by \(C/A\) and the kernel is \(O((h/A)^2)\) outside
\([-A/2,A/2]\). Nonzero noncomparable \(A,B\), with ratio outside
\([1/2,2]\), cost \(Ch/\max(A,B)\): the same argument applies after
conditioning on the smaller leg and restricting the larger leg
to energies bounded away from its endpoints. This bound is summable
using \(1/\max(A,B)\le (AB)^{-1/2}\).

For comparable amplitudes, at a fixed fraction of their common
scale about zero the convolution of the two arcsine densities is
bounded by a constant times the inverse scale, plus logarithms at
the two opposing-endpoint differences \(\pm(A-B)\).
Indeed, rescale \(A\) to one. Away from either endpoint,
one density is bounded and the other has integral one.
Near opposing endpoints the product integral is bounded by
\(C\int_0^{C'}[u(u+|\Delta|)]^{-1/2}\,du\) where
\(\Delta\) is the distance to that endpoint difference in
rescaled coordinates. Same-side endpoints cannot meet in a small
central interval. Poisson smoothing the logarithm, using
\(P_b*\log|\cdot|=\log|\cdot+ib|\) for \(b=h/A\), and
bounding the truncated tail by a uniform constant gives
\[
 \mathbb E[W_h(AX+BY)\mid A,B]\le
      C(h/A)\,[1+\log_+(A/(h+|A-B|))].
\]
Outside the central interval the kernel costs \(O((h/A)^2)\);
for \(h\ge A\), boundedness by one suffices.

For fixed \(A>0\), on comparability write \(B=8S V\), with
\(S,V\) independent sine-grid magnitudes, where necessarily
\(S\ge A/16\). Conditional on \(S\) in this range, a relative
window \(|B-A|\le x A\), \(0<x\le1\), has probability at most
\(C\sqrt{xA/S}+C/L\), from the sine's quadratic maximum and the
grid discrepancy of its finitely many inverse intervals.
The same bound at \(x=1\), with a fixed enlarged constant, applies
to the whole comparability region. Integrating these bounds in
logarithmic thresholds down to \(h/A\) and summing over \(S>0\),
whose inverse half-moment is bounded, bounds the expectation in
\(B\) of the bracket on comparability by
\(C\sqrt A+C L^{-1}(1+\log_+(A/h))\).
After multiplication by \(h/A\) and averaging in \(A\) this is
\(O(h+h(1+\log L)^3/L)\) for \(h\ge L^{-2}\), because the
amplitudes are uniformly bounded. In particular the true free
count, including all coincidences, satisfies
\[
        \mathbb E_\phi Q_h\le C(h+L^{-2})
        \qquad (L^{-2}\le h\le 1).
\]
The constant also controls fixed multiples of \(h\) in this range.
No independent-flux leading coefficient is asserted for this
count: there are additional exact relative reflection coincidences.

\paragraph{Physical contact transfer.}
Apply the deterministic localized resolvent and diagonal comparison
of the preceding section at \(H=M g/L\), with the same fixed large
\(M\) and product boundary \(ab=g^2\min(Lg,g^{-1})\).
The finite-to-continuum near-edge CDF estimate and the upper-layer
Green function comparison are uniform on arbitrary shifted relative
grids. The good outer-region contribution uses only
\(O(\mathbb E Q_{2H})\); the bad outer-region bound \(O(Hg)\)
uses only the marginal Haar total momentum and the same shifted-grid
bounds. Both are \(o(g^2)\). The corner short-window no-winding
comparison is also uniform in the relative shifts and integrates
its continuum bound against that same Haar total momentum. It is
\(o(g^2)\) on the growing product corner. The uniform exterior
transfer of the preceding section for translated total grids and
arbitrary relative shifts preserves the pole weight \(C_2 g^2\):
the compact scaled region uses the positive-gap Riemann estimate
and the tail uses the nearest shifted grid point to the band edge.
These comparisons use the same actual scalar contact weights and
their grouped diagonal atoms, not a weak-limit substitution for
them. The remaining spectral contribution is nonnegative for each
flux and has mean \(o(g^2)\). Markov's inequality gives convergence
in probability after the time average is taken at each flux.

\section{One randomized spatial direction suffices}
Give both particles one common uniform phase in the \(x\)
direction, fixed during the time average. Leave the \(y\)
direction exactly periodic. In the same square-torus model,
as \(g\downarrow0\) and \(Lg\to\infty\),
\[
   \mathbb E_\phi D_L(\phi)/g^2\longrightarrow C_2,\qquad
   D_L(\phi)/g^2\longrightarrow C_2
                  \quad\text{in one-phase probability}.
\]
The true phase-averaged free count is bounded by
\(C(h+L^{-2})\) for all \(0<h\le1\).
Thus neither species independence nor a second spatial control is
required for this averaged leading result. Nothing is inferred
for a fixed angle or the wholly untwisted lattice.

\paragraph{Comparing the native transverse law without losing the scale.}
By the exact interlacing in the preceding section the \(x\)
difference has law \(A X\), with independent signed arcsine \(X\)
and the discrete two-sine amplitude \(A\). It is independent of
the native \(y\) difference. For the latter's magnitude, fix
the periodic total label \(m\) and offset \(d\). On that native
grid it is
\[
     8|\cos(\pi m/L)\sin(\pi d/L)
                       \sin(p+\pi d/L)|,\qquad
     p=2\pi n/L-\pi m/L .
\]
Either required parity of the last angle is a subset of the
interlaced \(2L\)-point grid. Hence the expectation of any
nonnegative function of this magnitude is bounded by twice its
expectation on the product \(B_L\) of the three independent grid
magnitudes, times the same factor 8 inside the product.
The dominance preserves exact zeros and does not require the
actual \(y\) coordinates to be independent.
Sine-grid shell counting gives
\(\mathbb P(A=0)+\mathbb P(B_L=0)\le C/L\), and bounded
inverse \(q\)-moments on the nonzero sets for each fixed
\(0<q<1\).

Replace the three factors of \(B_L\), one at a time, by their
continuous uniform-angle versions, obtaining \(B_\infty\).
For each replacement a product sublevel, conditional on the other
two factors, is either constant or a sine/cosine magnitude
sublevel. The latter is a finite union of intervals with
grid discrepancy \(O(1/L)\), including equality at endpoints.
Thus the product CDF discrepancy is \(O(1/L)\) uniformly, not
a local density estimate. The density of \(B_\infty\) belongs
to \(L^3\): the product of two unit absolute arcsines has density
\[
 \frac4{\pi^2}\int_z^1
       \frac{du}{\sqrt{1-u^2}\sqrt{u^2-z^2}}
          \le C(1+\log(1/z)),\qquad 0<z<1 .
\]
For \(z\ge1/4\) compare to
\(((1-u)(u-z))^{-1/2}\); below \(1/4\) split at \(2z,1/2\).
The third factor dilates this density by a random \(V\),
and its \(L^3\) norm stays bounded by Minkowski because
\(\mathbb E V^{-2/3}<\infty\).

For \(A>0\), test the CDF discrepancy against the even
function \(K_{A,h}(b)=\mathbb E_X W_h(AX+b)\), with \(W_h\)
from the preceding section. Its variation obeys
\[
     \operatorname{Var}K_{A,h}
             \le C\min(1,\sqrt{h/A}).
\]
For \(h\le A/2\), split the arcsine interval into its endpoint
strips of width \(h\), of total mass \(O(\sqrt{h/A})\),
and the truncated middle, whose density has variation
\(O((Ah)^{-1/2})\), including its jumps. Convolving the strips
costs at most their mass times \(\operatorname{Var}W_h=2\);
convolving the middle costs its variation times
\(\|W_h\|_1=\pi h\).
For larger \(h\) use the probability convolution bound.
Young's inequality also gives
\(\|K_{A,h}\|_{3/2}\le C h A^{-1/3}\).
Therefore Stieltjes integration by parts for the discrete
product and H\"older for the continuous density give
\[
   \mathbb E K_{A,h}(B_L)
      \le C h A^{-1/3}+\frac C L\min(1,\sqrt{h/A}).
\]
Average on \(A>0\) using the bounded inverse moments.
When \(A=0\) and the \(y\) magnitude is positive, use
\(W_h(b)\le (h/|b|)^{1/2}\) and the inverse half-moment.
The double-zero term costs \(O(L^{-2})\).
The total is \(O(h+\sqrt h/L+L^{-2})=O(h+L^{-2})\).
The variation gain here is essential: using the bare
CDF discrepancy would lose the natural scale.

\paragraph{Return to the interacting contact ensemble.}
The positive-kernel diagonal comparison of Sections 19--20
is deterministic on each shifted relative grid; the good
outer region uses the free count just established at \(2H\),
\(H=M g/L\).
For the remaining outer energies let
\(a\ge b\) denote the sorted positive hoppings and
\(r=g^2\min(Lg,g^{-1})\).
The pointwise bad-band envelope before \(H\), on \(ab>r\),
is bounded by \(C a^{-1}(1+ab/g^2)^{-2}\) as in Section 20.5.
In the smaller coordinate, Haar integration or the physical
decreasing mesh sum is bounded by \(C a^{-1}(g^2/a+1/L)\).
In the larger coordinate, \(a\ge\sqrt r\);
integrating the envelope in the monotone momentum-distance
coordinate, or summing its periodic grid with the first-cell
bound, costs \(O(g+\log(2L)/L)\). Thus the bad part is
\(o(g^2)\) after multiplying by \(H\).
This argument allows either of the two orderings of the mixed
Haar/periodic coordinates.

On the positive-hopping product corner Section 19 compares the
short-window norm to the decreasing distance-coordinate integral.
If the periodic coordinate is smaller, perform its positive
half-step comparison first; otherwise integrate the smaller
Haar coordinate first and compare the remaining periodic grid.
Both give the same \(O(\sqrt r)\) bound before division by the
locality window of order \(L\).
The Haar collapsed point has measure zero. The periodic
zero-hopping line exists only for even \(L\), has weight \(1/L\),
and contributes \(O(1/L)\) nonexterior squared contact
mass per fiber by the one-dimensional seam-independent
projector bound in Section 13, for a total \(O(L^{-2})\).
No positive-hopping resolvent bound is used on that line.
The shifted-grid exterior pole estimates of Section 13 and
the local no-winding comparison of Section 19 are uniform in
the phase; hence the total exterior coefficient remains
\(C_2\) and actual exterior masses can be subtracted on the
corner at absolute error \(o(g^2)\).
The leftover diagonal mass is nonnegative and has mean
\(o(g^2)\) by the corner and outer bounds.
This proves both limits, the second by Markov's inequality,
after the time average at each sampled phase.

\section{The native unit mesh on fixed regular untwisted sectors}
For odd \(L\), retain the exact ordered one-axis law
\(X=8\cos(2\pi c/L)\sin(2\pi a/L)\sin(2\pi b/L)\) and its
independent copy \(Y\). Fix any six positive-length angular
intervals away from zeros and stationary angles on which the
respective factors are positive. Retain weight \(1/L\) on every
native residue, without renormalization. The restricted Cauchy
count of \(X-Y\) satisfies \(Q_{L^{-2},J}=O_J(L^{-2})\).
For identical sectors this order is sharp by Cauchy--Schwarz
on the physical bins. This is not the global strictly periodic
count, nor an interacting plateau theorem.

Here is the bound. For a single factor reduce by reflection and
shift to \(F(x)=\log\sin x\) increasing on a compact subinterval
of \((0,\pi/2)\), with mesh \(\theta=2\pi/L\).
Let \(r_k\) count ordered same-factor differences in a
half-open bin of width \(w=C_0L^{-2}\), with \(C_0>0\) fixed.
For close pairs with positive index displacements \(p,q\)
the exact equal-secant graph follows from
\(\sin(x+p\theta)/\sin x=\cos(p\theta)+\cot x\sin(p\theta)\).
If shifts are at most \(H=O(L^{2/3})\), closeness implies
\(p\asymp q\), since \(F'\) is bounded above and below.
For the matching angle use \(y=\operatorname{arccot}(uA+B)\),
\(u=\cot x\), \(A=\sin(p\theta)/\sin(q\theta)\),
\(B=(\cos(p\theta)-\cos(q\theta))/\sin(q\theta)\).
In grid coordinates the actual second index lies within \(C/q\)
of the graph \(G\); this follows by exponentiating the log
error \(w\), dividing by \(\sin(q\theta)\), and applying the
Lipschitz inverse cotangent.
When \(p=q\) the graph is the identity, contributing \(O(LH)\)
in total. Otherwise \(d=|p-q|\ge1\);
\(|1-A^2|\asymp d/q\) and \(|B|=O(d/L)\), uniformly.
Writing \(v=Au+B\), the bracket in the second derivative of
\(y\) is
\[
 u(1+v^2)-Av(1+u^2)=(1-A^2+B^2)u+AB(u^2-1).
\]
Since \(u\) stays in a compact positive interval, the leading
term has relative error \(O(q/L)\), including \(d=1\).
The remaining multiplier is bounded above and below in modulus;
hence \(G''\) has fixed sign and magnitude \(\asymp d/(qL)\).

For fixed \(p,q\), Erd\H{o}s--Tur\'an with cutoff
\(\lfloor(d/(qL))^{-1/3}\rfloor\) and the usual second derivative
exponential sum bound give at most
\[
 C\{L/q+L^{2/3}(d/q)^{1/3}+\sqrt{Lq/d}\}
\]
close integer graph pairs. For bounded \(q\), the trivial \(O(L)\)
suffices. The estimate follows by balancing
\(L/K\) with \(L\sqrt{K d/(qL)}\) and summing the inverse-square-root
term over harmonics. Summing over comparable \(p,q\le H\) gives
\(O(LH+L^{2/3}H^2)\); the last term sums to \(O(\sqrt L H^2)\).
Within a difference bin, the pair indices are strictly
increasing together by \(F'\gtrsim1\). A bin with occupancy
at least \(R\) supplies at least \(R/4\) consecutive pairs with
both index gaps at most \(\lceil8L/R\rceil\), because each list
has total gap at most \(L\). These charges never repeat across
bins. For \(R\ge L^{1/3}\), the number of such rich bins is thus
\(O(L^2/R^2+L^{8/3}/R^3)\).
The low bins cost \(O(L^{7/3})\) in squared occupancy, and
dyadic summation of the high bins costs
\(O(L^2\log L+L^{7/3})\). Thus \(\sum_k r_k^2=O(L^{7/3})\).

Write \(S_i(t)\) for the six normalized log-factor exponential
sums. Gaussian smoothing of the fourth moment, using bins of
width \(1/T\) and the last energy bound, gives
\(\int_T^{2T}|S_i|^4\le C T L^{-5/3}\) for \(T\ge L^2\);
at lower \(T\) use the bound at the unit mesh with a Gaussian
majorant on \([-2T,2T]\) at the wider width. More explicitly,
grouping width \(L^{-2}\) bins increases energy at most by
\(O(1+L^2/T)\), so the resulting fourth moment is bounded by
\(C (T+L^2)L^{-5/3}\).
For \(T\ge L^{7/4}\), apply H\"older to four factors and
the third-derivative bound
\(C(T^{1/6}L^{-1/2}+T^{-1/6})\) to the remaining two. The shell
integral of \(\prod_i|S_i|\) is at most
\(C(T^{4/3}L^{-8/3}+T^{1/3}L^{-2/3})\).
For \(T\le L^{7/4}\), the second-derivative bound up to \(L\),
then the third-derivative bound on four factors and the
separated-values mean square \(O(T/L+1)\) on two factors,
give bounded total integral; on the latter shells the bound is
\(C(T^{5/3}L^{-3}+T^{1/3}L^{-1})\).
Hence integration against \(e^{-c|t|/L^2}\) is bounded, including
all shells above \(L^2\).
The products are bounded below by a sector-dependent positive
constant, so \(|X-Y|\gtrsim_J |\log X-\log Y|\). Fourier inversion
of the positive Cauchy kernel in log coordinates proves the
claimed physical \(O_J(L^{-2})\).

\section{Stationary factors in the fixed away-from-zero region}
Keep all factor magnitudes at least a fixed \(\varepsilon>0\),
without excluding stationary angles. Then the same native
ordered \(Q_h^{(\varepsilon)}=O_\varepsilon(h+L^{-2})\);
in particular its physical unit mesh order is sharp for
identical cutoff regions. The proof follows the preceding
secant method but with the correct shrinking curvature.

Split each sign-restricted native half-lobe into dyadic
stationary-distance shells \(M\) (mesh units), plus a bounded
central block. The angle derivative is comparable to \(M/L\)
and the step gap to \(M/L^2\); parity offsets are retained.
For positive comparable shifts \(p,q\le H\le cM\),
the actual bracket of the equal-secant graph now has leading
size \((|p-q|/q)M/L\) and relative error \(O(q/M)\).
Hence its grid curvature has magnitude
\(\asymp |p-q|M/(qL^2)\). The flat \(p=q\) case contributes
\(O(MH)\). Applying discrepancy and the second derivative
test on \(O(M)\) vertices and summing the shifts gives
\[
 J_H\lesssim MH+B_M H^2,\qquad
 B_M=M^{4/3}L^{-2/3}+LM^{-1/2}.
\]
The second term is the summed inverse-curvature contribution.
At richness \(R\) the simultaneous-shift charging uses
\(H=\lceil CM/R\rceil\); take \(R\) above a fixed constant
to ensure \(H\le cM\). Low bins up to
\(R_0\asymp1+\sqrt{B_M}\) and upper dyadic bands give shell
energy \(O(M^2(1+\log(2M)+\sqrt{B_M}))\).

The fourth roots of these unit-mesh energies sum over all
shells to \(O(L^{7/12})\), because the three sums are
\(O(L^{1/2}\log(2L)^{1/4})\), \(O(L^{7/12})\),
and \(O(L^{9/16})\). The Fourier \(L^4\) triangle inequality
includes mixed shells and gives integral \(O(L^{1/3})\)
up to \(U=L^2\), and \(O(TL^{-5/3})\) up to \(2T\) for
\(T\ge U\). The full log second derivative stays nondegenerate
through stationarity. Summing the third derivative test on
shells with integer-coordinate derivative \(\asymp tM/L^4\)
gives the old bound \(O(t^{1/6}L^{-1/2}+t^{-1/6})\).
The native separated-values second moment on a shell is
\(O(TM/L^2+1)\); the \(L^2\) triangle inequality gives
\(O(T/L+\log^2(2L))\) globally. Exactly as in the previous
transfer, up to \(L\) use second derivatives, from \(L\) to
\(L^{7/4}\) use four pointwise factors and two second moments
(the extra logarithms multiply decaying powers), and above
that use two pointwise factors with four fourth moments.
The latter shell bounds are \(O(T^{1/3}L^{-2/3})\) up to
\(U\) and \(O(T^{4/3}L^{-8/3})\) thereafter; the Cauchy
weight sums the latter. Opposite signs cost \(O_\varepsilon(h^2)\);
same signs permit the log comparison with lower magnitude
\(8\varepsilon^3\). This proves the unit mesh bound and its
extension by monotonicity and the Fourier estimate.
No uniform constants as \(\varepsilon\downarrow0\) are claimed.

\section{The strictly periodic free count and weak-repulsion plateau}
\paragraph{Theorem.}
On the odd-prime native sequence, the complete ordered
strictly periodic free count satisfies
\(Q_h\lesssim h+L^{-2}\), and \(Q_{L^{-2}}\asymp L^{-2}\).
Under the deterministic comparison established above, the
interacting periodic plateau has coefficient \(C_2\) along
every such path \(g\to0\), \(Lg\to\infty\).
\paragraph{Proof.}
Set \(N=L\), \(h=N^{-2}\). For nonzero factors decompose the
native sign masks into dyadic zero-distance shells of size \(M\),
and finitely many fixed away-from-zero masks. Put \(r=M/N\),
with \(r=1\) for the latter masks and \(r=N^{-1}\) for bounded
positive central blocks. All physical factor magnitudes in a
single mask are comparable to \(r\), and all weights remain
\(1/N\). For each fixed \(r\) there are only boundedly many
masks. The lattice offsets near zeros are retained.

On a zero shell \(\cot x\asymp N/M\). The equal-secant map
of the previous argument has the same grid curvature
\(\asymp |p-q|M/(qN^2)\) for comparable short shifts: in its
exact second derivative the leading bracket has size
\((|p-q|/q)N/M\), the prefactor has size \((M/N)^2\),
and the relative error is \(O(q/M)\).
Here the near-equality condition after inverse cotangent
uses its local derivative \(O((M/N)^2)\) and gives graph
width \(O(hM^2/q)\le C/q\); the exact lattice is not rounded.
With \(q\) in this sentence denoting the second integer
shift, the flat equal-shift case is unchanged. The same
discrepancy, shift summation and rich-bin charging as above
give weight \(B_M=M^{4/3}N^{-2/3}+NM^{-1/2}\) and
\[
 E_M(N^{-2})\lesssim M^2\log(2M)+M^{8/3}N^{-1/3}
                    +N^{1/2}M^{7/4}
             \lesssim N^{7/3}r^{7/4}.
\]
Bounded positive central blocks satisfy this directly.

For the normalized log sum \(S\) on a mask, write
\(\Phi(T)=T^{1/6}N^{-1/2}+T^{-1/6}\). Uniformly across masks,
\[
 |S|\lesssim r,\quad |S(t)|\lesssim |t|^{-1/2}\ (1\le |t|\le N),
 \quad |S(t)|\lesssim r^{1/2}\Phi(|t|),
\]
The integrated bounds up to \(2T\) are
\[
 \int_{-2T}^{2T}|S|^2\ll r[T/N+\log^2(2N)],
 \qquad \int_{-2T}^{2T}|S|^4\ll N^{1/3}r^{7/4}\max(1,T/N^2).
\]
Indeed on the zero shell the second and third angular derivatives
have sizes \((N/M)^2,(N/M)^3\); in grid coordinates the log gaps
are \(\gtrsim |i-j|/M\). The derivative tests and the two-label
Gaussian expansion give the first bounds. The fourth follows
from the displayed difference-bin energy at \(N^2\), interval
restriction below that scale and splitting fine bins
into coarse-bin intersections above it. The fixed away-from-zero
masks were proved in the preceding section, and the central
blocks satisfy the weighted bounds directly.

Take one triple of masks with \(P=r_1r_2r_3\) and pushforward
submeasure \(\mu_{\mathbf B}\) on the physical product. Its
self count is bounded by
\[
 C(h/P)\int e^{-ch|t|/P}\prod_{i=1}^3|S_i(t)|^2dt ,
\]
since two products within the triple have the same sign and
magnitude comparable to \(P\). The cutoff is \(U=N^2P\).
Low frequencies through \(N\) cost \(O(hP^{1/6})\):
interpolate the two first bounds on each squared factor with
powers \(7/12,5/12\), producing \(P^{7/6}|t|^{-5/4}\).
From \(N\) to \(N^{7/4}\), two squared pointwise factors
and the remaining mean square give \(O(h N^{-1/12})\):
the shell expression after extracting \(P\) is
\(\Phi(T)^4[T/N+\log^2(2N)]\), whose dyadic sum has this bound.
For higher \(T\) take one pointwise square and two fourth
moments; the integral on the shell is at most
\[
 C r_1(r_2r_3)^{7/8}(T/N^2)^{1/3}\max(1,T/N^2).
\]
Its weighted dyadic sum costs \(P^{1/3}\) times the radius
prefactor, by substituting \(T/U\) and using the genuine
exponential cutoff also above \(N^2\).
After multiplication by \(h/P\) this is
\(O(h r_1^{1/3}(r_2r_3)^{5/24})=O(hP^{1/6})\).

Now recombine in the physical positive-kernel Hilbert seminorm
\(\|\mu\|_h^2=(h/2)\int e^{-h|t|}|\widehat\mu(t)|^2dt\),
not in logarithmic coordinates. The exact zero atom has norm
equal to its mass \(2/N-1/N^2\). The sum of square roots of
the other self bounds is at most
\(CN^{-1}[\sum_{\mathbf B}P^{1/12}
                 +N^{-1/24}\log^3(2N)]\).
The first sum is geometric and bounded, so
\(Q_{N^{-2}}\lesssim N^{-2}\) with every cross-mask and sign
comparison included. A matching lower bound follows from
Cauchy--Schwarz on \(O(N^2)\) physical bins with order \(N^3\)
genuinely nonzero ordered labels. Fourier monotonicity of
\(Q_h/h\) above the unit mesh and pointwise monotonicity
below it prove the width assertion. The earlier deterministic
comparison with width \(2Mg/L\) for fixed \(M\) now gives
nonexterior weight \(O(g/L+L^{-2})+o(g^2)=o(g^2)\);
together with its periodic exterior pole asymptotics this
gives the stated coefficient. No claim about even boxes or
a finite-time untwisted estimate is made.

\section{Even periodic boxes at the natural scale}\label{even-periodic-boxes-at-the-natural-scale}

\subsection{Physical experiment and statement}\label{physical-experiment-and-statement}

For every even side length, the physical periodic free count satisfies \(Q_h^{\rm per}\asymp h+L^{-2}\) for \(0<h\le1\). Consequently, for even \(L\), \(P_{\rm diag}^{\rm per}/g^2\to C_2\) whenever \(g\downarrow0\) and \(Lg\to\infty\).

Freeze the square lattice with side \(L\), untwisted physical periodic boundary conditions, one-particle dispersion \(-2(\cos k_1+\cos k_2)\), common-site initial state and on-site repulsion \(g>0\). Total momentum is \(m=(m_1,m_2)\in(\mathbb Z/L)^2\). Put \(\theta=2\pi/L\). The exact free fiber energy at ordered relative label \((x,y)\) is \[
 \epsilon_{m;x,y}=e_{m_1}(x)+e_{m_2}(y),\qquad
 e_m(x)=-2\{\cos(\theta x)+\cos(\theta(m-x))\}.
\] Each ordered relative plane wave carries scalar free-contact weight \(L^{-2}\); grouping equal energies means adding these weights. The physical momentum average also has weight \(L^{-2}\). Thus \[
 Q_h^{\rm per}=L^{-6}\sum_{m_1,m_2,x,y,u,v}
 W_h(\epsilon_{m;x,y}-\epsilon_{m;u,v}),\qquad
 W_h(z)=\frac{h^2}{h^2+z^2}.                                      \tag{1}
\] All six residue labels are ordered. No exchange, reflection or momentum orbit quotient is taken.

\subsection{Exact even-native signed transfer}\label{exact-even-native-signed-transfer}

For one direction, temporary integer lifts of the physical representatives give the identity \[
 e_m(x)-e_m(u)
 =8\cos(\pi m/L)\sin(\pi(x+u-m)/L)\sin(\pi(x-u)/L).             \tag{2}
\] It is important that the three factors individually need not be functions of residues modulo \(L\). For instance adding \(L\) to \(m\) reverses the first two signs, leaving their product unchanged. Adding \(L\) to either relative label reverses the two sine signs.

\subsubsection{2.1 Lift to the double cover, not division by two on the even box}\label{lift-to-the-double-cover-not-division-by-two-on-the-even-box}

Let \((m,x,u)\) now be independent uniform residues modulo \(2L\), reducing to the original uniform triple modulo \(L\). The left side of (2) is unchanged. Define on the double cover \[
 C=m,\qquad A=x+u-m,\qquad B=x-u\pmod{2L}.
\] The inverse conditions are \(2x=C+A+B\pmod{2L}\), \(u=x-B\), \(m=C\). Consequently:

\begin{itemize}
\tightlist
\item
  The image is exactly the subgroup \(C+A+B\equiv0\pmod2\).
\item
  Every image point has exactly two preimages (the two possible \(x\)'s differ by \(L\), as do their \(u\)'s).
\item
  The uniform image has size \(4L^3\) with four parity triples \(\mathcal E=\{000,011,101,110\}\), each with mass \(1/4\).
\item
  Conditional on any fixed parity triple \(s=(s_c,s_a,s_b)\in\mathcal E\), the three labels are independent: \((C,A,B)=(2c+s_c,2a+s_a,2b+s_b)\), with \(c,a,b\) independent uniform residues mod \(L\).
\end{itemize}

Writing \(\mu_s\) for the law of \[
 X_s=8\cos[\theta(c+s_c/2)]\,
           \sin[\theta(a+s_a/2)]\,
           \sin[\theta(b+s_b/2)],
\] the exact one-direction transfer law is \[
 \boxed{\mu=\tfrac14\sum_{s\in\mathcal E}\mu_s.}                 \tag{3}
\] This is equality of signed pushforwards, not domination of magnitudes. Each class has exactly \(L^3\) ordered triples with measure \(L^{-3}\) conditional on the class. The original triple has eight lifts, while the image has two preimages per point; hence every physical transfer multiplicity is multiplied by exactly four in the image, then divided by four in (3). Nothing changes the physical Hamiltonian. These offsets are an arithmetic decomposition of the native pair count, not separate physical boundary conditions.

The two physical directions in (1) are independent because their three original labels are independent. Swapping \(x,u\) sends the one-direction transfer to its negative, so \(\mu\) is symmetric; in fact \(B\mapsto-B\) preserves each parity class. It follows that \[
 Q_h^{\rm per}=\iint W_h(x-y)\,d\mu(x)d\mu(y)
   =\tfrac1{16}\sum_{s,t\in\mathcal E}\iint W_h(x-y)d\mu_s(x)d\mu_t(y).
                                                                    \tag{4}
\] All sixteen class pairs occur. Keeping only matching classes would not be an identity. The argument does not require primality.

\subsubsection{2.2 Exact zero atom and the collapsed COM line}\label{exact-zero-atom-and-the-collapsed-com-line}

For even \(L\), the unique collapsed COM coordinate is \(m=L/2\). At this value \(e_m\equiv0\) for every relative label. For any other m, equality of two cosine energies occurs exactly for \(u=x\) or \(u=m-x\pmod L\). Let \[
 r_m=\#\{x:2x=m\pmod L\}=2\mathbf1_{m\text{ even}}.
\] The diagonal/reflection union has \(2L-r_m\) ordered matches when the hopping is nonzero. Since \(\sum_m r_m=L\), the exact one-leg zero probability is \[
 p_0=\frac{L^2+\sum_{m\ne L/2}(2L-r_m)}{L^3}
 =\frac3L-\frac3{L^2}+\frac{r_{L/2}}{L^3},                    \tag{5}
\] where \(r_{L/2}=2\) for \(4\mid L\), and 0 for \(L\equiv2\pmod4\). This reproduces the existing exact even-grid notes by a direct count independent of the lift. For two legs the zero-zero contribution is exactly \(p_0^2=O(L^{-2})\). Nonzero cancellations, including accidental exact arithmetic coincidences, are not asserted absent. They are included in the following norm proof.

\subsection{Uniform translated-grid shell lemma}\label{uniform-translated-grid-shell-lemma}

A material point in importing the odd-prime argument of the preceding section is that translating each factor grid by a half step must not invalidate the fine-bin energy. Here is the explicit check, including how the stationary argument and the small-factor argument fit together.

Use \(N=L\). Consider a single factor \(f(j)=\sin(2\pi(j+\sigma)/N)\) or cosine, with \(\sigma\in\{0,1/2\}\). Every zero and every stationary origin has grid-relative coordinate \(kN/4-\sigma\), with integer k of the appropriate parity. For even N this is integral or half integral. Therefore every \emph{positive} distance to a zero is at least 1/2 in index units. In particular there is no arbitrarily small irrational fractional offset. Exact zeros are separated before taking logs. At a stationary origin, zero distance is permitted and counted in the bounded central block.

Split into signs and monotone half-lobes, assigning endpoints once. For each sign, keep one mask of fixed magnitude at least \(\varepsilon=\sin(\pi/12)\). Near zeros use dyadic masks with zero-distance \(M\le s<2M\) and positive central block \(0<s<M_0\), for sufficiently large fixed \(M_0\). Truncate at the actual angular cutoff. Set \(r=M/N\) on a dyadic mask, \(r=1/N\) on the central block, and \(r=1\) on the fixed away-from-zero mask. The factor magnitude is between \(cr\) and \(Cr\), and the original mass is at most \(Cr\), with uniform constants. A component is empty if its lattice does not hit that mask. A reflected label remains an original label with weight \(1/N\).

For each noncentral monotone shell, express its log as \(F(x_i)=\log\sin x_i\), where \(x_i=x_*+i\theta\) on a consecutive integer interval (reverse orientation if necessary). The origin \(x_*\) retains the exact shift. On a zero shell, \(x_i\asymp M/N\); on a stationary shell of the fixed away-from-zero mask, \(\pi/2-x_i\asymp M/N\). In either case \[
 F'=\cot x,\quad F''=-\csc^2 x,\quad F'''=2\csc^2 x\cot x.
\] The respective index log gaps are \(\asymp M^{-1}\) and \(\asymp M/N^2\). The central blocks cost bounded cardinality, including any sampled extremum. The near-zero estimates do not depend on an odd-N quarter-grid spacing: it suffices that the least positive distance is bounded from below, as it is here.

\subsubsection{3.1 Secant graph and fine energy, uniformly in the offset}\label{secant-graph-and-fine-energy-uniformly-in-the-offset}

Set \(w=N^{-2}\), define \(D_p(i)=F(x_{i+p})-F(x_i)\), and let \(J_H\) count ordered matches \(|D_p(i)-D_q(j)|<w\) with positive shifts \(p,q\le H\) and all endpoints in one shell. Take \(H\le\kappa M\), \(\kappa\) a small fixed constant. Once \(M_0\) is fixed large, adjacent gaps exceed \(w\) and close secants imply \(p\asymp q\). The exact ratio identity is \[
 e^{D_p(i)}=\cos(p\theta)+\sin(p\theta)\cot x_i.
\] Put \(A_*=\sin(p\theta)/\sin(q\theta)\), \(B_*=(\cos(p\theta)-\cos(q\theta))/\sin(q\theta)\). A match demands \[
 |\cot x_j-A_*\cot x_i-B_*|\le C/(Nq).
\] Let \(y(x)=\operatorname{arccot}(A_*\cot x+B_*)\) and \(G(i)=(y(x_*+i\theta)-x_*)/\theta\). The necessary condition is \(|j-G(i)|\le C/q\) on stationary shells, using the global derivative bound on arccot; on zero shells the local inverse cotangent derivative is \(O((M/N)^2)\), improving this to \(CM^2/(qN^2)\le C/q\). Thus the same integer-graph thickness is valid on both. In particular, the phase \(x_*\) has not been rounded. For \(p=q\), \(G(i)=i\) identically, giving \(O(MH)\) charges in total.

For unequal shifts \(d=|p-q|\ge1\), use \(A_*\asymp1\), \(|1-A_*^2|\asymp d/q\), and \(|B_*|\le Cd/N\), exact trigonometric estimates for comparable short shifts. Writing \(u=\cot x,v=A_*u+B_*\), \[
 y''=-\frac{2A_*(1+u^2)}{(1+v^2)^2}
 \big[(1-A_*^2+B_*^2)u+A_*B_*(u^2-1)\big].
\] Near stationarity the prefactor is bounded above and below, and the leading bracket has size \((d/q)M/N\); relative error \(O(q/M)\). Near a zero the prefactor has size \((M/N)^2\) and leading bracket size \((d/q)N/M\); relative errors \(O(q/M+dq/N^2)\). Choosing \(\kappa\) sufficiently small gives the same fixed-sign graph curvature in both regions: \[
 |G''|\asymp\lambda=\frac{dM}{qN^2}.                            \tag{6}
\] These estimates are uniform at every allowed half-step translation. For bounded q use the direct O(M) graph count. Otherwise Erdős--Turán for the interval of fractional parts of length O(1/q), cutoff \(K\asymp\lambda^{-1/3}\), and van der Corput II give \[
 \#_{p,q}\ll M/q+M^{4/3}N^{-2/3}(d/q)^{1/3}
                 +NM^{-1/2}(q/d)^{1/2}.
\] Indeed the harmonic sum is bounded by \(M\sqrt{K\lambda}+\lambda^{-1/2}\), together with the discrepancy term \(M/K\). Summing comparable shifts, retaining \(d=1\), gives \[
 J_H\ll MH+B_MH^2,\qquad B_M=M^{4/3}N^{-2/3}+NM^{-1/2}.
\]

For differences \(F(x_i)-F(x_j)\), let \(R_k\) count labels in a half-open bin of width w. Within each bin both index lists order strictly increasingly, by the preceding adjacent gap estimate. In a bin of occupancy at least R, summing the two lists of increments gives a fixed fraction of consecutive pairs with both shifts at most \(H=\lceil C_1 M/R\rceil\). The first difference determines its bin, so these charges are injective. For R above a fixed threshold, H is at most \(\kappa M\); bounded M are trivial. Thus the number of such rich bins is \[
 \ll M^2/R^2+B_M M^2/R^3.
\] Taking \(R_0\asymp 1+\sqrt{B_M}\), low bins cost \(O(M^2R_0)\) and dyadic upper bins sum to \(O(M^2\log(2M)+M^2\sqrt{B_M})\). In both cases the fine-bin energy is \[
 E_M(N^{-2})=\sum_k R_k^2
 \ll M^2\log(2M)+M^{8/3}N^{-1/3}+N^{1/2}M^{7/4}.              \tag{7}
\] This explicitly revalidates the preceding shell estimates. The method counts indices in their original affine progression; it uses integer displacement in a single shell, never compares distinct parity lattices by deconvolving their offsets. Exact repeated differences are retained.

\subsubsection{3.2 Weighted moment bounds on all masks}\label{weighted-moment-bounds-on-all-masks}

For each sign/magnitude mask B, set \[
 S_B(t)=N^{-1}\sum_{j\in B}\exp(it\log|f(j)|).
\] The uniform shell bounds now hold on each translated grid: \[
\begin{aligned}
 |S_B(t)|&\ll r,\\
 |S_B(t)|&\ll |t|^{-1/2}\quad(1\le|t|\le N),\\
 |S_B(t)|&\ll r^{1/2}(|t|^{1/6}N^{-1/2}+|t|^{-1/6})\quad(|t|\ge1),\\
 \int_{-2T}^{2T}|S_B|^2dt&\ll r[T/N+\log^2(2N)],\\
 \int_{-2T}^{2T}|S_B|^4dt&\ll N^{1/3}r^{7/4}\max(1,T/N^2),\quad T\ge1.
\end{aligned}                                                        \tag{8}
\]

For completeness the ledger verifying (8) is as follows:

\begin{itemize}
\tightlist
\item
  Zero shells: the index second and third derivatives have sizes \(M^{-2},M^{-3}\). The second/third derivative tests give \(\sqrt{|t|}/N+r/\sqrt{|t|}\) and \(r^{1/2}|t|^{1/6}N^{-1/2}+r|t|^{-1/6}\). The separated log gaps give Gaussian-smoothed second moment \(O(rT/N+r^2)\). By (7), \(E_M\ll N^{7/3}r^{7/4}\).
\item
  Fixed away-from-zero mask: apply the second derivative test through the stationary angle, with index derivative size \(N^{-2}\). Split only for the third derivative test into stationary-distance shells; its index derivative has size \(M/N^4\). The third derivative bound per shell is \(O(|t|^{1/6}M^{7/6}N^{-5/3}+M^{1/3}N^{-1/3}|t|^{-1/6})\), summable geometrically. On each such shell the second moment is \(O(TM/N^2+1)\). The \(L^2(dt)\) triangle inequality over all shells gives \(O(T/N+\log^2(2N))\) after squaring. By (7) the fourth roots of the fine energies sum to \(O(N^{7/12})\) over stationary shell sizes; terms are \(O(N^{1/2}\log^{1/4}(2N)+N^{7/12}+N^{9/16})\). Gaussian smoothing and the \(L^4\) triangle inequality then give the fourth moment in (8) for r=1, including all within-mask mixed shell terms.
\item
  Gaussian smoothing: at \(T=N^2\) the fourth integral is at most \(CTN^{-4}E_M(1/T)\), by expanding pairs of log differences and summing the Gaussian weight over bin offsets with Cauchy--Schwarz. For \(T\ge N^2\), a finer bin meets at most two coarse bins, giving \(E_M(1/T)\le 2E_M(N^{-2})\). For \(1\le T<N^2\), simply restrict the integral taken at \(N^2\). This is not a false monotonicity assertion for coarser energy. Bounded central blocks cost \(O(N^{-1})\) pointwise and \(O(T/N^2),O(T/N^4)\) in the two integral bounds.
\end{itemize}

No derivative test relies on N being prime or odd, or on a particular origin beyond the positive minimum zero-distance and exact common mesh established above.

\subsection{Product shell bound and recombination of all parity classes}\label{product-shell-bound-and-recombination-of-all-parity-classes}

Fix a parity triple \(s\). Within it the three factors really are independent; no extra conditioning on close products is imposed. Take a triple of nonzero masks \(\mathbf B\), original physical law restriction \(\mu_{s,\mathbf B}\), and \(P=r_1r_2r_3\). Its mass is O(P) and its signed product has constant sign and magnitudes comparable to P (the 8 is harmless). The self count \[
 q_{s,\mathbf B}(h)=\iint W_h(x-y)d\mu_{s,\mathbf B}(x)d\mu_{s,\mathbf B}(y)
\] obeys by monotone log comparison and Cauchy Fourier inversion \[
 q_{s,\mathbf B}(h)\ll \frac hP\int_{\mathbb R}e^{-ch|t|/P}
                            \prod_{i=1}^3|S_{B_i}(t)|^2\,dt.        \tag{9}
\] This holds on one shell regardless of how small P is; the comparison is not made between different physical shells. At \(h_0=N^{-2}\) the effective time cutoff in log coordinates is \(U=N^2P\).

Here are the explicit three frequency ranges using (8):

\begin{itemize}
\tightlist
\item
  For \(|t|\le1\) the integrand is O(\(P^2\)). For \(1\le|t|\le N\), interpolate the mass bound and second derivative estimate: \(|S_i|^2\ll r_i^{7/6}|t|^{-5/12}\). Integrate their product, bounded by \(P^{7/6}|t|^{-5/4}\). The contribution after the prefactor in (9) is \(O(h_0P^{1/6})\).
\item
  On dyadic shells \(N\le T\le N^{7/4}\) use two squared third-derivative bounds and one second moment. Their integral is at most \(CP\Phi(T)^4(T/N+\log^2(2N))\), where \(\Phi(T)=T^{1/6}N^{-1/2}+T^{-1/6}\). The dyadic sum after division by P is \(O(N^{-1/12})\): the terms are \(T^{5/3}/N^3, T^{1/3}/N,(T^{2/3}/N^2+T^{-2/3})\log^2(2N)\). Hence this part costs \(O(h_0N^{-1/12})\).
\item
  For \(T\ge N^{7/4}\) use one squared third-derivative bound and the two fourth moments by Cauchy--Schwarz. The integral is bounded by \(Cr_1(r_2r_3)^{7/8}(T/N^2)^{1/3}\max(1,T/N^2)\). With the physical damping \(e^{-cT/U}\), the dyadic sum of the last two factors is \(O(P^{1/3})\). Indeed \(T/N^2=P T/U\) and \(\max(1,T/N^2)\le1+T/U\); sum geometrically below U and exponentially above it. The contribution after the prefactor is \(O(h_0 r_1^{1/3}(r_2r_3)^{5/24})\le O(h_0P^{1/6})\). In particular this includes the Fourier tail past \(N^2\), and does not require U to exceed one.
\end{itemize}

Consequently, with all conditional native weights retained, \[
 \boxed{q_{s,\mathbf B}(h_0)\ll h_0(P^{1/6}+N^{-1/12}).}          \tag{10}
\] The estimate is identical in its powers and its proof to the preceding argument, now valid for each actual half-grid combination, including \(000\) when zeros and extrema are exactly sampled.

To reassemble, use the \textbf{physical} kernel norm \[
 \|\nu\|_h^2=\iint W_h(x-y)d\nu(x)d\nu(y)
     =\tfrac h2\int_{\mathbb R}e^{-h|t|}|\widehat\nu(t)|^2dt .
\] It is a weighted Fourier Hilbert norm. In particular for two different parity classes or shells, Cauchy--Schwarz bounds their mixed bilinear integral by the product of their physical norms. There is no need for a mixed-offset secant graph.

Let \(\mu_{s,0}\) be the exact zero atom of \(\mu_s\). Its mass is at most 6/N by the union bound (at most two grid zeros per trigonometric slot); its norm equals its mass. There are O(log N) masks in each factor, bounded number at each size, and \(\sum_B r_B^\eta\le C_\eta\) for any fixed positive \(\eta\). Thus \[
 \sum_{\mathbf B}\sqrt{q_{s,\mathbf B}(h_0)}
 \ll N^{-1}(1+N^{-1/24}\log^3(2N))\ll N^{-1}.
\] The complete conditional class and then the true law satisfy \[
 \|\mu_s\|_{h_0}\ll N^{-1},\qquad
 \|\mu\|_{h_0}\le\tfrac14\sum_s\|\mu_s\|_{h_0}\ll N^{-1}.
\] By (4), \[
 \boxed{Q_{L^{-2}}^{\rm per}\ll L^{-2}.}                        \tag{11}
\] This is the crucial recombination covering every ordered pair of different parities, every zero/nonzero comparison, both independent directions, and noncomparable product sizes. Summing separate shell self counts without their mixed terms would not prove (11).

For example the exact-zero submeasure of the true law \(\mu\) has norm \(p_0\) from (5). Its mixed term with the rest is at most \(2p_0\|\mu-\mu_0\|_{h_0}=O(L^{-2})\); the collapsed direction cannot produce an order \(L^{-1}\) surplus even when the other direction is nonzero. The same reasoning at a general h gives \(O(L^{-1}\sqrt{h+L^{-2}})\) for that mixed term, hence O(h+L\^{}-2). Also, restricting nonzero products to those with a factor below \(\zeta\), the mask size in at least one slot is at most \(C\zeta\). The same geometric square-root summation gives norm \(O(L^{-1}[\zeta^{1/12}+L^{-1/24}\log^3(2L)])\) at the unit mesh. Thus the small nonzero factor collars retain the preceding disappearance estimate even with offsets.

\subsection{Sharpness and physical natural scale}\label{sharpness-and-physical-natural-scale}

By Fourier inversion \(Q_h/h\) is nonincreasing in h; therefore for \(h\ge L^{-2}\) use (11) to get \(Q_h\le Ch\). At smaller h pointwise kernel monotonicity gives \(Q_h\le CL^{-2}\). The lower bound at every h includes \(p_0^2\ge cL^{-2}\). In addition the support of \(\mu\) is in {[}-8,8{]}; partition it into at most \(C/h\) bins of width h (0\textless h\textless=1). The sum of squared bin masses is at least \(ch\) by Cauchy--Schwarz, and on every same-bin pair \(W_h\ge1/2\). Hence \(Q_h\ge ch\) and the two lower bounds give the claimed two-sided order.

For every fixed positive physical window multiplier \(M_{\rm phys}\), \[
 \frac{Q^{\rm per}_{2M_{\rm phys}g/L}}{g^2}
 \le C\big((Lg)^{-1}+(Lg)^{-2}\big)\longrightarrow0.          \tag{12}
\] The unit-mesh scale is proved before the joint limit. No stronger rate than Lg\ensuremath{\to}\ensuremath{\infty} is needed. The free result in fact works by the same double-cover formula for odd boxes as well, since the parity classes still have size L\^{}3 and the minimum positive relevant index distance is at least 1/4 for odd L. The even-sequence conclusion needs no odd-prime arithmetic.

\subsection{Separate interacting comparison: why axes are not a new plateau obstruction}\label{separate-interacting-comparison-why-axes-are-not-a-new-plateau-obstruction}

This section states the transfer through existing Rev19 estimates, not a new free-to-interacting identity. Let \(H_{g,K}=H_{0,K}+g|0\rangle\langle0|\) on the physical relative fiber, \(w_K(\lambda)=\langle0|P_\lambda(H_{g,K})|0\rangle\), and \(Z_{g,L,K}\) the unique upper exterior contact weight. Then \[
 P_{\rm diag}^{\rm per}=L^{-2}\sum_K\sum_\lambda w_K(\lambda)^2,
 \quad P_{\rm pole}^{\rm per}=L^{-2}\sum_K Z_{g,L,K}^2 .
\] Here the total contact weights are grouped by genuine spectral projector, not free label. Orthogonal dark modes are immaterial. The first quantity is the actual infinite-time Cesaro diagonal plateau with no imposed flux.

\subsubsection{6.1 Exactly collapsed relative hopping}\label{exactly-collapsed-relative-hopping}

In a principal momentum convention the nonnegative relative hoppings are \(a=4|\cos(K_1/2)|\) and \(b=4|\cos(K_2/2)|\). A collapsed coordinate occurs only when its physical COM label equals \(L/2\). There are \(2L-1\) COM fibers on the union of both axes, not an atomless set.

The one-coordinate projector argument of Section 13.7.5 handles them directly. Suppose exactly one hopping vanishes. The contact-cyclic subspace from \(|0\rangle\) is a single active-coordinate ring, with the true integer or half-integer relative grid (equivalently a seam phase). The free constant coordinate has not been divided out with a spurious extra weight: it remains fixed at the relative origin in this cyclic subspace. Positive rank-one interlacing puts nonexterior visible eigenvalues in {[}-a,a{]}, where a denotes the nonzero hopping. For such an eigenvalue choose the unit vector \(P_\lambda|0\rangle/\sqrt{w_K(\lambda)}\); its amplitude squared at the origin is precisely \(w_K(\lambda)\), including degeneracies. On physical sites 0,\ldots,L-1, the seam-gauged free recurrence at the interior sites gives \[
 \psi_j=c_0\cos(j\vartheta)+c_1\sin(j\vartheta),
 \qquad\lambda=-a\cos\vartheta,\quad c_0=\psi_0 .
\] At \(\vartheta=0,\pi\), use the affine or staggered affine limit. Uniformly in \(\vartheta\), \(\sum_j|\psi_j|^2\ge cL|c_0|^2\). For distance at least 4/L to both endpoints this follows from the geometric-sum two-column Gram lower bound \(L/2-1/(2|\sin\vartheta|)\). Otherwise set \(s=L\min(\vartheta,\pi-\vartheta)\in[0,4]\) and use the smoothly normalized columns \(\cos(sj/L),\sin(sj/L)/s\) (second column j/L at zero). Their normalized Grams converge uniformly to uniformly positive continuous Grams on this compact interval; the seam condition only restricts allowed coefficients. No uniform lower bound on a is needed. Thus \[
 w_K(\lambda)\le C/L,\qquad
 \sum_{\lambda\text{ nonext}}w_K(\lambda)^2\le C/L .
\] If both hoppings vanish, the sole contact-visible state has unit mass at energy g, exterior, and there is no nonexterior contribution. Hence the original momentum average of the nonexterior axis contribution is \[
 O((2L-1)L^{-2}\,L^{-1})=O(L^{-2})=o(g^2).                       \tag{13}
\] This is the required change of argument at the axes. Applying the positive-hopping logarithmic or inverse-product estimate there would be invalid. Eq. (13) is an interacting statement and is not deduced from the one-leg free atom p0.

\subsubsection{6.2 Positive hoppings and outer comparison}\label{positive-hoppings-and-outer-comparison}

The comparison of Section 20.5 is already deterministic on the original native grid. For clarity its scale ledger is as follows. Choose \(H=M_{\rm phys}g/L\) with large fixed \(M_{\rm phys}\), and \(r=g^2 R_L\), \(R_L=\min(Lg,g^{-1})\). Then \(r\to0\), \(R_L\to\infty\), and \(\sqrt{R_L}/(Lg)\to0\).

\begin{itemize}
\tightlist
\item
  \textbf{Positive-hopping corner:} Section 19 gives absolute pole subtraction and a bound on the diagonal excess on \(0<ab\le r\) of \(o(g^2)+C(\sqrt r/L+g\sqrt{\sqrt r/L})\). Both explicit terms are \(o(g^2)\). In its discrete thin-product estimate the positive momentum distances begin at a full or half step; on even boxes the zero points are excluded and handled by (13). The preceding half-cell integral comparison remains valid.
\item
  \textbf{Outer ab\textgreater r:} the shifted-grid CDF and complex-resolvent comparison of \S 20.2 is uniform in the physical half steps. On the good region \S 20.5 gives the physical free Cauchy count \(C Q_{2H}^{\rm per}\). No independent auxiliary product assumption is made at the resolvent step. The even parity decomposition is used only in estimating this exact Q.
\item
  \textbf{Bad band:} \S 20.5 gives, before multiplication by H, the envelope \(Ca^{-1}(1+ab/g^2)^{-2}\) on \(a\ge b\), \(ab>r\). Monotone summation of the smaller positive hopping grid by a distance-coordinate integral, with optional zero term for upper domination only, gives \(Ca^{-1}(g^2/a+L^{-1})\). In the larger coordinate \(a\ge\sqrt r\), summation of inverse square and inverse first power costs at most \(C(g+\log(2L)/L)\). Indeed the inverse-square integral is \(O(g^2/\sqrt r)\le O(g)\), the inverse-first inverse cutoff contributes at most logarithmically, and \(L\sqrt r\to\infty\). Both orderings are included. Multiplication by H costs \(O(g^2/L+g\log(2L)/L^2)=o(g^2)\). The optional zero term is just a monotonicity bound, not a resolvent estimate at a collapsed hopping.
\end{itemize}

Together these prior deterministic controls plus (13) give precisely the deterministic comparison inequality \[
 0\le P_{\rm diag}^{\rm per}-P_{\rm pole}^{\rm per}
 \le C Q_{2M_{\rm phys}g/L}^{\rm per}+o(g^2).                  \tag{14}
\] All actual COM weights, including the L\^{}-2 weight of the doubly collapsed fiber, are included. No further hypothesis on an even sequence is introduced.

\subsubsection{6.3 Exterior coefficient}\label{exterior-coefficient}

The absolute pole transfer (especially \S 13.7.4, used in \S 19) is uniform in the two native relative shifts. On compact scaled hoppings \((a/g,b/g)\), the positive continuum pole gap is bounded away from zero, and Riemann sums transfer both first and second inverse powers from the true finite grid, including the flat fiber. For large scaled sorted hopping A\textgreater=B, the cited squared-residue tightness follows from the weight bound \[
 Z_{g,L,K}\le C/L+\frac{C}{A(1+AB)}.
\] The scaled COM mesh has spacing \(O((Lg)^{-1})\), starting at zero on even boxes. In the squared tail term the a priori initial zero cell in the inner coordinate costs mesh spacing, while the remaining inner sum costs O(1/A). Summing the outer envelope \(A^{-2}(\text{mesh spacing}+1/A)\) above a fixed cutoff gives a vanishing tail as the cutoff grows. The squared C/L part, after physical average divided by g\ensuremath{^2}, is O((Lg)\^{}-2). Compact convergence and tightness provide \(P_{\rm pole}^{\rm per}/g^2\to C_2\), the \emph{same} thermodynamic coefficient, along the natural paths. This is an invocation of the previously established pole result with its parity assumptions checked, not a new pole asymptotics theorem.

Combining (12)--(14) therefore yields \[
 \boxed{\displaystyle\frac{P_{\rm diag}^{\rm per}(g,L)}{g^2}
        \longrightarrow C_2\quad
        (L\text{ even},\ g\downarrow0,\ Lg\longrightarrow\infty).}
\]

\section{All integer side lengths without twisting}
\label{sec:all-integer-periodic}
For every integer \(L\ge2\) and \(0<h\le1\), the original free
count satisfies \(Q_h^{\rm per}\asymp h+L^{-2}\) with absolute
constants. For the physical strictly periodic square torus,
\[
 \frac{P_{\rm diag}^{\rm per}(g,L)}{g^2}\longrightarrow C_2
 \qquad(g\downarrow0,\ Lg\longrightarrow\infty)
\]
with no restriction on the arithmetical type of \(L\).
The preceding section treats even \(L\); here we show why no prime
hypothesis is needed on the odd subsequence. This concerns the
infinite-time Cesaro diagonal probability, not its uniform settling time.

\subsection{Odd physical grids and the signed count}
For the original momenta \(k_n=2\pi n/L\), a principal total
momentum \(K=2\pi m/L\) gives the actual relative energy
\(-a_m\cos(k_n-K/2)\), \(a_m=4\cos(K/2)>0\).
At the upper edge the energy is \(+a_m\cos\phi\) with
\(\phi=2\pi[n-(m+L)/2]/L\). This swaps the integer and half-integer
labels relative to the lower edge when \(L\) is odd. Neither seam
is imposed externally. The contact measure is still the ordered
\(L^{-2}\) empirical measure in each two-coordinate fiber.
The only assumption in the odd inverse map
\[
 (m,x,u)=(2c,c+p+q,c+p-q)\pmod L
\]
is that \(2\) is a unit. One can equivalently use the exact
double-cover decomposition of Section~\ref{even-periodic-boxes-at-the-natural-scale};
the four signed laws coincide for odd \(L\), because adding \(L\) to
an original lift permutes the even parity flips and preserves its
signed transfer. There are no collapsed axes. A one-leg zero requires
\(u=x\) or \(u=m-x\pmod L\), with one common solution per \(m\).
Thus the one-leg atom is \(2/L-1/L^2\), independent of factorization.

In the shell proof the origins on input-index scale are
\(kL/4-\sigma\), \(\sigma\in\{0,1/2\}\). On odd grids their
nonzero distances are at least \(1/4\), instead of \(1/2\) on
even grids; exact extrema remain in bounded central blocks.
On the rest of each half-lobe the index progression remains affine
with integer increments, so the equal-secant curvature, inverse
curvature discrepancy costs, and rich-bin summation in the preceding
section apply without change of exponent. The zero-energy and
stationary shells keep their weights \(O(r)\), and the damping cutoff
for three radii is \(L^2r_1r_2r_3\), not a common \(L^2\) cutoff.
Combining all signs in the positive physical norm and including the
exact atom gives \(Q_{L^{-2}}^{\rm per}\lesssim L^{-2}\).
Fourier monotonicity of \(Q_h^{\rm per}/h\) above that scale
and kernel monotonicity below give the upper bound. The one-leg atom
and a partition of the bounded support into \(O(1/h)\) intervals
give the lower order. In particular the bound includes all exact
nonzero-transfer coincidences without classifying them.

\subsection{The native interacting comparison}
Let \(H=Mg/L\) for large fixed \(M\) and
\(r=g^2\min(Lg,g^{-1})\). In a fiber of positive hoppings
\(a\ge b\), the odd momentum distances from the collapsed value are
\[
 d_j=\frac{2\pi}{L}(j+\tfrac12),
 \qquad a_j=4\sin(d_j/2)\asymp (j+\tfrac12)/L .
\]
Each branch has bounded multiplicity. Relative-angle counting in
intervals costs \(O(L^{-1})\) on both native shifts. For deficits
\(u\le b\), discrete integration of the second-angle threshold
against the first-angle grid costs at most
\(C(L^{-1}\sqrt{u/b}+L^{-2})\); globally the error is \(C/L\).
Integration by parts at \(W-s+iH\), \(W=a+b\), gives the
localized error
\[
 C\left(\frac{\sqrt{s/b}}{LH}+\frac{1}{L\sqrt{bH}}
                 +\frac{1}{L^2H}\right).
\]
The outer region \(ab>r\) therefore obeys the deterministic
comparison of Section 20.5: where the real part of the continuum
resolvent is below \(1/(4g)\), the finite Dyson denominator is
bounded away from zero; elsewhere the possible strip has width
\(Cb e^{-c\sqrt{ab}/g}\), and the finite imaginary part is at least
\(c'/\sqrt{ab}\). Thus the good part contributes a constant
times the physical free count \(Q_{2H}^{\rm per}\), with
coincident levels grouped before squaring. The bad part is bounded
by the folded distance-mesh sum of
\(CHa^{-1}(1+ab/g^2)^{-2}\). The inner sum is at most
\(CHa^{-1}(g^2/a+L^{-1})\) and the outer sum is
\(O(H[g^2/\sqrt r+\log(2L)/L])=o(g^2)\).
This does not use a bounded hopping density near its maximum.
The corner \(ab\le r\) uses the continuum nonpole squared time
norm \(Ca^{-1}(1+\log(a/b))\) and the short locality comparison of
Section 19. Comparing each positive odd mesh point with its preceding
half-cell controls the inner log integral, including the first
half-step; the double average is \(O(\sqrt r)\).
The corresponding triangular time norm contributes at most
\(C\sqrt r/L\) for the continuum term. After subtracting the true
finite exterior squared weights using absolute transfer, its
cross term is at most \(Cg\sqrt{\sqrt r/L}\). Both are \(o(g^2)\)
since \(\sqrt r/(Lg^2)\to0\).

For completeness this pole subtraction needs absolute transfer,
not just convergence of a signed sum. On compact scaled hoppings
\(A=a/g,B=b/g\), the continuum positive gap separates the first
and second inverse-power integrands from their singularities;
both native Riemann sums converge uniformly. The finite outer
tail estimates remain relative to the actual discrete top, whose
near-top angle can be \(0\) or \(\pi/L\). To see this, write
\(F=(\Delta+\text{discrete scaled deficit})^{-1}\) with
\(\Delta>0\) above that actual top. Couple grid centers to their
native angular cells. Outside a set of angular measure \(C/L\),
the discrete deficit dominates
\(Y=c[A(1-\cos p)+B(1-\cos q)]\). Choose \(\eta\) from
\(\mathbb E(\eta+Y)^{-1}=1/4\). On the nonexceptional set
with \(Y\ge\eta\), \(F\le2/(\eta+Y)\), so at least half of the
unit mean of \(F\) is carried by the exceptional cells or \(Y<\eta\).
The arcsine integral bounded by
\(C(AB)^{-1/2}\operatorname{arsinh}(C\sqrt{B/\eta})\)
gives \(\eta\lesssim[A(1+AB)^2]^{-1}\) when \(A\ge B\) and
\(A\ge1\). Its one-dimensional limit gives the same formula
with \(B=0\). The mass of \(Y<\eta\) is at most
\(C\sqrt{\eta/A}\); Cauchy--Schwarz thus bounds the physical
contact residue by \(C/L+C/[A(1+AB)]\).
With scaled mesh spacing \(4\pi/(Lg)\), its squared tail outside a
fixed cutoff \(T\) costs
\(O(T^{-2}+[T Lg]^{-1}+(Lg)^{-2})\) after division by \(g^2\).
The continuum-square sum has the same tightness. Compact
convergence plus tightness give absolute transfer of squared
residues; the half-step affects neither the density nor \(C_2\).

The exterior term is therefore \(C_2g^2(1+o(1))\) and the
remaining physical squared contact weight is at most
\(CQ_{2H}^{\rm per}+o(g^2)=o(g^2)\). The even-axis terms
were bounded separately in the preceding section. Mixing odd
and even lengths introduces no new condition.

\section{The finite rectangular average at the natural time scale}
At strictly periodic boundary conditions on the square, let
\(\overline P_{g,L}(T)=T^{-1}\int_0^T P_{g,L}(t)\,dt\).
For every sequence of real \(T>0\), integer \(L\), and positive \(g\)
such that
\[
     g\downarrow0,\qquad Lg\to\infty,\qquad Tg^2\to\infty,
\]
one has \(\overline P_{g,L}(T)/g^2\to C_2\).
No \(T/L\) assumption or shell restriction is imposed.
The infinite-time diagonal theorem alone cannot imply this statement:
distinct spectral levels within \(O(T^{-1})\) need not have dephased.

Let \(A_K(t)=Z_K e^{-itE_{+,K}}+\widehat\nu_K(-t)\) be the
actual finite contact return, where \(\nu_K\) is the positive
nonexterior contact measure with its projector masses grouped.
It has total mass at most one and support in \([-W,W]\),
\(W=a+b\) for sorted native hoppings \(a\ge b\).
The exact physical observable is
\(P_{g,L}(t)=\langle|A_K(t)|^2\rangle_L\), with
\(\langle\cdot\rangle_L=L^{-2}\sum_K\).
With \(h=1/T\) define
\[
 {\cal J}_h(\nu)=\iint W_h(E-E')\,d\nu(E)\,d\nu(E'),
 \qquad W_h(s)=\frac{h^2}{h^2+s^2}.
\]
The Abel identity
\[
 h\int_0^\infty e^{-ht}|\widehat\nu(-t)|^2dt={\cal J}_h(\nu)
\]
and the lower weight \(e^{-1}\) on \([0,T]\) show that the rectangular
nonexterior square mean is at most
\(e\langle{\cal J}_h(\nu_K)\rangle_L\). We bound this positive
pair count in three regions. Put \(H=\max(h,Mg/L)\) for fixed
sufficiently large \(M\), \(R=\min(Lg,g^{-1})\), and \(r=g^2R\).
Then \(H/g^2\to0\), \(r\to0\) and \(\sqrt R/(Lg)\to0\).

\paragraph{Outer positive hoppings \(ab>r\).}
For any \(\nu\) supported in \([-W,W]\), its Poisson transform
\(B_{\nu,H}(E)=\int H[(E-\lambda)^2+H^2]^{-1}\,d\nu(\lambda)\)
obeys
\[
 {\cal J}_h(\nu)\le {\cal J}_{2H}(\nu)
     =\frac{2H}{\pi}\int_{\mathbb R} B_{\nu,H}^2
     \le C H\int_{-W}^{W} B_{\nu,H}^2,\qquad W\ge H.
\]
For the last inequality the near exterior \(E=W+s\), \(0\le s\le2W\),
is dominated by reflecting to \(W-s\), kernel by kernel; use the analogous
reflection on the left. The far tail is at most
\(CH^2\nu(\mathbb R)^2/W^3\), which is bounded by a constant times
the in-band integral because all in-band distances are at most \(2W\).
Use positivity to dominate the truncated transform in band
by the full interacting imaginary part. This step never subtracts a
pole in the complex denominator.

The empirical CDF estimate of the native relative grids in
Section~\ref{sec:all-integer-periodic} holds for every \(H>0\);
at \(E=W-s\) it gives the three terms
\(\sqrt{s/b}/(LH)\), \(1/(L\sqrt{bH})\), and \(1/(L^2H)\).
Globally its error is \(C/(LH)\).
Here \(H/b=o(1)\) uniformly, since \(b\ge r/4\).
As in the previous comparison, on the good region
\(g\Re G_\infty\le1/4\), this error times \(g\) is at most \(C/M\);
the interacting imaginary part is bounded by four times its free
counterpart. On the complementary strip
\(s+H\le C b e^{-cX}\), \(X=\sqrt{ab}/g\ge\sqrt R\), the continuum
imaginary part is at least \(c/\sqrt{ab}\).
Multiplying the CDF error by \(\sqrt{ab}\) gives at most
\[
 C\{M^{-1}Xe^{-cX/2}+\sqrt{a/(MLg)}+\sqrt{ab}/(MLg)\}=o(1).
\]
Increasing \(H\) above \(Mg/L\) improves these error bounds.
This yields the same lower bound for the finite free imaginary part,
hence the full interacting part is at most \(C\sqrt{ab}/g^2\).
Using the free full-line convolution only on the good contribution,
and the actual folded COM bad-band sum on the other, yields
\[
 \langle\mathbf1_{ab>r}{\cal J}_h(\nu_K)\rangle_L
   \le C Q_{2H}^{\rm per}+CH[g+\log(2L)/L]=o(g^2).
\]
Indeed the pre-\(H\) bad-band summand is
\(Ca^{-1}(1+ab/g^2)^{-2}\); summation in the true smaller distance
costs \(Ca^{-1}(g^2/a+L^{-1})\), then summation above
\(a\ge\sqrt r\) costs \(C[g^2/\sqrt r+\log(2L)/L]\).
The full free bound gives \(Q_{2H}^{\rm per}\lesssim H+L^{-2}\).

\paragraph{Positive-hopping corner \(0<ab\le r\).}
Set \(S=\min(T,c_0 L)\) with the fixed short locality constant.
Average the triangular probability densities
\(\tau^{-1}(1-|t|/\tau)_+\) over uniform \(\tau\in[S/2,S]\),
and call the resulting probability measure \(\Gamma_S\).
Its Fourier transform \(K_S\) is nonnegative and dominates
\(cW_{1/S}\). For \(q=S|\omega|\ge8\),
\(\int_{1/2}^1\sin^2(qv/2)\,dv\) is bounded below by a
positive constant, while the squared sinc denominators are
at most \(q^2/4\). On the remaining compact interval the average is
continuous and strictly positive. Since \(S\le T\), positivity
gives \({\cal J}_h(\nu_K)\le C\int|\widehat\nu_K(-t)|^2d\Gamma_S\).
A single triangular window would have zeros and would not suffice.

Full finite and infinite returns on the same fiber agree up to
\(Ce^{-cL}\) on this window: all contact-return power-series
coefficients of order below \(L\) are nonwinding and the rest
satisfy the factorial tail bound. The continuum nonpole
squared time integral is at most \(Ca^{-1}[1+\log(a/b)]\)
by the anisotropic continuum estimate in Section 19.
The original momentum average of this envelope on the corner
is \(O(\sqrt r)\) by the preceding half-cell integral comparison.
As \(\Gamma_S\) has density at most \(2/S\), its squared nonpole
time norm is at most \(q_c=C\sqrt r/S=o(g^2)\).
This follows from
\(\sqrt r/(Sg^2)=\max(\sqrt r/(Tg^2),\sqrt R/(c_0 Lg))\).
If \(S_\infty\) denotes the continuum squared pole mass averaged only
on the corner, then \(S_\infty=O(g^2)\) and the full finite squared norm
there is at most
\((\sqrt{S_\infty}+\sqrt{q_c}+Ce^{-cL})^2\).
Its pole--nonpole cross term under \(\Gamma_S\) is nonnegative
since \(K_S\ge0\). Subtract the actual finite exterior squared mass
on this moving corner; it differs from \(S_\infty\) by \(o(g^2)\)
by absolute pole transfer. This bounds the corner nonexterior
pair count by \(o(g^2)\) without any comparison of finite and
infinite pole frequencies.

\paragraph{Exactly collapsed axes \(ab=0\).}
The doubly collapsed fiber has \(\nu_K=0\).
For one active coordinate with hopping \(a>0\), the
one-dimensional contact projector bound is \(w_K(\lambda)\le C/L\)
throughout the nonexterior band and for either seam. The scalar
rank-one interlacing gives at most one visible nonexterior atom
per free distinct-energy gap, so the count in an interval exceeds
the free distinct-level count there by at most one.
An interval of length \(d\) has cosine preimage of normalized
length at most \(C\min(1,\sqrt{d/a})\) in a bounded number of
components. Counting the true relative shifted grid gives
\(\nu_K(I)\le C[L^{-1}+\min(1,\sqrt{d/a})]\).
Dyadic integration against \(W_h\) therefore bounds this fiber's
pair count by \(C[L^{-1}+\min(1,\sqrt{h/a})]\).
On each axis the active folded COM distances satisfy \(a_j\asymp j/L\)
with bounded multiplicity. Including both axes, the true
momentum average is \(O(L^{-2}+\sqrt h/L)=o(g^2)\).
This controls close distinct levels, not merely the one-dimensional
diagonal projector sum.

The three contributions show that the nonexterior rectangular
square mean is \(o(g^2)\). The exterior rectangular square mean
is exactly \(\langle Z_K^2\rangle_L=C_2g^2+o(g^2)\).
Cauchy--Schwarz bounds the absolute cross term on the original
positive rectangular time and COM measure by \(o(g^2)\).
The theorem follows. It does not determine the limiting profile
at fixed \(Tg^2\), the settling coefficient for changing relative
tolerance, or an instantaneous-time plateau.

\section{The critical rectangular time profile}\label{the-critical-rectangular-time-profile}

Let \(Tg^2\to\tau\in(0,\infty)\), \(g\downarrow0\), and \(Lg\to\infty\), with arbitrary integral \(L\) on the original two-dimensional strictly periodic model. Then its actual rectangular average satisfies \[
 \frac{\overline P_{g,L}(T)}{g^2}\longrightarrow C_2+\frac{I_2}{\tau}.
\] There is no assumption on \(T/L\). \(I_2=\pi\int\rho_0(E,K)^2dE\,dK/(2\pi)^2\) is the thermodynamic free time-primitive constant. The critical-time correction is the limit of the physical time integral of the finite nonexterior squared return. This argument does not give a convergence rate for \(\tau\) tending to zero or an arbitrary shrinking precision goal.

\subsection{Sharp finite free Abel coefficient}\label{sharp-finite-free-abel-coefficient}

Write \(Q_h=Q_h^{\rm per}\) and \(\mu_L\) for the signed one-axis transfer law. The two physical directions factor, and symmetry under swapping the two relative labels gives \[
 Q_h/h=\tfrac12\int_{\mathbb R}e^{-h|t|}|\widehat\mu_L(t)|^2\,dt.
\] The continuum one-axis law \(\mu\) is the limit of the exact native signed transfer law. Its squared Fourier modulus is precisely the continuum momentum average of the two-dimensional squared free return, by the identical one-axis independent-momentum factorization, or by fixed-frequency Riemann convergence of that identity. Thus \(\|\widehat\mu\|_2^2/2=I_2\); in particular \(\mu\) has an \(L^2\) density.

We show that for \textbf{every} \(h\downarrow0\) with \(hL^2\to\infty\), \[
                         Q_h/h\longrightarrow I_2.        \tag{1}
\] This sharp constant requires more than the existing \(O(h+L^{-2})\) bound.

The exact lift splits \(\mu_L\) into four equally weighted parity classes. In each class the factors are independent on their own native grids. Remove the exact zeros (mass \(O(L^{-1})\)) and, in all three factors, magnitudes below a fixed \(\zeta>0\). The omitted small nonzero part has physical \(W_{L^{-2}}\)-norm at most \[
 C L^{-1}[\zeta^{1/12}+L^{-1/24}\log^3(2L)]
\] by the existing weighted shell recombination (use one radius \(O(\zeta)\) and sum the geometric radius powers). The omission even if the cutoff splits a shell is bounded by the full intersecting positive shell. For any finite measure the squared physical kernel norm divided by width is nonincreasing by the Fourier formula. The removed small-factor contribution to \((Q_h/h)^{1/2}\) is therefore \(O(\zeta^{1/12})+o(1)\); the removed zero contribution is \(O(1/(L\sqrt h))=o(1)\). The continuum retained measure tends increasingly to \(\mu\) as \(\zeta\downarrow0\), since trigonometric continuum zeros have measure zero. As a submeasure of \(\mu\), it has an \(L^2\) density converging in \(L^2\) by domination.

For fixed retained sign masks, split into the finitely many factor ranges used in the shell lemma. Each restricted positive log-magnitude measure \(\sigma_L\) has Fourier modulus \(\prod_{i=1}^3|S_{B_i}(t)|\), where \(S_{B_i}\) is the grid-normalized finite trigonometric log sum with actual class weights. The factor 8 contributes only a phase in log space. Exact or partially cut boundary intervals are harmless here: choose the original dyadic masks from the shell partition down to a fixed dyadic cutoff, whose nonzero endpoint has zero continuum measure. All the radii \(r_i>0\) in this fixed finite sum are constants.

Choose a nonnegative smooth compactly supported density \(\kappa\) of integral one on \([-1,1]\) and mollify in the log coordinate by \(\kappa_{\eta h}\), for fixed \(\eta>0\). Then \(\sigma_L*\kappa_{\eta h}\) converges strongly in \(L^2\) to the continuum log density. Here are the required Fourier bounds using the weighted shell bounds of Section\textasciitilde26 and their product estimates, with \(N=L\). * At fixed frequencies use ordinary Riemann sums on the actual shifted grids; the multiplier tends to one. On \(A\le |t|\le L\) each factor is \(O(t^{-1/2})\), so the squared product tail is \(O(A^{-2})\). * On \(L\le |t|\le L^{7/4}\) the dyadic integral of the squared product is at most \(C(r_1r_2r_3)L^{-1/12}\) in sum, from two third-derivative factors and the remaining second moment, including the logarithmic terms from the product-shell estimates. The mollifier is bounded by one and costs no power here. * On a dyadic interval of size \(U\ge L^{7/4}\), the squared-product integral is at most \(C r_1(r_2r_3)^{7/8}(U/L^2)^{1/3}\max(1,U/L^2)\). Multiply by \(C_{\eta,m}(1+hU)^{-m}\), with \(m\ge4\), by smoothness of \(\kappa\). Since \(U/L^2=(hU)/(hL^2)\), its dyadic sum is at most \(C_{\eta,m}(hL^2)^{-1/3}\sum_{\mathrm{dyadic}}(hU)^{1/3}(1+hU)^{1-m}=o(1)\). The geometric sum is bounded independently of the starting scale, including when \(hL^{7/4}\) is small. These bounds give strong Fourier \(L^2\) convergence by first increasing \(A\), with the continuum tail bounded by the same local limits. No upper bound on \(hL^2\) or relative rate is used.

Push the mollified densities forward by \(u\mapsto \pm e^u\). The Jacobian and inverse Jacobian are bounded on their fixed retained supports, and the signs are preserved, so their finite sum with parity weights converges strongly in physical \(L^2\) to the retained continuum density \(f_\zeta\). For those smoothed physical measures, convolution with \(W_h/h\) has \(L^1\) norm \(\pi\) and is an approximate identity. Their normalized physical pair count tends to \(\pi\|f_\zeta\|_2^2\). To return to the exact finite atoms, couple each log atom to its mollified displacement \(\le\eta h\). The physical energy displacement is at most \(C\eta h\), uniformly on the entire bounded retained support, even for different signs or classes. For the true physical Cauchy kernel \(|(\log W_h)'|\le1/h\); thus for each pair the displaced weight lies between \(e^{-C'\eta}\) and \(e^{C'\eta}\) times its original weight. Positivity retains this estimate after integrating every pair. This is a comparison at the physical scale, not an assumed nonlinear invariance of log-space energies. First take the limit in \(h,L\), then \(\eta\downarrow0\) and \(\zeta\downarrow0\). The omitted-part norm estimates and continuum convergence complete (1).

\subsection{Sharp upper interacting Abel coefficient}\label{sharp-upper-interacting-abel-coefficient}

Fix \(s>0\) and \(H=sg^2/2\). Then \(HL^2\to\infty\) and \(LH/g\to\infty\) on every stipulated size path. Let \(B_{0,L,H}(E,K)\) be the physical free Poisson imaginary field. Represent the COM grid by its original equal-weight cells in continuous momentum. This field converges weakly in \(L^2(dE\,d\mu(K))\) to \(\pi\rho_0(E,K)\): for smooth compact tests the Poisson convolution is an approximate identity, and both native relative shifted grids and COM grid converge by Riemann sums for the resulting continuous test of the free symbol. Norms converge by the exact convolution formula \(\pi^{-1}\|B_{0,L,H}\|_2^2=Q_{2H}/(2H)\) and (1). Thus weak convergence is strong. In particular its energy on in-band strips within any small fixed width \(d\) of the true sampled upper or lower edge tends uniformly to zero as \(d\downarrow0\), since the limiting graphs have product measure zero. The continuous edge is Lipschitz in \(K\), so replacing it by the sampled edge changes the strip width only by \(O(1/L)\).

Use the preceding time-average partition \(r=g^2\min(Lg,g^{-1})\). The positive-hopping corner bound on \({\cal J}_{2H}\) survives unchanged, since \(\sqrt r/[Sg^2]\to0\) for \(S=\min((2H)^{-1},c_0 L)\) even at fixed \(s\). This is \(O_s(\sqrt r+\sqrt R/(Lg))=o(1)\), \(R=r/g^2\). Exact collapsed axes contribute \(O(\sqrt H/L+L^{-2})=o(g^2)\). On the outer band \(ab>r\), the preceding free CDF error and real logarithmic bound hold at \(H\), since \(H\ge Mg/L\) eventually and \(H/b=o(1)\). Replace the previous good-region definition by \(g\Re G_\infty\le\epsilon\), fixed \(0<\epsilon<1/4\). Then on good energies the full imaginary part is at most \((1-\epsilon-o(1))^{-2}B_{0,L,H}\), also dominating the truncated nonexterior field \(B_{\nu,H}\) by positivity. On its complement the logarithmic upper bound forces \(s_E+H\le C_\epsilon b\exp[-c_\epsilon\sqrt{ab}/g]\) for upper-edge deficit \(s_E\ge0\); the imaginary lower bound and empirical error remain as before for each fixed \(\epsilon\). Consequently the squared interacting imaginary field on the bad in-band part, averaged over physical momenta, is \(O_\epsilon(g+\log(2L)/L)=o(1)\) by the deterministic bad-band mesh ledger before multiplying by \(H\).

To preserve the sharp coefficient, do not apply the coarse factor in the full-line tail lemma everywhere. With \(\nu\) supported on the exact in-band interval \([-W,W]\), on \(W\ge d>0\) the near exterior strip of width \(d\) reflects to the in-band edge strip of width \(d\) for each positive kernel. Where \(W<d\), the coarse tail lemma applies with \(H<W\) on the outer region for large \(L\); its full band lies in an edge strip of width \(2d\). The remaining far tails on \(W\ge d\) contribute \(O(H^2/d^3)\) after integrating the bound \(B_{\nu,H}(W+t)\le H/t^2\) for \(t\ge d\). The contribution from all the reflected or small-band strips tends to zero when \(d\downarrow0\), by the uniform integrated bad-region \(o(1)\) and the strong free \(L^2\) convergence. This controls only the supported nonexterior Poisson field outside the band, not the full pole through a Dyson bound there.

With \(N_L(t)=\langle|\widehat\nu_K(-t)|^2\rangle_L\) and \(\nu_K\) the true finite nonexterior measure, the exact Abel identity and Poisson norm give \[
 \int_0^\infty e^{-sg^2t}N_L(t)\,dt
   =\frac{\langle{\cal J}_{2H}(\nu_K)\rangle_L}{2H}
   =\pi^{-1}\|B_{\nu,H}\|_2^2 .
\] For the outer in-band norm, take the limsup with \(\epsilon\) fixed and use the good-part factor squared, \((1-\epsilon)^{-4}\), and (1) for the integrated free norm. The other physical regions and near/far outside-band contributions are as above. Take \(d\downarrow0\) and \(\epsilon\downarrow0\) to get sharp limsup \(\le I_2\) for every fixed \(s>0\).

\subsection{Rectangular time, signed cross term, and scope}\label{rectangular-time-signed-cross-term-and-scope}

For lower bounds on \(\int_0^T N_L\), retain any fixed real-time interval \([0,A]\). Fixed-time finite return converges uniformly to free infinite return via the short path expansion, bounded Duhamel error \(O(Ag)\), and COM Riemann convergence; the exterior component norm tends to zero. Thus the liminf of the rectangular primitive is at least the free primitive up to \(A\), and \(A\to\infty\) gives \(I_2\). Conversely its limsup is bounded by \(e^{s\tau}I_2\) from the Abel estimate; take \(s\downarrow0\). No signed Cauchy-kernel comparison of rectangular Fourier transforms is used.

The pole--rest cross integral is \(o(1)\) after time integration, not just bounded. On the positive-hopping corner the nonexterior square integral to \(T\) is \(o(1)\), by the averaged triangular bound with \(S=\min(T,c_0L)\) and the normalized rectangular Abel comparison at \(1/T\), valid for \(Tg^2\to\tau>0\) as above. On the collapsed axes the same \(o(1)\) bound follows from the finite-window bound. Their exterior square norm over time is bounded, \(T\langle Z_K^2\rangle_L=O(1)\). On the outer region \(ab>g^2R\), the exterior squared mass is \(o(g^2)\) because the scaled product is \(AB>R\to\infty\) and the known absolute pole transfer and squared-residue mesh tightness apply; its time-square norm is \(o(1)\), while the total nonexterior time-square norm is \(O(1)\) by the sharp Abel bound. Cauchy--Schwarz on each region therefore yields \(o(1)\) interference. Adding the pole \(T\langle Z_K^2\rangle_L\to \tau C_2\) proves the result.

This also implies the original square-torus relative tolerance settling scale \(T_*\sim I_2/(\delta C_2 g^2)\) for any fixed \(0<\delta\le1/2\), and uniformly on compact subintervals of that tolerance range, by combining the just-proved critical profile with the late regime of the preceding section. Indeed any proposed \(T\) above \((1+\varepsilon)I_2/(\delta C_2 g^2)\) either has a finite scaled time subsequence, where the normalized error tends to \(I_2/(Tg^2)\), or a divergent scaled time subsequence, where it tends to zero. At the lower test time \((1-\varepsilon)I_2/(\delta C_2 g^2)\) the tolerance fails for large \(L\). This argument does not cover \(\delta\to0\).

\section{The earlier scale exposed by delayed time windows}

An average starting at the preparation time contains a persistent
contribution from the initial free transient. Its settling time
of order \(g^{-2}\) need not be the equilibration scale of an
observation made later. Here we use the same isolated pair,
contact measurement and momentum average, changing only the
time interval over which the measurement is averaged. Put
\(\ell_g=\log(1/g)\) (natural logarithm),
\(c_{\rm tr}=1/(4\pi^4)\), and keep the infinite \emph{square}
lattice first.

\textbf{Theorem.}
For every fixed \(0<u<v<\infty\), the normalized instantaneous
probabilities have the following strong averaged profile:
\[
 \int_u^v\left|
    \frac{P_g(z\ell_g/g)}{g^2}
            -C_2-\frac{c_{\rm tr}}{z^2}\right|\,dz
                         \longrightarrow 0.                 \tag{DW1}
\]
For any sequence \(t g/\ell_g\to z>0\), the pointwise
liminf of \(P_g(t)/g^2\) is at least \(C_2+c_{\rm tr}/z^2\).
The theorem does not assert convergence at every such
instantaneous time. In particular,
\[
 \frac{1}{(v-u)\ell_g/g}\int_{u\ell_g/g}^{v\ell_g/g}
                 \frac{P_g(t)}{g^2}\,dt
       \longrightarrow C_2+\frac{c_{\rm tr}}{uv}.            \tag{DW2}
\]
All three assertions also hold for a strictly periodic finite
square of arbitrary integer side lengths on the size paths
\(Lg/\ell_g\to\infty\).
For the infinite square, let
\[
 W_g(T)=\frac1T\int_T^{2T}P_g(t)\,dt,\quad
 T_{\rm late}=\inf\{T_0: |W_g(T)-p_g|\le\delta p_g\
                         \text{ for every }T\ge T_0\}.
\]
For every fixed \(0<\delta\le1/2\),
\[
 T_{\rm late}\sim
   \frac{\ell_g}{g}\sqrt{\frac{c_{\rm tr}}{2C_2\delta}}.
                                                               \tag{DW3}
\]
Uniformity for shrinking \(\delta\), pointwise upper convergence,
or an all-later-time assertion for the finite torus at this
shorter scale is not claimed.

\subsection{Uniform perturbative amplitude outside a moving corner}

For scaled hopping vectors \(A=a/g,B=b/g\) and scaled
time \(s=gt\) let \(U(s;A,B)\) be the actual contact amplitude
at coupling one. The free amplitude
\(U_0(s;A,B)=J_0(As)J_0(Bs)\).
By the elementary rank-one Duhamel identity,
\[
 U=U_0-i(U_0*U),\qquad
 f(s)=[(1+As)(1+Bs)]^{-1/2},\qquad |U_0|\le C f ,
\]
where the convolution is on the positive time axis.
The Bessel bound and expansion used here follow from the
large-argument expansion of \(J_0\)
(\href{https://dlmf.nist.gov/10.17}{DLMF Sec.~10.17}).
For \(0\le y\le s/2\), \(f(s-y)\le2f(s)\);
the symmetric half has the same estimate with variables
exchanged. Thus \((f*f)(s)\le4f(s)\int_0^s f(y)dy\).
On any finite time horizon \(s_0\) where
\(4C\int_0^{s_0} f\le1/2\), this proves by the weighted
supremum norm that
\[
 |U|\le 2C f,\qquad |U-U_0|\le
             8 C^2 f\int_0^{s_0} f .                       \tag{DW4}
\]
The norm is finite before taking the estimate, since \(f>0\)
and the true unitary matrix coefficient is bounded.

For \(A\ge B>0\) we have both elementary bounds
\[
 \int_0^{s_0} f\le2\sqrt{s_0/A},\qquad
 \int_0^{s_0} f\le
 \frac{1+\log_+(s_0\sqrt{AB})}{\sqrt{AB}}.
\]
The latter splits \(f\le\min(1,1/(y\sqrt{AB}))\)
at \(y=1/\sqrt{AB}\).
For a large parameter \(R\) use the horizon \(s_0=vR\) and
define a symmetric moving inner region \(\mathcal I_R\) by
\[
 \max(A,B)\le M R,\qquad AB\le K\log^2(2+R).
\]
Choose \(M\) sufficiently large depending on \(v,C\), and
then \(K\) sufficiently large depending on \(M,v,C\).
Outside this region the first bound applies if
\(\max(A,B)>MR\); otherwise the second bound applies since
\(\sqrt{AB}\le MR\) and its numerator is \(O(\log(2+R))\).
Both imply the DW4 smallness condition for all sufficiently
large \(R\). There is no Born assumption inside the moving
region or in a binding fiber.

At the critical scale \(R=\ell_g\), fix \(0<e<1\) and
take the physical core of the outer momentum region
\(a,b\ge g^{1-e}\). In scaled units this gives
\(\sqrt{AB}\ge g^{-e}\), so throughout that core
\(\int_0^{vR}f=O(g^e\ell_g)=o(1)\).
It lies outside \(\mathcal I_R\) eventually.
Equation (DW4) therefore approximates the actual amplitude
by the free one with uniform error \(o(f)\) on this core.

\subsection{The sharp outer probability coefficient}

Let \(w(a)=2/(\pi\sqrt{16-a^2})\), \(0<a<4\), be the true
one-axis hopping probability density, so \(w(0)=1/(2\pi)\).
From \(J_0(x)^2=(1+\sin(2x))/(\pi x)+O(x^{-2})\)
at positive large \(x\), uniformly for \(z\in[u,v]\),
\(t=z\ell_g/g\),
\[
 \int_{g^{1-e}}^4 J_0(at)^2 w(a)\,da
       \sim \frac{(1-e)\ell_g}{2\pi^2t}.                    \tag{DW5}
\]
Indeed, split at a fixed small \(a_0>0\);
above \(a_0\) the integral is \(O(t^{-1})\) because
\(w(a)/a\) is integrable there. Below \(a_0\),
\(w(a)=w(0)+O(a^2)\) costs only \(O(t^{-1})\)
in the nonoscillatory term. Integration by parts bounds
the oscillating term there by \(O(1/(t^2g^{1-e}))\)
using the smooth weight and its derivative; the Bessel remainder
has the same bound, which is \(o(t^{-1})\) since
\(tg^{1-e}\to\infty\). This proves (DW5).

The axes are independent. Equation (DW4) and the bound
\(\int_0^4 w(a)/(1+at)\,da=O((1+\log(1+t))/t)\)
show that replacing the interacting squared amplitude by
the free squared amplitude on the core changes its integral
by \(o(g^2)\), uniformly on the compact time-ratio interval.
The latter bound follows by splitting the integral at \(a=2\),
using bounded density below and integrable density above.
The leading core coefficient is therefore
\((1-e)^2 c_{\rm tr}/z^2\).

The remainder of the outer region has at least one physical
hopping below \(g^{1-e}\). Its true amplitude is still bounded
by \(2Cf\) by (DW4), and
\[
 \int_0^{g^{1-e}}\frac{w(a)}{1+at}\,da
 \le C\frac{\log(1+tg^{1-e})}{t}
 \le C\frac{e\ell_g+O_{u,v}(\log\ell_g)}{t}.
\]
Multiplying by the full one-axis integral and summing the
two possibilities costs \(O(e g^2)+o(g^2)\).
First take \(g\downarrow0\) and then \(e\downarrow0\).
The entire outer contribution divided by \(g^2\) consequently
converges uniformly to \(c_{\rm tr}/z^2\) on \([u,v]\).
This argument used no perturbative assumption in the discarded
inner fibers.

\subsection{Inner continuum suppression in the full time window}

In the actual inner region \(\mathcal I_R\) with \(R=\ell_g\),
the two momentum densities in scaled coordinates,
\(g^2w(gA)w(gB)\), are bounded by a constant times \(g^2\).
The exterior squared mass of this region divided by \(g^2\)
converges to \(C_2\): the region eventually contains
every fixed compact positive box in scaled hopping space,
and the already proved total mass has the same coefficient
with an integrable tight majorant. This holds at every time
for the pole-square term.

Use the actual coupling-one continuous contact density,
not the free density, in the preceding uniform two-dimensional
Poisson/Plancherel estimate. It gives
\(\int_0^\infty|U_{\rm ac}(q;A,B)|^2dq\le C/\sqrt{AB}\)
on every positive fiber, including arbitrary aspect ratio.
Hence for \(R\to\infty\)
\[
 \begin{split}
 \int_{\mathcal I_R}\frac{dA\,dB}{\sqrt{AB}}
 &\le 2\int_0^{MR}\int_0^{\min(A,K\log^2(2+R)/A)}
                      \frac{dB\,dA}{\sqrt{AB}}\\
 & = O(\log^2(2+R)).
 \end{split}
\]
The equality of orders used in the upper estimate follows by
splitting the outer integral at
\(\sqrt K\log(2+R)\); the two terms are
\(O(\log(2+R))\) and \(O(\log(2+R)\log(2+R))\).
The omitted axes have zero Haar measure.
With \(q=zR\), the integrated inner nonexterior squared
probability divided by \(g^2\) on \([u,v]\) is thus
\(O(\log^2(2+R)/R)=o(1)\).
The integral of the absolute pole--continuum interference,
after the same normalization, is \(o(1)\) by Cauchy--Schwarz
in the actual combined momentum and scaled-time measures:
the inner pole integrated square is bounded and the
continuous square tends to zero. This is an \(L^1\) estimate
on the actual probabilities, not pointwise decay of the
inner continuum. The outer uniform limit with this inner
result proves (DW1), and integration gives (DW2).

For the pointwise liminf, use only fixed compact positive
scaled boxes contained in the inner region; the exact
coupling-one amplitudes there have the pointwise squared limit
\(Z_1(A,B)^2\) by the absolutely continuous part and
Riemann--Lebesgue. Their bounded unitary amplitudes and
the uniformly bounded momentum Jacobians give convergence
of the box integral as \(gt\to\infty\).
Retain the outer core in addition (disjoint for small \(g\));
it has the limit from (DW5). Increase the compact boxes to
the positive quadrant and let \(e\downarrow0\).
Positivity of the full probabilities proves the asserted liminf.

\subsection{Late settling and finite-volume scope}

We additionally prove for the infinite square
\(W_g(T)/g^2\to C_2\) whenever \(R=gT\to\infty\) with
\(R/\ell_g\to\infty\).
First suppose \(gR=g^2T\to0\).
Use the same inner/outer partition with horizon \(s_0=2R\).
In the inner region \(gA,gB\le MgR=o(1)\) so the density
is uniformly bounded; the above Plancherel estimate
and pole tightness give the inner average \(C_2+o(1)\)
over \(q/R\in[1,2]\).
Outside, (DW4) bounds the scaled averaged probability by
\[
 C g^{-2}\left(\frac{1+\log(1+T)}{T}\right)^2
 =C\left(\frac{1+\log(1+R/g)}{R}\right)^2=o(1).
\]
If instead \(g^2T\) is bounded below along a subsequence,
the earlier joint \(L^2\) convergence of the infinite-volume
nonexterior amplitudes to the free ones implies
\(\int_T^{2T}\langle |A_g(t,K)|^2\rangle dt=o(1)\)
as \(g\downarrow0,T\to\infty\): use the \(L^2\) norm
of their difference and the integrable free tail.
After division by \(Tg^2\), this is \(o(1)\), and
Cauchy--Schwarz controls the averaged interference.
The plateau coefficient holds in both cases.
The subsequence principle gives the asserted general supercritical limit.

For \(T=z\ell_g/g\), (DW2) with endpoints \(z,2z\)
gives a positive excess \(c_{\rm tr}/(2z^2)\)
over the limiting plateau. Taking
\(z=(1-\epsilon)\sqrt{c_{\rm tr}/(2C_2\delta)}\)
excludes earlier all-later-times settling. A contrary sequence
at times above \((1+\epsilon)(\ell_g/g)
\sqrt{c_{\rm tr}/(2C_2\delta)}\) has either a finite positive
scaled subsequential time ratio, contradicting (DW2), or a
divergent ratio, contradicting the supercritical limit.
This proves (DW3) at fixed positive tolerance.

Finally the actual two-particle torus probability agrees with
the infinite one up to \(o(g^2)\), uniformly on these compact
critical time-ratio intervals, if \(L g/\ell_g\to\infty\).
Here is a direct no-winding justification without assuming
a continuum sampling of oscillatory COM data.
Both full two-particle Hamiltonians have uniformly bounded
operator norm \(C\) at small \(g\) and are nearest-neighbor
in each particle coordinate except for the diagonal interaction.
Truncate the unitary power series at order
\(m=\lfloor L/3\rfloor\). Acting on the common-site initial
pair, the polynomial state is supported on configurations
with sum of the two particle graph distances at most \(m\).
Lift this ball into the infinite lattice; all terms of the
polynomial act identically there, and the equality of the
particle positions on the torus is equivalent to their
literal equality in the lift (their coordinate difference
has magnitude at most \(m<L\)).
The norms of the two truncated contact projections are
therefore equal. Each state approximation error is at most
\(e^{Ct}(Ct)^{m+1}/(m+1)!\).
Since \(t/L\to0\) uniformly on these intervals, this error is
exponentially small in \(L\), in particular \(o(g^2)\).
The claim follows by the difference-of-squares bound for
projected unitary vectors. It does not use a boundary twist
or a pointwise finite-momentum spectral decay assertion.

The original mean starting at time zero thus reaches its
plateau on the \(g^{-2}\) scale, whereas a delayed rectangular
window of fixed time ratio equilibrates on
\(g^{-1}\log(1/g)\) in the infinite square.
This distinction is between two explicitly specified
measurement schedules, not a pointwise assertion or a
result for the simple cubic lattice.

\section{Delayed-window profile at finite winding ratios}
We now remove the divergence condition on $Lg/\ell_g$ from
the strong averaged delayed-window profile, allowing a finite
positive ratio. This is not a no-winding approximation for the
whole physical state. The large-hopping winding contributions
are controlled in their actual averaged norm, including turning
points of the discrete free propagators.

\textbf{Theorem.}
Let $g\downarrow0$, $L$ be arbitrary integer periodic side
lengths, $\ell_g=\log(1/g)$, and suppose
$\liminf Lg/\ell_g>0$. For every fixed $0<u<v<\infty$,
\[
 \int_u^v\left|
     g^{-2}P_{g,L}(z\ell_g/g)-C_2-\frac{1}{4\pi^4z^2}
            \right|\,dz\longrightarrow0.                  \tag{FW1}
\]
In particular the delayed-window mean of (DW2) holds on these
paths. No random phase, restriction on parity or primality,
finite-volume all-later-time claim or pointwise finite-winding
limit is implied. The case $Lg/\ell_g\to0$ is not established.

\subsection*{High hopping: integrated winding error}
Write $T=\ell_g/g$. By the preceding no-winding theorem
and the subsequence principle, it suffices to consider
$L/T$ in a fixed compact subset of $(0,\infty)$.
A native one-axis relative propagator at hopping $a$ is
\[
 V_a(t)=L^{-1}\sum_{n=0}^{L-1}
       e^{iat\cos(2\pi(n+\sigma)/L)},\qquad \sigma\in\{0,1/2\}.
\]
The seam is the actual momentum-dependent shift. The free
two-axis return is $U_0^L=V_aV_b$. The actual rank-one
return satisfies $U^L=U_0^L-ig(U_0^L*U^L)$.

Choose fixed $\eta>0$ sufficiently small that for every
$a\le\eta$ and $0\le t\le vT$ the low-hopping relative
one-axis power series of order below $L$ gives the infinite
return $J_0(at)$, with exponential factorial remainder.
For $a,b\le\eta$ the same statement holds for the full
rank-one two-axis return with coupling $g$: a polynomial
matrix coefficient at the origin of degree less than $L$
cannot wind the relative torus; the diagonal interaction
does not change this fact. The norm of the fiber Hamiltonian
is at most $a+b+g$, so choose $\eta$ with
$vT(2\eta+g)/L$ sufficiently small for the factorial estimate.
Both comparisons have error $O(e^{-cL})$, uniformly
in the allowed shifts. Similarly, for all hoppings the free
one-axis approximation is valid on $0\le t\le c_0L$
with $c_0>0$ a fixed sufficiently small constant.

Here are the estimates needed on high hoppings $a\ge\eta$.
On $c_0L\le t\le vT$, their propagators satisfy
$|V_a(t)|\le C L^{-1/3}$.
Moreover,
\[
 \left(\int_u^v |V_a(zT)|^4 dz\right)^{1/2}
          \le C\frac{\sqrt{\log(2L)}}{L},
          \qquad a\ge\eta .                               \tag{FW2}
\]
The estimates are uniform on native grids, not an
approximation by an equidistributed phase.

For clarity, the Fourier--Bessel expansion (\href{https://dlmf.nist.gov/10.12}{DLMF Sec.~10.12}) gives a sum of
$J_{jL}(at)$ with unit-modulus coefficients. At the stated
time bounds, only finitely many $|j|\le J$ (depending on
the ratio bounds) need be retained. The remainder is
exponentially small, for example by the Bessel power series
and the factorial bound
$|J_n(x)|\le (x/2)^n e^{x^2/(4(n+1))}/n!$ for positive integer
$n$, choosing $J$ sufficiently large. For $x$ comparable to
$L$, $J_0(x)$ is $O(L^{-1/2})$. For $n=|j|L>0$ the
oscillatory representation (\href{https://dlmf.nist.gov/10.9}{DLMF Sec.~10.9})
$(2\pi)^{-1}\int_{-\pi}^\pi e^{i(n\theta-x\sin\theta)}d\theta$
yields the uniform estimates
\[
 |J_n(x)|\le C L^{-1/3},\quad
 \begin{cases}
 C/(n-x),&x<n-L^{1/3},\\
 C(x^2-n^2)^{-1/4},&x>n+L^{1/3}.
 \end{cases}
\]
The first bound follows by the second- or third-derivative
van der Corput bound on a fixed partition of the circle
on which $|\sin\theta|$ or $|\cos\theta|$ is bounded below.
Below the turning range the first derivative is monotone
on each half-circle and has magnitude at least $n-x$.
Above that range the stationary point in a half-circle is
at $\theta_0=\arccos(n/x)$. In
$[\theta_0/2,3\theta_0/2]$ the second derivative is at least
$c\sqrt{x^2-n^2}$; outside it the first derivative is
bounded below by $c(x-n)$ on the two monotone pieces.
Since $x-n\ge L^{1/3}$ the latter bound is no larger
than a constant times $(x^2-n^2)^{-1/4}$. Reflect the
other half-circle. The fourth-power integral in $x$ over
a range comparable to $L$ is consequently
$O(L^{-1})$ at and below the turning layer and
$O(L^{-1}\log L)$ above it. Changing variable $x=azT$
costs a factor $O(L^{-1})$, and summing the bounded
number of terms proves (FW2).

Use normalized one-axis native COM averages. On high
hoppings, Minkowski and (FW2) bound the $L^2([u,v])$ norm
of the averaged $|V_a|^2$ by $C\sqrt{\log L}/L$.
On low hoppings, $|V_b(t)|\le C(1+bt)^{-1/2}+O(e^{-cL})$.
The actual one-axis grid has bounded multiplicity, a
possible zero site, and positive low values comparable
to $(j+\sigma')/L$ with $\sigma'=0$ or $1/2$.
It follows that the low averaged squared amplitude is
uniformly $O(\log(2L)/L)$ on $[u,v]$.
The physical COM average of the squared free return
factorizes. Cauchy--Schwarz in time gives
\[
 \int_u^v\langle\mathbf1_{\max(a,b)\ge\eta}
                  |U_0^L(zT)|^2\rangle_L dz
       \le C\frac{\log^{3/2}(2L)}{L^2}=o(g^2).            \tag{FW3}
\]
This bound suffices even when a turning time coincides
with a maximum COM hopping and a pointwise estimate
would be too large.

We must bound the interaction correction on the same
region, without assuming the free delay window controls
all earlier times. For a fixed fiber with $a\ge\eta$,
put $I_1=\int_0^{vT}|U_0^L|dt$ and
$I_2=\int_0^{vT}|U_0^L|^2dt$.
If $b\ge\eta$, the early no-winding estimates give
$I_1=O(\log L)$, $I_2=O(1)$ on $[0,c_0L]$, and the
late $L^{-2/3}$ product bound contributes
$O(L^{1/3})$ and $O(L^{-1/3})$ respectively.
If $b\le\eta$, the early product bound gives
$I_1^2\le CL\log^2(2L)/(1+bL)$
(use separately $bL\le1$ and $bL>1$),
$I_2\le C\log(2L)$.
The late product bound is
$CL^{-1/3}(1+bL)^{-1/2}$ and therefore
\[
 I_1^2\le C\frac{L(\log^2(2L)+L^{1/3})}{1+bL},
 \qquad
 I_2\le C\left[\log(2L)+\frac{L^{1/3}}{1+bL}\right].
\]
The exponentially small early and low-axis errors are
absorbed by these bounds. In particular $g I_1=o(1)$
uniformly on the high-hopping region, since
$g=O(\log L/L)$ there. The actual Duhamel equation,
Young's convolution inequality on $[0,vT]$ and absorption
give
$\|U^L-U_0^L\|_2^2\le C g^2 I_1^2 I_2$ on that interval.
The native low-$b$ mesh averages of
$(1+bL)^{-1}$ and $(1+bL)^{-2}$ are respectively
$O(\log L/L)$ and $O(1/L)$ including any zero cell.
Combining the displayed bounds and the high-high case gives
$T^{-1}\langle\mathbf1_{\max(a,b)\ge\eta}I_1^2 I_2\rangle_L=o(1)$.
Together with (FW3), the high-hopping interacting
contribution to (FW1) has integral $o(1)$.

\subsection*{Low hopping on the actual COM mesh}
On $a,b\le\eta$ we can therefore work with the infinite
relative-fiber amplitudes sampled at the actual COM
momenta, by the low-hopping factorial comparison.
Use the moving inner region $\mathcal I_R$ and the
outer Volterra bound (DW4) with $R=\ell_g$.
For fixed $0<e<1$ the core $g^{1-e}\le a,b\le\eta$
is outside the inner region and the DW4 relative
error in the free envelope is $o(1)$ uniformly.
The mesh analogue of the core asymptotic is strong,
not pointwise. On a single axis write
\[
 q_e(z)=L^{-1}\sum_{g^{1-e}\le a_j\le\eta}
                      J_0(a_j zT)^2 .
\]
Multiplicity is at most two; on each folded low branch
$|a_j-a_k|\ge c|j-k|/L$ and $La_j\asymp j+\sigma'$.
The nonoscillatory sum of $1/(La_j)$ is
$(1-e)\ell_g/(2\pi)+O(1)+o(\ell_g)$
(the near-zero density is $1/(2\pi)$, and the mesh
is negligible relative to the core cutoff). The Bessel
squared asymptotic gives
$t q_e(z)$ equal to this sum divided by $\pi$,
plus the oscillatory sum with the same weights and
an error $O(1/(t g^{1-e}))=o(1)$.
On either folded branch the time-Gram entries for
$e^{2ia_j zT}$ are bounded by
$C\min(1,1/|j-k|)$, since $T/L$ is bounded below.
The row-sum bound is $O(\log L)$. The squared weights
sum to $O(1/(Lg^{1-e}))$.
Thus the oscillatory sum has squared $L^2([u,v])$
norm $O(\log L/(Lg^{1-e}))=o(1)$.
Bound each branch separately, so no cancellation between
opposite folds or seam assumptions are needed.
It follows that $tq_e(z)/\ell_g\to(1-e)/(2\pi^2)$
in $L^2([u,v])$. The two directions factor, so the
normalized free core squared probability tends in $L^1$
to $(1-e)^2/(4\pi^4 z^2)$.
The DW4 correction changes this integrated result by $o(1)$:
the mesh average of the squared envelope is $O(g^2)$
on the entire low rectangle. On the outer region outside
this core, at least one hopping lies below $g^{1-e}$.
The mesh sum of $(1+at)^{-1}$ over this interval
is at most $C/L+C(1+\log(1+t g^{1-e}))/t$,
including the possible exact zero. Multiplying by the
full one-axis envelope and using (DW4) shows that
its normalized contribution is $O(e)+o(1)$ in $L^1$.

For the inner positive hoppings, the scaled folded mesh
has step comparable to $h=1/(Lg)$ and positive first
step comparable to $h$, with bounded multiplicity.
The half-cell comparison for decreasing weights gives
\[
 h^2\sum_{\substack{0<A,B\le MR,\;AB\le K\log^2(2+R)}}
                      (AB)^{-1/2}=O(\log^2(2+R)).
\]
Indeed each positive point can use a preceding half-cell
of comparable size in physical scaled distances;
the union lies in a constant enlargement of the
same product-restricted quadrant, whose integral is the
one estimated in (DW1). The existing true continuum
nonpole Plancherel bound $C/\sqrt{AB}$ therefore contributes
$O(g^2\log^2(2+R)/R)=o(g^2)$ to the integrated
inner square mean. Collapsed axes require a separate
bound: with one active scaled hopping $B>0$ the
coupling-one nonpole density on $[-B,B]$ is
$\sqrt{B^2-E^2}/[\pi(1+B^2-E^2)]$ by the exact
one-dimensional rank-one resolvent. It is bounded by
$1/(2\pi)$ and has mass at most one, so its $L^2$
norm and hence squared time integral are bounded uniformly.
There are $O(LgR+1)$ such inner COM sites on either
axis, and the time rescaling divides by $R$.
Their inner nonpole integrated square is consequently
$O(g/L+1/(L^2 R))=o(g^2)$.
The flat fiber has only the exterior pole.

Finally absolute pole transfer (A23) holds on all these
native integer paths since $Lg\to\infty$.
The sampled exterior squared weights divided by $g^2$
are tight on the scaled quadrant, converge to $C_2$,
and every fixed positive scaled compact box eventually
lies in the moving inner region. The inner pole square
therefore supplies the constant $C_2$; pole--continuum
interference tends to zero in integrated absolute value
by Cauchy--Schwarz on actual COM and time measures.
Combining with the core, discarding the high-hopping
region by the previous estimates, and letting $e\downarrow0$
proves (FW1).

\section{The delayed window at the natural finite-volume scale}
The positive lower bound on the winding ratio in (FW1) can be
removed. At the natural scale $Lg\to\infty$, a delayed window
may contain a diverging number of physical windings. Bounding
the sum of their absolute amplitudes loses the required scale.
Instead we separate turning layers and bound the integrated
non-diagonal fourth-power terms by oscillatory cancellation
in the actual common time variable.

\textbf{Theorem.}
For arbitrary integer periodic side lengths $L$ and $g\downarrow0$
with $Lg\to\infty$, for every fixed $0<u<v<\infty$,
\[
 \int_u^v\left|g^{-2}P_{g,L}(z\ell_g/g)
             - C_2-\frac{1}{4\pi^4z^2}\right|dz\to0.
 \tag{NW1}
\]
In particular the normalized delayed-window mean has the
same limit $C_2+1/(4\pi^4uv)$ at the natural spatial scale,
without an additional logarithmic size assumption.
There is no claim of pointwise convergence at finite volume
or an all-later-time estimate, and no randomization of boundary
phases or parity requirement.

\subsection*{Many windings: a one-axis fourth-power estimate}
Write $T=\ell_g/g$, $W=T/L$. The previous finite and
vanishing winding-ratio results reduce the new case by subsequences
to $W\to\infty$. Since $Lg\to\infty$, $W\le\ell_g$
eventually and $\log L\asymp\ell_g$.
Set $H=\log(2L)$ and $\eta=c_*/W$ with a sufficiently
small positive fixed $c_*$ (depending on $v$).
For a high hopping $a\ge\eta$, put $S=aW\ge c_*$.
We prove, for the actual shifted relative grid with either seam,
\[
 \int_u^v |V_a(zT)|^4dz
       \le \frac{C}{L^2}\left(1+\frac{H}{S}\right).
 \tag{NW2}
\]
Here $S\le4W=O(H)$; constants are independent of $a,L,g$.
The upper bound holds for any fixed positive lower bound on $S$.

Use exact Jacobi--Anger summation as in (FW2) with
$x=L\tau$, $\tau=azT/L=Sz$. Combine positive and negative
winding indices using $J_{-jL}=(-1)^{jL}J_{jL}$.
Thus
$V_a(zT)=\sum_{j=0}^{J}c_j J_{jL}(L\tau)+O(e^{-cL})$
with $|c_j|\le2$ independent of $\tau$ and
$J=\lceil C_0(1+vS)\rceil=O(H)$ for fixed sufficiently large
$C_0$. The tail estimate follows from the factorial power series
bound of (FW2), taking $jL$ a large multiple of $L\tau$.
All integrals in $\tau$ below are over $[uS,vS]$ with measure
$d\tau/S$. In particular $\tau$ is bounded below by a fixed
positive constant.

Take $\Delta=H^{-2}$ and split the $j\ge1$ terms into
turning layers $|\tau-j|<\Delta$ and their complement.
Layers are disjoint for large $L$. Only $j\asymp S$ can
have a layer in the integration interval, with bounded constants
depending on $u,v,c_*$. In such a layer the elementary
Bessel estimates used in (FW2), now with turning width
$(jL)^{1/3}$ and $x\asymp jL$, give
\[
   \int_{|\tau-j|<\Delta}|J_{jL}(L\tau)|^4d\tau
       \le C\frac{\log(2jL)}{jL^2}.
\]
In detail the $x$-integral over the turning width is
$O((jL)^{-1})$ by the cubic bound;
below it the first derivative bound $C/(jL-x)$
gives the same order, while above it the square of the
second-derivative stationary bound is
$C/(x^2-j^2L^2)$, whose integral is $O(\log(2jL)/(jL))$.
Change variable $x=L\tau$. There are $O(1+S)$ possible
layers, with $j\asymp S$ there.
Disjointness and bounded coefficients show that the fourth
power integral of their total sum is at most
$C H/(S L^2)$. The factor $1/S$ in the normalized measure
is essential; counting layers does not give a coherent
multiplicity factor in this part.

Outside turning layers, terms with $j>\tau+\Delta$ are
$O(L^{-1}\Delta^{-1})$ by the first-derivative bound.
For $0\le j<\tau-\Delta$ (including $j=0$ throughout),
the uniform elementary stationary expansion is
\[
 J_{jL}(L\tau)=\sqrt{\frac{2}{\pi L}}
      (\tau^2-j^2)^{-1/4}
      \cos(L\phi_j(\tau)-\pi/4)
         +O(L^{-3/5}H^{C_1}),\quad
 \phi_j(\tau)=\sqrt{\tau^2-j^2}-j\arccos(j/\tau).
 \tag{NW3}
\]
For completeness this estimate follows from the integral
$(2\pi)^{-1}\int_{-\pi}^\pi
 e^{iL(j\theta-\tau\sin\theta)}d\theta$ as follows.
The two stationary points are $\pm\arccos(j/\tau)$ and
their absolute second derivative is $\sqrt{\tau^2-j^2}$,
bounded below by a fixed inverse power of $H$.
They are separated from each other and the ends by
inverse powers of $H$ (for $j=0$ they are $\pm\pi/2$).
On each interval of radius $L^{-2/5}$ around a stationary
point the cubic phase remainder has magnitude
$O(L^{-1/5}H)$ after multiplication by $L$.
Its error in the integral is $O(L^{-3/5}H)$.
The quadratic integral extending to the real line has
error $O(L^{-3/5}H^{C_1})$ by its elementary Fresnel tail,
and yields the two displayed complex conjugate amplitudes.
On the complement split the two half-circles into monotone
first-derivative pieces, with magnitude at least
$L^{-2/5}H^{-C_1}$ for the derivative of the unscaled phase;
the first derivative bound gives the same error.
This proves (NW3) without requiring a fixed distance from
the turning point or a bounded number of winding terms.
All discarded errors together have pointwise size
$O(L^{-3/5}H^{C_2})$, whose fourth-power integral is $o(L^{-2})$.
We may therefore work with the stationary sum alone.

To bound its fourth power, split the $\tau$ interval at the
endpoints of the turning layers so that the set of retained
indices is fixed. Expanding the two exponentials of each
cosine in (NW3), any term of the fourth power has phase
$L\sum_j m_j\phi_j(\tau)$, where the nonzero integers $m_j$
count at most four signed occurrences. If all $m_j=0$,
the four occurrences pair by index and opposite phase.
The sum of these diagonal terms in absolute value is
bounded by
\[
  C L^{-2}\left(\sum_{0\le j<\tau-\Delta}
                   (\tau^2-j^2)^{-1/2}\right)^2.
 \tag{NW4}
\]
For $\tau\ge uc_*>0$ the sum except its nearest integer
below $\tau$ is $O(1)$, by comparison with
$\tau^{-1/2}\sum_{k=1}^{\lfloor\tau\rfloor} k^{-1/2}$
and the bounded initial term. The nearest integer contributes
at most $C[\tau(\tau-j)]^{-1/2}$ with $\tau-j\ge\Delta$.
The same estimate holds if that integer is omitted by its
turning layer. Thus the integral of (NW4) is
$O(L^{-2}(1+\log(1/\Delta)/S))$:
there are $O(1+S)$ unit intervals, $\tau\asymp S$,
and $\int_\Delta^1 r^{-1}dr=\log(1/\Delta)$.

We give a uniform oscillatory bound for every remaining
term, including resonances involving different winding
indices. Put $Y=\tau^2$ and
$\Phi(Y)=\sum_j m_j\phi_j(\sqrt Y)$. Then
\[
   2Y\Phi'(Y)=\sum_{j:m_j\ne0}m_j(Y-j^2)^{1/2}.
 \tag{NW5}
\]
Let $r\le4$ be the number of distinct indices here.
The matrix of the derivatives of the $r$ functions
$(Y-j^2)^{1/2}$ through order $r-1$ has determinant, up to
a nonzero factor depending only on $r$,
\[
 \prod_j(Y-j^2)^{1/2}
   \prod_{i<j}\big[(Y-j^2)^{-1}-(Y-i^2)^{-1}\big].
\]
This is immediate from factoring each column and using
the ordinary Vandermonde determinant. All entries and
inverse entries are bounded by fixed powers of $H$:
$Y=O(H^2)$, $Y-j^2\ge cH^{-2}$, and distinct integer
squares differ by at least one. Since the nonzero
integer coefficient vector has Euclidean norm at least one,
some derivative of the right side of (NW5) up to order
$r-1$ has magnitude at least $H^{-C_3}$.
By differentiating $2Y\Phi'(Y)$ this implies
$\max_{1\le k\le r}|\Phi^{(k)}(Y)|\ge H^{-C_4}$.
Each derivative through order five of the phase is bounded by
$H^{C_5}$ throughout the interval in question.
Partition the interval in $Y$ into pieces of length at most
$\frac12 H^{-C_4-C_5}$, so the derivative chosen at each
piece's midpoint stays bounded below by half threshold
on that piece. The number of pieces is polynomial in $H$.
On each piece the order-$k$ van der Corput estimate, for
$k=2,3,4$, bounds the primitive of $e^{iL\Phi(Y)}$
by $O(L^{-1/4}H^C)$, uniformly in subintervals.
For $k=1$ the same conclusion follows by ordinary
integration by parts, using the second derivative upper bound.
The amplitudes in the fourth-power expansion after factoring
$L^{-2}$, including the Jacobian $1/(2S\sqrt Y)$ and their
first derivatives, are bounded by powers of $H$ away from
turning layers. Integration against the primitive
and summing the polynomially many pieces and quadruples gives
$O(L^{-2-1/4}H^C)=o(L^{-2})$ for all non-diagonal terms.
In particular no distinct signed index combination can have
identically constant phase on a retained interval.
This shows the required cancellation in the actual time
integration, uniformly for integer $L$, rather than a random
phase hypothesis or averaging over the mesh.
Combining (NW3)--(NW5) with the turning and discarded errors
by the fourth-norm triangle inequality proves (NW2).

\subsection*{The high-hopping interacting contribution}
For the normalized native COM average, write
$q_{\rm hi}(z)=\langle\mathbf1_{a\ge\eta}
 |V_a(zT)|^2\rangle_L$. Equation (NW2) and Minkowski give
\[
 \|q_{\rm hi}\|_{L^2([u,v])}
 \le \frac{C}{L}\left(1+\sqrt{H/W}
     \langle\mathbf1_{a>0}a^{-1/2}\rangle_L\right)
 = O\left(\frac{1+\sqrt{Lg}}{L}\right)=o(g).
 \tag{NW6}
\]
The positive folded grid has near-zero spacing comparable to
$1/L$ and bounded multiplicity, and the average of
$a^{-1/2}$ is bounded by the corresponding square-root
sum plus the bounded high-axis contribution.
For $a\le\eta$ the factorial comparison of (FW1) is now
valid uniformly up to $vT$ because $\eta T=c_*L$.
The same holds for the full interacting fiber when both axes
are low: $gT=\ell_g=o(L)$ and
$(a+b+g)vT$ is a sufficiently small multiple of $L$.
The low averaged squared free amplitude is uniformly
$O(1/L+\log(2+T)/T)=O(g)$ by the native folded grid
including a possible exact zero. The product factorization
and Cauchy--Schwarz in time therefore give the free high-region
contribution $o(g^2)$ using (NW6).

For the interacting correction the earlier-time history
must still be included. Set $I_j=\int_0^{vT}|U_0^L(t)|^jdt$
for $j=1,2$ as in (FW1). Below use $H^C$ to denote
a fixed power of $H$ with possibly different constants;
$W=O(H)$ and $a\ge\eta$ implies $a^{-1}=O(H)$.
For high $a$ on $c_0L\le t\le vT$,
$|V_a(t)|\le C H^C L^{-1/3}$ pointwise: if $at$
is smaller than a sufficiently small multiple of $L$,
use the factorial comparison to $J_0$ and
$at\ge c L/W$; otherwise use the cubic Bessel
bound $C(at)^{-1/3}$ on each of $O(H)$ winding images,
plus the exponential tail. For two high axes the early
interval $[0,c_0L]$ has the actual free no-winding estimate
$C(1+at)^{-1/2}(1+bt)^{-1/2}$, giving
$I_1\le H^C(1+L^{1/3})$ and $I_2\le H^C$ after
adding the late pointwise bound. Thus
$gI_1=o(1)$ and $I_1^2 I_2/T=o(1)$ there.
For high $a$, low $b$, the early product bound gives
$I_{1,\rm early}^2\le H^C L/(1+bL)$:
use $a^{-1}\le H^C$ and split at $t=1/b$ if $bL>1$,
or integrate the one-axis square-root bound otherwise.
Also $I_{2,\rm early}\le H^C$.
Late use the above high estimate and the low factorial
bound $|V_b(t)|\le C(1+bt)^{-1/2}+O(e^{-cL})$.
Since $T=LW$,
\[
 I_1^2\le H^C\frac{L^{4/3}}{1+bL},\qquad
 I_2\le H^C\left(1+\frac{L^{1/3}}{1+bL}\right).
\]
The discarded exponentials fit these bounds.
Again $g I_1=o(1)$ uniformly, including $b=0$.
Averaging over the low native mesh,
$\langle(1+bL)^{-1}\rangle_L=O(H/L)$ and
$\langle(1+bL)^{-2}\rangle_L=O(1/L)$.
Consequently $T^{-1}\langle I_1^2 I_2\rangle_L=o(1)$
on the whole high region: its two terms are bounded by
$H^C L^{1/3}H/L$ and $H^C L^{2/3}/L$ respectively.
The actual Volterra equation and Young absorption from (FW1)
give $\|U^L-U_0^L\|_2^2\le Cg^2 I_1^2 I_2$
over the full horizon. Thus its high-region average in the
delayed window is $o(g^2)$, and so is the actual interacting
high-region probability by the squared-norm triangle bound.

\subsection*{Low rectangle and completion}
On the low rectangle the factorial comparison to continuum
fibers is valid even though $\eta=c_*/W$ tends to zero.
The moving inner region of (DW4) with scaled horizon
$R=\ell_g$ is contained in this rectangle eventually,
since $\eta/(g\ell_g)=c_* L/\ell_g^2\to\infty$.
For any fixed $0<e<1$ the core
$g^{1-e}\le a,b\le\eta$ is nonempty eventually and lies
outside the inner region; the uniform DW4 error there is
$o(1)$ times the free envelope.
The native core sum and oscillatory Gram argument of (FW1)
hold verbatim with this moving upper limit: its logarithmic
harmonic weight is
$[(1-e)\ell_g+\ln\eta]/(2\pi)+O(1)+o(\ell_g)$,
where $\ln\eta=O(\ln\ell_g)=o(\ell_g)$;
the folded gaps are at least $c/L$ and $T/L=W\ge1$,
so the same row-sum bound $O(\log L)$ applies.
The squared weights sum is $O((Lg^{1-e})^{-1})$ and hence
the oscillatory error is negligible. This gives the core
coefficient $(1-e)^2/(4\pi^4 z^2)$ in $L^1(dz)$.
For outer low hoppings outside the core, at least one axis
has envelope average
$O(1/L+(1+\ln(1+Tg^{1-e}))/T)=O(eg)+o(g)$;
the other has envelope average $O(g)$. Equation DW4 bounds
their integrated normalized contribution by $O(e)+o(1)$.
The low inner nonpole square and axis estimates from (FW1)
still hold: the scaled native grid mesh $1/(Lg)\to0$,
the half-cell product sum is $O(\log^2(2+R))$, and
the collapsed-axis integral is $O(g/L+1/(L^2R))=o(g^2)$.
The flat fiber has only its exterior pole.
The exterior mass limit (A23) holds for every integer path
$Lg\to\infty$; tightness and containment of every fixed
compact scaled box in the low inner region yield its
contribution $C_2$. Pole--nonpole interference is negligible
by Cauchy--Schwarz exactly as in (FW1).
We have thus controlled both the high and low rectangle in
the true native grid, with the same limiting two-law
profile. Let $e\downarrow0$ to prove (NW1).

\clearpage
\section*{AI assistance and author responsibility}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\end{document}